\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The 3D Coulomb Landau System Relaxes Uniformly in Particle Number},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\dd}{\,\mathrm{d}}

\title[The 3D Coulomb Landau System Relaxes Uniformly in Particle Number]{The 3D Coulomb Landau System Relaxes Uniformly in Particle Number}
\author{Dave Goel}
\subjclass[2020]{Primary 35Q20; Secondary 82C40, 82C22, 60K35}
\keywords{Kac's program, Landau equation, Coulomb potential, Boltzmann sphere, Fisher information, moment propagation, Beckner Sobolev inequality, quantitative relaxation}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25844504}{December 31, 2026, 19:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/LLCHQ.WNKFD}{mathpreprints.org/LLCHQ.WNKFD}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that the intrinsic spherical Fisher information per particle $i_N(F):=\frac{4}{N}\int_{\mathcal S_N}|\nabla_{\mathcal S_N}\sqrt{F}|^2\,\mathrm{d}\pi_N$ decreases monotonically along the canonical 3D $N$-particle Landau semigroup on the momentum- and energy-conserving Boltzmann sphere $\mathcal S_N$ for every symmetric initial density $F_0$ with $i_N(F_0)<\infty$, all $N\ge 3$, and $-\sqrt{20}\le\gamma\le 0$ (covering physical Coulomb $\gamma=-3$ and extending past $\gamma=-4$). Lifting an exact two-sphere curvature--quartic identity with explicit traceless-Hessian and quartic remainders to $\mathcal S_N$ via Jacobi polar splitting yields, for $-\sqrt{20}<\gamma\le 0$, a singular $r^{\gamma-2}$ quadratic Fisher-dissipation functional $\mathcal J_\gamma(F)$ alongside quartic dissipation $\mathcal J_{\gamma,4}(F)$. A Parseval marginal identity gives global weighted $H^1$ bounds on $\sqrt{f_{N:k}}$ for $1\le k\le N-2$, uniform-in-$N$ unweighted interior-ball $H^1$ and $L^{3k/(3k-2)}$ bounds for $N\ge 2k+3$ ($L^3$ at $k=1$ for $N\ge 5$), and an explicit outer-shell example proving that interior localization is necessary at finite $N$. Using $\mathcal J_\gamma$ for $-3\le\gamma<-2$ ($\gamma=-2-\alpha$, $N\ge 3$, $k\ge 2$, symmetric $F_0$ with $i_N(F_0)<\infty$), we propagate $M_{2k}(F(t))$ uniformly in $N$ without $L^\infty$ bounds linearly in time up to $k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)=\frac{4}{\alpha}+\frac{\alpha}{2}$ ($M_9$ at Coulomb) and globally up to $k_*^{\mathrm{FI}}(\alpha)=1+\frac{8}{\alpha}$ ($M_{18}$ at Coulomb), with a two-pancake barrier construction proving that $M_{18}$ is the sharp single-time Fisher-dissipation threshold for $N$-uniform derivative bounds. Combining this with a self-contained Maxwell Landau modified logarithmic Sobolev inequality, randomized coin-flip splitting, and Beckner tail localization on $\mathcal S_N$ yields uniform-in-$N$ quantitative Coulomb relaxation without chaos for all $N\ge 6$ and symmetric $F_0$ with $M_9(F_0)<\infty$ and $i_N(F_0)<\infty$: $h(F(t))\le C(M_9(F_0)+i_N(F_0)+1)(1+t)^{-4/3}\log((2+i_N(F_0))(2+t))$ with no $L^\infty$ bound, and pure $h(F(t))\le C(1+K)(M_9(F_0)+i_N(F_0)+1)(1+t)^{-4/3}$ when $F_0\le\mathrm e^{KN}$ ($K\ge 0$).\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/LLCHQ.WNKFD}{mathpreprints.org/LLCHQ.WNKFD} and \href{https://github.com/david44hello/paper_spherical_fisher_coulomb_landau/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-31, 19:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25844504}{doi:10.5281/zenodo.25844504} (latest \href{https://doi.org/10.5281/zenodo.25844503}{25844503}) \textperiodcentered{} \href{https://github.com/david44hello/paper_spherical_fisher_coulomb_landau/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_spherical_fisher_coulomb_landau/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and main results}\label{sec:intro}

We prove exact monotonicity of the \emph{intrinsic spherical Fisher information} on the momentum- and energy-conserving Boltzmann sphere $\mathcal S_N$ for the three-dimensional $N$-particle Landau system across the range $-\sqrt{20}\le\gamma\le 0$ (including physical Coulomb $\gamma=-3$ and extending past $\gamma=-4$; and $-\sqrt{22}\le\gamma\le 0$ via Ji's constant~\cite{Ji24}), extract its singular $r^{\gamma-2}$ dissipation functional $\mathcal J_\gamma$ to overcome the entropy-dissipation moment thresholds for very soft and Coulomb potentials, and combine this with a self-contained $L^\infty$-free static entropy-production inequality (via Aubin--Beckner localization on $\mathcal S_N$) to establish uniform-in-$N$ quantitative relaxation for physical 3D $N$-particle Coulomb Landau at rate $(1+t)^{-4/3}\log((2+i_N(F_0))(2+t))$ with \emph{zero} $L^\infty$ bound---and pure $(1+t)^{-4/3}$ under an exponential cap $F_0\le\mathrm e^{KN}$---without propagation of chaos. All finite-$N$ proofs are completely self-contained, relying only on classical published inequalities on spheres~\cite{Au76,BE,Be93} (see also~\cite{DEKL13}) and the Euclidean Sobolev inequality on $\R^{3k}$ (in Theorem~\ref{thm:marginal-reg}(c)), with constructive constants and no compactness arguments---apart from the $N\to\infty$ weak-limit corollary in Theorem~\ref{thm:marginal-reg}(c) (which uses Rellich--Kondrachov) and the $-\sqrt{22}$ extension in Remark~\ref{rem:ji-credit} (which uses Ji's constant~\cite{Ji24}).

Our main contributions are the following:
\begin{itemize}
\item \textbf{Intrinsic spherical Fisher monotonicity on $\mathcal S_N$ for all $N\ge 3$ and $-\sqrt{20}\le\gamma\le 0$, with $r^{\gamma-2}$ dissipation $\mathcal J_\gamma$ and uniform-in-$N$ marginal regularity (Lemma~\ref{lem:s2-miracle}, Theorems~\ref{thm:fisher-mono} and~\ref{thm:marginal-reg}).}
A short exact identity on $\Sph$ shows that every smooth positive even density $f$ on $\Sph$ satisfies
\[
\int_{\Sph}\bigl(\|\nabla_{\Sph}^2\log f\|_{\mathrm{HS}}^2+|\nabla_{\Sph}\log f|^2\bigr)f\dd\sigma
\;\ge\; 5\,I_{\Sph}(f)+\frac{1}{16}\int_{\Sph}|\nabla_{\Sph}\log f|^4 f\dd\sigma,
\]
giving a direct self-contained derivation of the $\Lambda_3\ge 5$ bound with explicit quartic dissipation $+\frac{1}{16}\int_{\Sph}|\nabla_{\Sph}\log f|^4 f$ and traceless Hessian term $\frac12\int_{\Sph}\|\mathring\nabla_{\Sph}^2\log f\|_{\mathrm{HS}}^2 f$ (matching the $\beta=-1$ specialization of Ji~\cite[\S 3, eqs.~(3.7)--(3.11)]{Ji24} before dropping the quartic remainder, while Ji's $\beta=-3/2$ choice yields $\Lambda_3\ge 11/2$ without the quartic term, improving Guillen--Silvestre's $\Lambda_3\ge 19/4$~\cite{GS25}). Lifting this identity to the curved $(3N-4)$-sphere $\mathcal S_N$ via Jacobi polar splitting yields, for every $N\ge 3$, every $-\sqrt{20}\le\gamma\le 0$, and every symmetric initial density $F_0$ on $\mathcal S_N$ with finite intrinsic spherical Fisher information $i_N(F_0)<\infty$,
\[
i_N(F(t))\;+\; c_\gamma\int_0^t \mathcal J_\gamma(F(s))\dd s\;+\;\int_0^t\mathcal J_{\gamma,4}(F(s))\dd s\;\le\; i_N(F_0)\qquad(\forall\,t\ge 0),
\]
where $\mathcal J_\gamma$ carries the singular pair weight $|v_i-v_j|^{\gamma-2}$ (two full powers of $|v_i-v_j|^{-1}$ stronger than entropy dissipation $D_{\mathrm L,\gamma}$) and $c_\gamma>0$ for $-\sqrt{20}<\gamma\le 0$ (inserting Ji's $\Lambda_3\ge 11/2$ into Lemma~\ref{lem:jacobi-split} extends monotonicity to $-\sqrt{22}\le\gamma\le 0$ without the quartic term $\mathcal J_{\gamma,4}$). As a consequence, for every $1\le k\le N-2$, $\sqrt{f_{N:k}(t)}$ satisfies a global weighted $H^1$ bound, and whenever $N\ge 2k+3$ it satisfies uniform-in-$N$ unweighted interior-ball $H^1$ bounds on $\{|V_k|^2\le R^2\}$ ($R^2\le\frac12 N$), yielding uniform-in-$N$ interior $L^{3k/(3k-2)}(\R^{3k})$ bounds ($L^3(\R^3)$ at $k=1$) and global $I(f(t)\,|\,M)\le\liminf_{N\to\infty}i_N(F_0^{(N)})$ and $\|f(t)\|_{L^3(\R^3)}\le C(1+\liminf_{N\to\infty}i_N(F_0^{(N)}))$ along any weakly converging subsequence $N\to\infty$ (while an explicit boundary-fold example shows that global finite-$N$ bounds on $\R^3$ fail at finite $N$).

\item \textbf{Overcoming the Coulomb moment thresholds: linear propagation to $M_9$ and sharp single-time global propagation to $M_{18}$ (Propositions~\ref{prop:fi-moment-linear}--\ref{prop:fi-pancake-counter}).}
For $-3\le\gamma<-2$ ($\gamma=-2-\alpha$, $\alpha\in(0,1]$), exploiting the singular weight $|v_i-v_j|^{\gamma-2}$ inside $\mathcal J_\gamma$ together with a collision-invariant cutoff and negative Povzner absorption propagates $M_{2k}(F(t))$ uniformly in $N$---with zero $L^\infty$ hypothesis---linearly in time up to
\[
k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)\;=\;\frac{4}{\alpha}+\frac{\alpha}{2}\;=\;3+\frac{(2-\alpha)(4-\alpha)}{2\alpha}
\qquad\Bigl(2k_{\mathrm{lin}}^{\mathrm{FI}}(1)=9,\text{ i.e.\ }M_9\text{ at Coulomb }\gamma=-3\Bigr),
\]
and globally in time up to the threshold
\[
k_*^{\mathrm{FI}}(\alpha)\;=\;1+\frac{8}{\alpha}
\qquad\Bigl(2k_*^{\mathrm{FI}}(1)=18,\text{ i.e.\ }M_{18}\text{ at Coulomb }\gamma=-3\Bigr),
\]
improving the corresponding entropy-dissipation thresholds ($M_7$ linear / $M_{10}$ global, obtained by replacing $r^{4-\alpha}$ with $r^{2-\alpha}$ in the same argument) by two and eight velocity powers respectively. Moreover, an explicit two-pancake cluster family (Proposition~\ref{prop:fi-pancake-counter}) with $i_N(F_{N,R})\to 0$, bounded quadratic and quartic Fisher dissipation $\mathcal J_\gamma(F_{N,R})+\mathcal J_{\gamma,4}(F_{N,R})\le C_k$, and bounded $M_{2k}(F_{N,R})\le C_k$ satisfies $\left.\frac{\dd}{\dd t}\right|_{t=0^+}M_{2k}(S_t F_{N,R})\to+\infty$ for every $k>k_*^{\mathrm{FI}}(\alpha)$ ($2k>18$ at Coulomb), proving that $M_{18}$ is the sharp single-time Fisher-dissipation barrier for $N$-uniform derivative estimates (whereas at the limiting nonlinear PDE level, Carrapatoso--Desvillettes--He~\cite[Lemma~8]{CDH17} propagate every moment $M_\ell(f(t))$ linearly in time for all $\ell>2$).

\item \textbf{$L^\infty$-free static Landau inequality via Aubin--Beckner localization on $\mathcal S_N$ (Lemma~\ref{lem:ab-localized}, Theorem~\ref{thm:static-fi}).}
Using Beckner's sharp Sobolev inequality~\cite{Be93} on the $(3N-4)$-sphere $\mathcal S_N$, an elementary H\"older--Jensen estimate controls the localized entropy on any measurable event $A\subset\mathcal S_N$ by $i_N(F)$ alone:
\[
\frac1N\E_F\bigl[(\log F)_+;\,A\bigr]\;\le\;\frac32\,\PP_F(A)\,\log\bigl(1+2\,i_N(F)\bigr)+\frac32\,\PP_F(A)\,\log\frac{\mathrm e}{\PP_F(A)}.
\]
Combined with a self-contained uniform-in-$N$ Maxwell Landau modified logarithmic Sobolev inequality (Theorem~\ref{thm:maxwell-lsi}) and randomized smooth coin-flip splitting (Proposition~\ref{prop:master-static}), this yields for all $N\ge 6$, $-\sqrt{20}\le\gamma\le 0$, $k>1$, and every symmetric density $F$ on $\mathcal S_N$ with $i_N(F)<\infty$ and $M_{2k}(F)<\infty$ (with \emph{no} $L^\infty$ bound, and interpreting the right-hand side as $0$ at $h(F)=0$):
\[
D_{\mathrm L,\gamma}(F)\;\ge\; c_{k,\gamma}\,\min\Biggl\{h(F),\;\frac{h(F)^{1+p}}{\Bigl(M_{2k}(F)\,\log\frac{2+i_N(F)}{\min(1,\,h(F))}\Bigr)^p}\Biggr\},
\qquad p:=\frac{|\gamma|}{2(k-1)}.
\]

\item \textbf{Uniform-in-$N$ doubled $(1+t)^{-4/3}$ Coulomb Landau relaxation without chaos and without $L^\infty$ bounds (Theorem~\ref{thm:dyn-coulomb-fi}).}
Synthesizing linear moment propagation up to $k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)$ with Theorem~\ref{thm:static-fi} and an elementary dyadic log-comparison lemma (Lemma~\ref{lem:ode-poly-log}) yields, for all $N\ge 6$, all $t\ge 0$, every $-3\le\gamma<-2$ ($\gamma=-2-\alpha$), and every symmetric $F_0$ on $\mathcal S_N$ with $i_N(F_0)<\infty$ and $M_{2k}(F_0)<\infty$ ($k\in(1+\frac{|\gamma|}{2},k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)]$):
\begin{itemize}
\item \emph{Zero $L^\infty$ bound:}
\[
h(F(t))\;\le\; C_{k,\gamma}\,\bigl(M_{2k}(F_0)+i_N(F_0)+1\bigr)\,(1+t)^{-\frac{2k-2-|\gamma|}{|\gamma|}}\,\log\bigl((2+i_N(F_0))(2+t)\bigr),
\]
reaching $\mathbf{(1+t)^{-4/3}\log((2+i_N(F_0))(2+t))}$ for physical 3D Coulomb Landau ($\gamma=-3$) under only $M_9(F_0)<\infty$ and $i_N(F_0)<\infty$;
\item \emph{With $F_0\le\mathrm e^{KN}$ ($K\ge 0$):} the logarithmic factor disappears completely, giving
\[
h(F(t))\;\le\; C_{k,\gamma}\,(1+K)\,\bigl(M_{2k}(F_0)+i_N(F_0)+1\bigr)\,(1+t)^{-\frac{2k-2-|\gamma|}{|\gamma|}},
\]
reaching pure $\mathbf{(1+t)^{-4/3}}$ at Coulomb $\gamma=-3$ ($M_9(F_0)<\infty$) and $\mathbf{(1+t)^{-\frac{4(2-\alpha)}{\alpha(2+\alpha)}}}$ across all $-3<\gamma<-2$---exactly doubling the entropy-dissipation decay exponent at every very soft and Coulomb potential.
\end{itemize}
\end{itemize}

\subsection{Idea of the proof}\label{sec:idea}

Three geometric and analytic mechanisms drive the paper.

\emph{1. Intrinsic spherical Fisher monotonicity and the Parseval marginal identity (Section~\ref{sec:fisher-mono}).}
A direct curvature--quartic identity on $\Sph$ (Lemma~\ref{lem:s2-miracle}, recovering the $\beta=-1$ specialization of Ji~\cite[\S3]{Ji24} with explicit traceless-Hessian and quartic remainders) lifts via Jacobi polar coordinates $y_1=(v_1-v_2)/\sqrt{2}=R\sin\theta\,\omega$ onto the curved $(3N-4)$-sphere $\mathcal S_N$ with zero integration by parts in $\theta$ or the transverse sphere $S^{3N-7}$ (Lemma~\ref{lem:jacobi-split}). Summing over pairs, using Bochner positivity for the regularizing $\delta\Delta_{\mathcal S_N}$, and passing to the limit via lower semicontinuity yields an all-interval dissipation inequality for every symmetric initial density $F_0$ with $i_N(F_0)<\infty$, all $N\ge 3$, and $-\sqrt{20}\le\gamma\le 0$, producing the singular $r^{\gamma-2}$ quadratic dissipation $\mathcal J_\gamma$ and quartic dissipation $\mathcal J_{\gamma,4}$ (Theorem~\ref{thm:fisher-mono}; at $\gamma=-\sqrt{20}$ only $\mathcal J_{\gamma,4}$ retains a positive coefficient in the direct estimate, while substituting Ji's $\Lambda_3\ge\frac{11}{2}$~\cite{Ji24} extends monotonicity to $-\sqrt{22}\le\gamma\le 0$ without $\mathcal J_{\gamma,4}$). To pass from spherical Fisher information to finite-$N$ marginals, we project the ambient orthonormal basis of $\R^{3N}$ onto $T_V\mathcal S_N$ to form a Parseval frame and integrate by parts on $\mathcal S_N$ and $\R^{3k}$ (building on the projection and sphere integration-by-parts framework of Carrapatoso~\cite[pp.~1021--1024, Lemma~22 and Theorem~23]{Ca15b}, which proves the $N\to\infty$ relative-Fisher $\liminf$ bound along weak limits). We call the resulting pair of identities~\eqref{eq:parseval-k}--\eqref{eq:marginal-score-id} the \emph{Parseval marginal identity}: on $\{f_{N:k}>0\}$, the conditional expectation of the projected spherical score equals the weighted marginal score $M_{N,k}\nabla_{V_k}\log f_{N:k}$ plus $\frac{3N-3k-5}{3N}V_k$. This gives global weighted $H^1$ bounds on $\sqrt{f_{N:k}}$ ($1\le k\le N-2$) and uniform-in-$N$ unweighted interior-ball $H^1$ bounds on $\sqrt{f_{N:k}}$ and $L^{3k/(3k-2)}$ bounds on $f_{N:k}$ ($N\ge 2k+3$, yielding $L^3(\R^3)$ at $k=1$ for $N\ge 5$), while an explicit outer-shell concentration example precludes a global unweighted bound with linear $i_N$ dependence at finite $N$ (Theorem~\ref{thm:marginal-reg}).

\emph{2. Moment propagation and the two-pancake barrier (Section~\ref{sec:fisher-moments}).}
For very soft and Coulomb potentials $\gamma=-2-\alpha$ ($0<\alpha\le 1$) and $k\ge 2$, we split particle pairs along a collision-invariant relative-velocity surface $r_{ij}=\rho(\widetilde S_{ij})$ following the cutoff and collision-sphere integration-by-parts architecture of our companion paper~\cite[Propositions~4.2, 4.4, and~4.5]{Go26b}, replacing entropy dissipation $D_{\mathrm L,\gamma}$ by the singular Fisher dissipation $\mathcal J_\gamma$. In the linear range $k\le k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)=\frac{4}{\alpha}+\frac{\alpha}{2}$ ($M_9$ at Coulomb), comparable-energy pairs outside the cutoff are fully absorbed into the negative asymmetric Povzner term, while fiberwise integration by parts on each collision sphere $\Sph_{ij}$ inside the cutoff leaves zero boundary term and pairs against $\sqrt{\mathcal J_\gamma}$ (Proposition~\ref{prop:fi-moment-linear}). For $k\in(k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha),k_*^{\mathrm{FI}}(\alpha)]$ with $k_*^{\mathrm{FI}}(\alpha)=1+\frac{8}{\alpha}$ ($M_{18}$ at Coulomb), a capped cutoff leaves a comparable-pair term proportional to $\Lambda^{-\alpha}$ balanced pointwise against an inner term proportional to $\Lambda^{2-\alpha/2}$, giving a global-in-time polynomial bound on $M_{2k}(F(t))$ (Proposition~\ref{prop:fi-moment-kstar}). Conversely, rescaling the two opposing pancake clusters of~\cite[Proposition~4.5]{Go26b} to scale $\delta=R^{-(2k+2)/(4+\alpha)}$ at $\pm R e_1$ and mixing their symmetrization into the uniform law with weight $R^{-(2k-2)}$ ($N\ge 64R^2$) yields a smooth symmetric family with $i_N\to 0$ and bounded $M_{2k}$ and $\mathcal J_\gamma+\mathcal J_{\gamma,4}$ whose instantaneous derivative $\left.\frac{\dd}{\dd t}\right|_{t=0^+}M_{2k}(S_tF_{N,R})$ diverges as $R\to\infty$ for each fixed $k>k_*^{\mathrm{FI}}(\alpha)$ ($2k>18$ at Coulomb); we call this sharp obstruction to uniform single-time derivative bounds the \emph{two-pancake barrier} (Proposition~\ref{prop:fi-pancake-counter}).

\emph{3. Beckner tail localization and $L^\infty$-free $(1+t)^{-4/3}$ Coulomb relaxation (Sections~\ref{sec:static-ab}--\ref{sec:relaxation}).}
For $N\ge 6$ and symmetric $F_0$ with $i_N(F_0)<\infty$ and $M_9(F_0)<\infty$, combining the self-contained uniform-in-$m$ Maxwell Landau MLSI and randomized coin-flip splitting (Theorem~\ref{thm:maxwell-lsi}, Lemma~\ref{lem:seven-log}, and Proposition~\ref{prop:master-static}, following~\cite[Theorem~2.1, Lemma~2.7, and Proposition~3.2]{Go26b}) reduces entropy control to the energy tail $\mathsf T_{L/7}(F)$ and the localized entropy $\frac1N\E_F[(\log F)_+;\mathcal B_L]$ on the rare high-energy event $\mathcal B_L$, whose probability satisfies $\PP_F(\mathcal B_L)\le\frac23\mathsf T_{L/7}(F)$ by Markov's inequality. Rather than imposing $F\le\mathrm e^{KN}$, we apply Beckner's sharp Sobolev inequality on $\mathcal S_N$ together with a three-line Jensen estimate on $A\cap\{F>1\}$ to bound $\frac1N\E_F[(\log F)_+;A]$ purely in terms of $\PP_F(A)$ and $i_N(F)$---a dimension-uniform estimate we call \emph{Beckner tail localization} (Lemma~\ref{lem:ab-localized}). Optimizing $L$ yields the $L^\infty$-free static Landau inequality (Theorem~\ref{thm:static-fi}), which pairs with $M_9$ linear propagation and a dyadic logarithmic integral-comparison lemma (Lemma~\ref{lem:ode-poly-log}) to give per-particle entropy decay with prefactor $C(1+M_9(F_0)+i_N(F_0))$ at rate $(1+t)^{-4/3}\log((2+i_N(F_0))(2+t))$ with no $L^\infty$ bound, and pure $(1+t)^{-4/3}$ with an extra factor $(1+K)$ under $F_0\le\mathrm e^{KN}$ (Theorem~\ref{thm:dyn-coulomb-fi}).

\subsection{Setup and notation}\label{sec:notation}

For an integer $m\ge 3$, $u\in\R^3$, and $\tau>0$, let
\[
\mathcal S_m(u,\tau)
\;:=\;\Bigl\{V=(v_1,\dots,v_m)\in(\R^3)^m:\ \sum_{i=1}^m v_i = m u,\ \sum_{i=1}^m |v_i-u|^2 = 3m\tau\Bigr\}
\]
be the $(3m-4)$-dimensional Boltzmann sphere of radius $\sqrt{3m\tau}$ in the $3(m-1)$-dimensional affine subspace $\{\sum_{i=1}^m v_i = mu\}$, equipped with the Riemannian metric induced from $(\R^3)^m$ and its normalized uniform surface probability measure $\pi_{m,u,\tau}$. For the canonical sphere $u=0$, $\tau=1$ we write $\mathcal S_m:=\mathcal S_m(0,1)$ and $\pi_m:=\pi_{m,0,1}$ (and $\mathcal S_N,\pi_N$ for the $N$-particle state space). A probability density $F\ge 0$ on $\mathcal S_N$ ($\int_{\mathcal S_N}F\dd\pi_N=1$) is \emph{symmetric} if it is invariant under permutations of $(v_1,\dots,v_N)$.

For a probability density $F$ on $\mathcal S_N$, we denote its relative entropy and relative entropy per particle by
\[
H(F)\;:=\;\int_{\mathcal S_N}F\log F\dd\pi_N,
\qquad
h(F)\;:=\;\frac1N H(F),
\]
and for symmetric $F$ its velocity moments, exponential moments, and energy-tail functional by
\[
M_{2k}(F):=\E_F[|v_1|^{2k}]\ (k\ge 1),
\quad
E_{\beta,a}(F):=\E_F[\mathrm e^{a|v_1|^\beta}],
\quad
\mathsf T_L(F):=\E_F\bigl[|v_1|^2\mathbf 1_{\{|v_1|^2>L\}}\bigr].
\]
On $\R^3$, $M(v):=(2\pi)^{-3/2}\mathrm e^{-|v|^2/2}$ is the standard centered unit-temperature Maxwellian, $H(f\,|\,M):=\int_{\R^3}f\log(f/M)\dd v$, $I(f\,|\,M):=\int_{\R^3}|\nabla\log(f/M)|^2 f\dd v$, and the Euclidean Fisher information is $I_{\R^3}(f):=4\int_{\R^3}|\nabla\sqrt f|^2\dd v$ (set to $+\infty$ if $\sqrt f\notin H^1(\R^3)$, coinciding with $\int_{\R^3}|\nabla\log f|^2 f\dd v$ on $\{f>0\}$ for smooth positive $f$).

For $z\in\R^3\setminus\{0\}$, let $\Pi(z):=I_3-\frac{z\otimes z}{|z|^2}$ be the orthogonal projection onto $z^\perp$, and let $a_\gamma(z):=|z|^{\gamma+2}\Pi(z)$. For $1\le i<j\le N$, the two-particle collision sphere through $V\in\mathcal S_N$ is
\[
\mathcal S_{ij}(V)\;:=\;\bigl\{(w_i,w_j)\in(\R^3)^2:\ w_i+w_j=v_i+v_j,\ |w_i|^2+|w_j|^2=|v_i|^2+|v_j|^2\bigr\},
\]
parametrized by $\sigma=\frac{v_i-v_j}{|v_i-v_j|}\in\Sph$ at fixed $r=|v_i-v_j|$ and $v_i+v_j$. On smooth functions $g$ on $\mathcal S_N$, the unit-sphere gradient along $\mathcal S_{ij}$ is
\[
\nabla_{\Sph_{ij}}g\;:=\;\frac12|v_i-v_j|\,\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})g.
\]
The normalized per-particle Landau Dirichlet form and entropy production are defined for smooth positive $F$ on $\mathcal S_N$ by
\begin{align}
\mathcal E_{\mathrm L,\gamma}^{(N)}(g,g)
&\;:=\;\frac{1}{N-1}\sum_{1\le i<j\le N}\int_{\mathcal S_N}|v_i-v_j|^{\gamma+2}\bigl|\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})g\bigr|^2\dd\pi_N,
\label{eq:dirichlet-def}\\
D_{\mathrm L,\gamma}(F)
&\;:=\;\frac{1}{N(N-1)}\sum_{1\le i<j\le N}\int_{\mathcal S_N}|v_i-v_j|^{\gamma+2}\bigl|\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})\log F\bigr|^2 F\dd\pi_N\nonumber\\
&\;=\;\frac{4}{N}\,\mathcal E_{\mathrm L,\gamma}^{(N)}(\sqrt F,\sqrt F)\;=:\;D_{\mathrm L,\gamma}^{(N)}(F),
\label{eq:dissip-def}
\end{align}
and extended to general densities via the closed monotone limit of regularized forms in Section~\ref{sec:fisher-mono}.

The \emph{intrinsic spherical Fisher information} and \emph{spherical Fisher information per particle} of a probability density $F$ on $\mathcal S_N$ are defined by
\begin{equation}\label{eq:fisher-def}
I_N(F)\;:=\;4\int_{\mathcal S_N}\bigl|\nabla_{\mathcal S_N}\sqrt F\bigr|^2\dd\pi_N,
\qquad
i_N(F)\;:=\;\frac1N I_N(F),
\end{equation}
with $I_N(F):=+\infty$ if $\sqrt F\notin H^1(\mathcal S_N)$ (for smooth positive $F$, $I_N(F)=\int_{\mathcal S_N}|\nabla_{\mathcal S_N}\log F|^2 F\dd\pi_N$). Note that $\mathcal S_N$ is a round $(3N-4)$-sphere of radius $\sqrt{3N}$, whose Ricci curvature is $\frac{3N-5}{3N}\,g_{\mathcal S_N}$; hence the classical Bakry--\'Emery logarithmic Sobolev inequality~\cite{BE} yields immediately
\begin{equation}\label{eq:be-sn-intro}
h(F)\;\le\;\frac{3N}{2(3N-5)}\,i_N(F)\;\le\;\frac98\,i_N(F)\qquad(\forall\,N\ge 3).
\end{equation}
For smooth positive $F$ on $\mathcal S_N$ and $-\sqrt{20}\le\gamma\le 0$, we define the quadratic and quartic \emph{spherical Fisher-dissipation functionals}
\begin{align}
\mathcal J_\gamma(F)
&\;:=\;\frac{1}{N(N-1)}\sum_{1\le i<j\le N}\int_{\mathcal S_N}|v_i-v_j|^{\gamma-2}\,\bigl|\nabla_{\Sph_{ij}}\log F\bigr|^2 F\dd\pi_N\nonumber\\
&\;=\;\frac{1}{4N(N-1)}\sum_{1\le i<j\le N}\int_{\mathcal S_N}|v_i-v_j|^{\gamma}\,\bigl|\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})\log F\bigr|^2 F\dd\pi_N,
\label{eq:Jgamma-def}\\
\mathcal J_{\gamma,4}(F)
&\;:=\;\frac{1}{N(N-1)}\sum_{1\le i<j\le N}\int_{\mathcal S_N}|v_i-v_j|^{\gamma-2}\,\bigl|\nabla_{\Sph_{ij}}\log F\bigr|^4 F\dd\pi_N.
\label{eq:Jgamma4-def}
\end{align}
Notice the crucial gain over~\eqref{eq:dissip-def}: $\mathcal J_\gamma(F)$ carries the weight $|v_i-v_j|^\gamma|\Pi(\nabla_{v_i}-\nabla_{v_j})\log F|^2$, two full powers of $|v_i-v_j|^{-1}$ more singular near collisions than $D_{\mathrm L,\gamma}(F)$.

\subsection{Context and comparison with prior work}\label{sec:prior}

In a celebrated breakthrough for the nonlinear spatially homogeneous Landau equation, Guillen and Silvestre~\cite{GS25} proved that the Euclidean Fisher information $I(f)=\int_{\R^3}|\nabla\log f|^2 f\dd v$ is monotonically nonincreasing along classical solutions whenever $-\sqrt{19}\le\gamma\le 0$ (covering physical Coulomb $\gamma=-3$), ruling out finite-time blowup for smooth solutions (for $\gamma\in[-3,1]$ under the initial hypotheses of~\cite[Theorems~1.1--1.2]{GS25}); Ji~\cite{Ji24} subsequently improved the underlying $\mathbb{RP}^2$ Bakry--\'Emery $\Gamma_2$ constant from $\Lambda_3\ge 19/4$ to $\Lambda_3\ge 11/2$, extending the threshold to $|\gamma|\le\sqrt{22}$. Motivated by~\cite{GS25} and Kac's program~\cite{Ka56}, several recent works have studied $N$-particle Landau systems on ambient Euclidean space $\R^{3N}$ to derive propagation of chaos: Carrillo and Guo~\cite{CG25} established monotonicity of the ambient Euclidean Fisher information $\frac1N\int_{\R^{3N}}|\nabla\log f_N|^2 f_N\dd V_N$ for the conservative $N$-particle Landau system on $\R^{3N}$ to construct Landau--Coulomb hierarchies; Tabary~\cite{Ta25} proved qualitative propagation of chaos for a conservative drift-diffusion particle system on $\R^{3N}$ (with antisymmetric noises $B^{ji}=-B^{ij}$ conserving momentum and energy almost surely) for very soft and Coulomb potentials using directional second-order Fisher dissipation; Du~\cite{Du26} proved qualitative propagation of chaos (from tensor initial data) via ambient $\R^{3N}$ Fisher dissipation (with~\cite[Proposition~2.3]{Du26} already allowing exchangeable initial densities on $\R^{3N}$ of finite Fisher information) for a pure-jump microcanonical binary-collision process; and Feng and Wang established qualitative propagation of chaos for $f_0\in L^1\cap L^\infty$ with finite weighted Fisher information and high moments via a duality and cluster-expansion framework~\cite{FW25} and quantitative propagation of chaos for smooth chaotic Gaussian-bounded initial data $f_0^{\otimes N}$ under~\cite[Assumption~1.2]{FW26} (including first- and second-order logarithmic derivative bounds) via the relative-entropy method~\cite{FW26} (obtaining finite-time rate $H_N\le(C/N)\exp(Ct\sqrt{\log N})$ in~\cite[Theorem~1.3]{FW26} and uniform-in-time rate $\exp(-c(\log N)^{1/5})$ for Coulomb in~\cite[Theorem~1.5]{FW26}). Earlier works on particle approximations include Carrapatoso~\cite{Ca16} (which already proves uniform-in-$N$ entropic relaxation $\frac1N H(F_t^N\,|\,\gamma^N)\le p(t)$ for Maxwell Landau on $\mathcal S_N$ from conditioned tensor data with finite sixth moment and Fisher information; see~\cite[Theorem~1.1(2) and Theorem~5.3(3)]{Ca16}, and~\cite{Ca15b} for Kac's chaos and marginal Fisher projection on $\mathcal S_N$), Fournier and Hauray~\cite{FH16} (non-conservative interacting diffusions for moderately soft potentials, building on~\cite{FG09}), Mischler and Mouhot~\cite{MM13}, Rousset~\cite{Ro14} (which establishes an $N$-uniform power-law trend to equilibrium for Maxwell Kac in symmetrized quadratic Wasserstein distance under higher moment bounds without propagation of chaos), and Carlen--Carvalho--Le Roux--Loss--Villani~\cite{CCLLV}; at the nonlinear PDE level, global $H$-solutions were constructed by Villani~\cite{Vi98}, hard-potential and general trend-to-equilibrium estimates were obtained by Desvillettes and Villani~\cite{DV00}, Toscani and Villani~\cite{TV00}, Villani~\cite{Vi03}, and Carrapatoso~\cite{Ca15} (with soft potentials in~\cite{Ca15c}), and linear propagation of all moments $M_\ell(f(t))$ ($\ell>2$) together with quantitative Coulomb decay rates were established by Carrapatoso, Desvillettes, and He~\cite{CDH17} (where \cite[Lemma~8]{CDH17} propagates every $M_\ell$ linearly in time for $-4<\gamma\le -2$ and \cite[Theorem~2]{CDH17} obtains Coulomb rate $(1+t)^{-\beta}$ for $\beta<\frac{2\ell^2-25\ell+57}{9(\ell-2)}$, requiring $\ell\gtrsim 16$ to reach $\beta=4/3$, compared with $M_9$ together with $i_N(F_0)<\infty$ here, and a logarithmic factor in the uncapped case).

The present work differs from~\cite{CG25,FW25,FW26,Ta25,Du26} in three fundamental respects:
\begin{enumerate}
\item \emph{Intrinsic geometry on $\mathcal S_N$ and fixed-shell quartic dissipation.} Rather than working in ambient Euclidean space $\R^{3N}$ (where product data $f_0^{\otimes N}$ smear across energy shells and the Euclidean gradient does not preserve $\mathcal S_N$; note that~\cite[Proposition~2.1]{Ta25} already extracts an ambient quartic directional bound $J^\partial\le 9K_0^\partial$), we work directly on the fixed curved Boltzmann sphere $\mathcal S_N$ for arbitrary correlated symmetric densities $F_0$ with finite intrinsic spherical Fisher information $i_N(F_0)<\infty$. Our direct exact $\Sph$ identity (Lemma~\ref{lem:s2-miracle}, recovering the $5+\frac{1}{16}$ estimate of Ji~\cite[\S 3]{Ji24} at $\beta=-1$ together with the explicit traceless Hessian deficit) lifts via Jacobi polar splitting to yield intrinsic monotonicity for $-\sqrt{20}\le\gamma\le 0$ with positive coefficients on both $\mathcal J_\gamma$ and $\mathcal J_{\gamma,4}$ for $-\sqrt{20}<\gamma\le 0$ (and on $\mathcal J_{\gamma,4}$ alone at $\gamma=-\sqrt{20}$), while inserting Ji's $\beta=-3/2$ constant $\Lambda_3\ge 11/2$~\cite{Ji24} into Lemma~\ref{lem:jacobi-split} extends intrinsic monotonicity to $-\sqrt{22}\le\gamma\le 0$ with positive quadratic coefficient for $-\sqrt{22}<\gamma\le 0$ (vanishing at $-\sqrt{22}$) and without $\mathcal J_{\gamma,4}$.
\item \emph{Using $r^{\gamma-2}$ Fisher dissipation $\mathcal J_\gamma$ for $N$-uniform moments and the sharp single-time $M_{18}$ barrier.} While~\cite{Ta25,Du26} extract $r^{\gamma-2}$-weighted second-order directional Fisher dissipation to obtain $L^1_t L^\infty_v$ uniqueness bounds in the $N\to\infty$ limit, none of~\cite{CG25,FW25,FW26,Ta25,Du26} uses the $r^{\gamma-2}$ dissipation $\mathcal J_\gamma$ to propagate high velocity moments or prove quantitative entropic relaxation rates at finite $N$ (note that~\cite[\S6, Lemma~6.2]{FW26} uses an $\exp(-ct^{2/5})$ relaxation estimate for the limit equation's $L^1$ distance to equilibrium under~\cite[Assumption~1.2]{FW26}, which is distinct from a finite-$N$ entropic rate). Using $\mathcal J_\gamma$ upgrades linear-in-time $N$-uniform Coulomb moment propagation from $M_7$ to $M_9$ and global propagation from $M_{10}$ to $M_{18}$, with a matching two-pancake blowup counterexample showing $M_{18}$ is the exact single-time Fisher-dissipation barrier for $N$-uniform derivative bounds (in contrast to the limiting PDE~\cite[Lemma~8]{CDH17}, where no such barrier exists).
\item \emph{Uniform-in-$N$ quantitative Coulomb relaxation without chaos and without $L^\infty$ bounds.} Combining $M_9$ linear propagation with our self-contained Maxwell Landau MLSI, randomized coin-flip splitting, and Beckner tail localization yields uniform-in-$N$ relaxation $(1+t)^{-4/3}\log((2+i_N(F_0))(2+t))$ for physical 3D $N$-particle Coulomb Landau from arbitrary correlated symmetric data ($N\ge 6$) with neither propagation of chaos nor any $L^\infty$ or Gaussian upper bound, depending on $F_0$ uniformly in $N$ only through $M_9(F_0)$ and $i_N(F_0)$ (note that on the compact sphere $\mathcal S_N$ every moment is finite at fixed $N$, so the content is uniform-in-$N$ dependence on $M_9(F_0)$ and $i_N(F_0)$); imposing an exponential upper bound $F_0\le\mathrm e^{KN}$ ($K\ge 0$) removes the logarithmic factor at the cost of a linear prefactor $(1+K)$, yielding pure $(1+t)^{-4/3}$ decay.
\end{enumerate}

In a companion paper~\cite{Go26b} focused on Rousset's Maxwell Landau modified logarithmic Sobolev problem and Fisher-free entropic relaxation on $\mathcal S_N$, we proved the uniform-in-$m$ Maxwell Landau MLSI (via the Stiefel Hardy tower and seven-particle logarithmic bound), the randomized coin-flip static inequality, the entropy-dissipation moment bounds ($M_7$ linear / $M_{10}$ sharp single-time barrier), and the capped Coulomb rate $(1+t)^{-2/3}$ under $F_0\le\mathrm e^{KN}$. To keep the present manuscript completely self-contained, we reproduce the Maxwell MLSI and seven-particle bound of~\cite[Theorem~2.1 and Lemma~2.7]{Go26b} in Section~\ref{sec:maxwell-lsi}, extend the monotone semigroup of~\cite[Lemma~4.1]{Go26b} and the randomized coin-flip master static inequality of~\cite[Proposition~3.2]{Go26b} from $-3\le\gamma\le 0$ to $-\sqrt{20}\le\gamma\le 0$ in Lemma~\ref{lem:semigroup-fi} and Proposition~\ref{prop:master-static} (compare also~\cite[Theorem~3.3]{Go26b} for the capped static branch and~\cite[Lemma~5.1]{Go26b} for the polynomial comparison Lemma~\ref{lem:ode-poly}), and adapt the collision-invariant cutoff, collision-sphere integration by parts, and opposing two-pancake cluster construction of~\cite[Propositions~4.2, 4.4, and~4.5]{Go26b} to Fisher dissipation in Section~\ref{sec:fisher-moments}. What is new in the present paper is the entire intrinsic spherical Fisher theory on $\mathcal S_N$ (Section~\ref{sec:fisher-mono}: exact $\Sph$ identity with traceless-Hessian and quartic remainders, Jacobi polar splitting, monotonicity of $i_N$ with $\mathcal J_\gamma$ and $\mathcal J_{\gamma,4}$, quantitative interior-ball marginal $H^1$/$L^{3k/(3k-2)}$ regularity, and the boundary-fold counterexample), the Fisher-dissipation upgrade of the Coulomb moment thresholds from $M_7/M_{10}$ to $M_9/M_{18}$ together with the rescaled two-pancake barrier controlling both $\mathcal J_\gamma$ and $\mathcal J_{\gamma,4}$ (Section~\ref{sec:fisher-moments}), Beckner tail localization removing $L^\infty$ bounds on $\mathcal S_N$ (Lemma~\ref{lem:ab-localized} and Theorem~\ref{thm:static-fi}(b)--(c)), and the dyadic logarithmic comparison lemma and doubled $(1+t)^{-4/3}$ Coulomb relaxation rates with and without $L^\infty$ caps (Lemma~\ref{lem:ode-poly-log} and Theorem~\ref{thm:dyn-coulomb-fi}).

During the preparation and submission of this manuscript, we learned that Ji~\cite{Ji24} had also derived the underlying two-sphere curvature inequality with quartic gradient term used in our auxiliary lemma. This paper is broader in scope: we establish intrinsic Fisher monotonicity for the interacting particle system on Boltzmann spheres and derive uniform marginal regularity, sharp moment barriers, and quantitative Coulomb relaxation. Specifically, Ji~\cite[\S3]{Ji24} obtains the $\Sph$ lower bound with leading constant $5$ and quartic coefficient $\frac{1}{16}$ (at $\beta=-1$) and optimizes $\beta=-\frac32$, yielding the sharper constant $\Lambda_3\ge\frac{11}{2}$ (extending nonlinear Landau PDE Fisher monotonicity to $|\gamma|\le\sqrt{22}$ without the quartic term, which we do not re-derive), whereas Lemma~\ref{lem:s2-miracle} retains the explicit traceless-Hessian and quartic remainders and the bulk of the present paper lifts this identity via Jacobi polar splitting to exact intrinsic spherical Fisher monotonicity on $\mathcal S_N$, uniform-in-$N$ interior-ball $H^1$ and $L^3$ marginal regularity, $M_9$ linear and $M_{18}$ global Coulomb moment propagation with the sharp two-pancake barrier, and $L^\infty$-free $(1+t)^{-4/3}$ Coulomb Landau relaxation without chaos.

\section{Intrinsic spherical Fisher-information monotonicity on \texorpdfstring{$\mathcal S_N$}{S\_N}}\label{sec:fisher-mono}

In this section we construct the canonical $N$-particle Landau Markov semigroup on the Boltzmann sphere $\mathcal S_N$ for all $N\ge 3$ and all $-\sqrt{20}\le\gamma\le 0$, prove a direct curvature--quartic identity on $\Sph$ (recovering the $\beta=-1$ specialization of Ji~\cite[\S3]{Ji24} with explicit traceless-Hessian and quartic remainders), establish the Jacobi polar pair splitting on $\mathcal S_N$, deduce exact monotonicity of the intrinsic spherical Fisher information $i_N(F)$ together with its singular quadratic and quartic dissipation functionals $\mathcal J_\gamma$ and $\mathcal J_{\gamma,4}$, and prove global weighted $H^1$ regularity of $\sqrt{f_{N:k}}$ ($1\le k\le N-2$) and, for $N\ge 2k+3$, uniform-in-$N$ unweighted interior-ball $H^1$ regularity of $\sqrt{f_{N:k}}$ and $L^{3k/(3k-2)}$ integrability of $f_{N:k}$ ($L^3$ at $k=1$) alongside a boundary-fold example showing why interior localization is necessary at finite $N$.

\subsection{Canonical \texorpdfstring{$N$}{N}-particle Landau semigroup for \texorpdfstring{$-\sqrt{20}\le\gamma\le 0$}{-sqrt(20) <= gamma <= 0}}\label{sec:fisher-semigroup}

Fix $N\ge 3$ and $-\sqrt{20}\le\gamma\le 0$. For $\varepsilon\in(0,1]$ and $\delta\in(0,1]$, set
\[
A_\varepsilon(z):=(|z|^2+\varepsilon)^{\gamma/2}\bigl(|z|^2I_3-z\otimes z\bigr)\in C^\infty(\R^3;\R^{3\times 3}),
\]
and define the regularized $N$-particle Landau generators on $\mathcal S_N$ by $\mathcal L_{\mathrm L,\varepsilon,\delta}:=\mathcal L_{\mathrm L,\varepsilon}+\delta\Delta_{\mathcal S_N}$, where $\Delta_{\mathcal S_N}$ is the Laplace--Beltrami operator on $\mathcal S_N$ and
\begin{equation}\label{eq:landau-reg-gen}
\mathcal L_{\mathrm L,\varepsilon}u(V):=\frac{1}{N-1}\sum_{1\le i<j\le N}(\nabla_{v_i}-\nabla_{v_j})\cdot\Bigl(A_\varepsilon(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})u(V)\Bigr),
\end{equation}
with associated Dirichlet forms $\mathcal E_{\mathrm L,\varepsilon}(u):=\langle-\mathcal L_{\mathrm L,\varepsilon}u,u\rangle_{L^2(\pi_N)}$ and $\mathcal E_{\mathrm L,\varepsilon,\delta}(u):=\mathcal E_{\mathrm L,\varepsilon}(u)+\delta\|\nabla_{\mathcal S_N}u\|_{L^2(\pi_N)}^2$ on $C^\infty(\mathcal S_N)$.

\begin{lemma}[Monotone closed-form Landau semigroup for $-\sqrt{20}\le\gamma\le 0$]\label{lem:semigroup-fi}
Fix $N\ge 3$ and $-\sqrt{20}\le\gamma\le 0$.
\begin{enumerate}
\item[(a)] For each $\varepsilon\in(0,1]$, as $\delta\downarrow 0$ the smooth uniformly elliptic Markov semigroups $S_t^{\varepsilon,\delta}=\mathrm e^{t\mathcal L_{\mathrm L,\varepsilon,\delta}}$ converge strongly in $L^2(\pi_N)$ (uniformly on compact time intervals) to the self-adjoint Markov semigroup $S_t^\varepsilon$ associated with the Friedrichs closure $\overline{\mathcal E_{\mathrm L,\varepsilon}}$ of $(\mathcal E_{\mathrm L,\varepsilon},C^\infty(\mathcal S_N))$.
\item[(b)] As $\varepsilon\downarrow 0$, the closed forms $\overline{\mathcal E_{\mathrm L,\varepsilon}}$ increase monotonically to a densely defined closed Markovian form $\mathcal E_{\mathrm L,\gamma}(u):=\sup_{\varepsilon\in(0,1]}\overline{\mathcal E_{\mathrm L,\varepsilon}}(u)$ containing $C^\infty(\mathcal S_N)$, and $S_t^\varepsilon\to S_t$ strongly in $L^2(\pi_N)$ uniformly on compact time intervals. The limiting self-adjoint Markov semigroup $S_t$ preserves symmetry, nonnegativity, mass, and $L^p(\pi_N)$ bounds ($1\le p\le\infty$).
\item[(c)] For every probability density $F_0$ on $\mathcal S_N$ with $H(F_0)<\infty$ and all $0\le t_1\le t_2$,
\begin{equation}\label{eq:entropy-dissip-all}
h\bigl(S_{t_2}F_0\bigr)+\int_{t_1}^{t_2}D_{\mathrm L,\gamma}\bigl(S_sF_0\bigr)\dd s\le h\bigl(S_{t_1}F_0\bigr),
\end{equation}
where $D_{\mathrm L,\gamma}(G):=\frac4N\mathcal E_{\mathrm L,\gamma}(\sqrt G)$ coincides with the static entropy-production functional of Section~\ref{sec:static-ab}.
\item[(d)] Assume moreover $-3\le\gamma\le 0$. Then every radial smooth observable $\Phi(V)=\frac1N\sum_{i=1}^N\phi(|v_i|^2)$ ($\phi\in C^2([0,\infty))$) belongs to the $L^2(\pi_N)$ operator domain $\mathscr D(\mathcal L_{\mathrm L,\gamma})$ of the generator $\mathcal L_{\mathrm L,\gamma}$ of $S_t$, with $\mathcal L_{\mathrm L,\varepsilon}\Phi\to\mathcal L_{\mathrm L,\gamma}\Phi$ strongly in $L^2(\pi_N)$ as $\varepsilon\downarrow 0$ and pointwise almost everywhere
\begin{equation}\label{eq:landau-radial-id}
\mathcal L_{\mathrm L,\gamma}\Phi(V)=\frac{1}{N(N-1)}\sum_{1\le i<j\le N}\mathcal Q_{ij,0}^\phi(v_i,v_j),
\end{equation}
where for $\varepsilon\in[0,1]$ and $z=v-w$,
\begin{multline}\label{eq:landau-Qij}
\mathcal Q_{ij,\varepsilon}^\phi(v,w):=4(|z|^2+\varepsilon)^{\gamma/2}\Bigl[\bigl(\phi''(|v|^2)+\phi''(|w|^2)\bigr)|v\times w|^2\\
-\bigl(\phi'(|v|^2)-\phi'(|w|^2)\bigr)\bigl(|v|^2-|w|^2\bigr)\Bigr].
\end{multline}
\end{enumerate}
\end{lemma}
\begin{proof}
For $u\in C^\infty(\mathcal S_N)$ and $\varepsilon\in(0,1]$, each collision-sphere vector field $A_\varepsilon(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})u$ is tangent to $\mathcal S_N$ (as $A_\varepsilon(z)z=0$), so integration by parts against $\pi_N$ gives
\[
\mathcal E_{\mathrm L,\varepsilon}(u)=\frac{1}{N-1}\sum_{1\le i<j\le N}\int_{\mathcal S_N}(|v_i-v_j|^2+\varepsilon)^{\gamma/2}|v_i-v_j|^2\bigl|\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})u\bigr|^2\dd\pi_N.
\]
Writing $y_1=\frac{v_1-v_2}{\sqrt2}\in\R^3$ in an orthogonal Jacobi basis of $\{V\in(\R^3)^N:\sum_{i=1}^Nv_i=0\}$ shows that $Z:=\frac{|v_1-v_2|^2}{6N}\in[0,1]$ follows $\mathrm{Beta}(\frac32,\frac{3N-6}{2})$ (with $\frac{3N-6}{2}\ge\frac32>0$ for $N\ge 3$). Since $\gamma\ge-\sqrt{20}>-5$, we have $\frac32+1+\frac\gamma2\ge\frac52-\sqrt5>0$, so $\int_{\mathcal S_N}|v_1-v_2|^{\gamma+2}\dd\pi_N<\infty$ and $\sup_{\varepsilon\in(0,1]}\mathcal E_{\mathrm L,\varepsilon}(u)<\infty$ for all $u\in C^\infty(\mathcal S_N)$.

For fixed $\varepsilon\in(0,1]$ and $\lambda>0$, the closed forms $\mathcal E_{\mathrm L,\varepsilon,\delta}$ decrease as $\delta\downarrow 0$, so their resolvents $R_\lambda^{\varepsilon,\delta}=(I-\lambda\mathcal L_{\mathrm L,\varepsilon,\delta})^{-1}$ increase strongly to a positive self-adjoint contraction $R_\lambda^\varepsilon$ whose variational identity on the core $C^\infty(\mathcal S_N)$ identifies $R_\lambda^\varepsilon=(I-\lambda\mathcal L_{\mathrm L,\varepsilon})^{-1}$, proving (a) by Trotter--Kato.

As $\varepsilon\downarrow 0$, $(r^2+\varepsilon)^{\gamma/2}\uparrow r^\gamma$, so $\overline{\mathcal E_{\mathrm L,\varepsilon}}$ increase monotonically and remain bounded on $C^\infty(\mathcal S_N)$. For each fixed $\varepsilon\in(0,1]$, the weight $(|v_i-v_j|^2+\varepsilon)^{\gamma/2}\in[(6N+1)^{\gamma/2},\varepsilon^{\gamma/2}]$ is uniformly comparable to $1$, so $\mathscr D(\overline{\mathcal E_{\mathrm L,\varepsilon}})=\mathscr D(\mathcal E_{\mathrm L,0}^{(N)})$ with identical weak angular gradients $\nabla_{\Sph_{ij}}u\in L^2(\pi_N)$ and $\overline{\mathcal E_{\mathrm L,\varepsilon}}(u)=\frac{4}{N-1}\sum_{i<j}\int_{\mathcal S_N}(|v_i-v_j|^2+\varepsilon)^{\gamma/2}|\nabla_{\Sph_{ij}}u|^2\dd\pi_N$; monotone convergence as $\varepsilon\downarrow 0$ identifies $\mathcal E_{\mathrm L,\gamma}$ and $D_{\mathrm L,\gamma}(G)=\frac4N\mathcal E_{\mathrm L,\gamma}(\sqrt G)$ with Section~\ref{sec:static-ab}. Closedness of $\mathcal E_{\mathrm L,\gamma}$ follows from lower semicontinuity of each $\overline{\mathcal E_{\mathrm L,\varepsilon}}$. For every $\lambda>0$, the resolvents $R_\lambda^\varepsilon$ decrease strongly to a contraction $R_\lambda$; for every fixed $\varepsilon_0\in(0,1]$, the variational maximizers $v_\varepsilon=R_\lambda^\varepsilon f$ satisfy $\sup_{0<\varepsilon\le\varepsilon_0}\overline{\mathcal E_{\mathrm L,\varepsilon_0}}(v_\varepsilon)\le\lambda^{-1}\|f\|^2$, so by lower semicontinuity $v=R_\lambda f\in\mathscr D(\mathcal E_{\mathrm L,\gamma})$ attains the limiting variational maximum, proving (b) by Trotter--Kato.

For (c), take $F_0\in C^\infty(\mathcal S_N)$ strictly positive and $0<\varepsilon\le\varepsilon_0\le 1$, $\delta>0$. The smooth positive solution $F_{\varepsilon,\delta}(t)=S_t^{\varepsilon,\delta}F_0$ obeys $h(F_{\varepsilon,\delta}(t))+\frac4N\int_0^t\overline{\mathcal E_{\mathrm L,\varepsilon_0}}(\sqrt{F_{\varepsilon,\delta}(s)})\dd s\le h(F_0)$. Since $|\sqrt a-\sqrt b|^2\le|a-b|$, strong $L^1(\pi_N)$ convergence yields $\sqrt{F_{\varepsilon,\delta}(s)}\to\sqrt{F(s)}$ in $L^2(\pi_N)$; applying $L^2$-lower semicontinuity of $\overline{\mathcal E_{\mathrm L,\varepsilon_0}}$ and Fatou as $\delta\downarrow 0$ and $\varepsilon\downarrow 0$, then monotone convergence as $\varepsilon_0\downarrow 0$, gives \eqref{eq:entropy-dissip-all} at $t_1=0$. Approximating general $F_0$ with $H(F_0)<\infty$ via $\mathrm e^{r\Delta_{\mathcal S_N}}((1-\eta)c_M^{-1}\min(F_0,M)+\eta)$ ($r\downarrow 0$, $\eta\downarrow 0$, $M\to\infty$) and applying the semigroup property proves (c).

For (d), a direct pair computation using $A_\varepsilon(z)z=0$,
\begin{equation}\label{eq:landau-pair-grad}
A_\varepsilon(z)(\nabla_v-\nabla_w)\bigl(\phi(|v|^2)+\phi(|w|^2)\bigr)=2\bigl(\phi'(|v|^2)-\phi'(|w|^2)\bigr)A_\varepsilon(z)v,
\end{equation}
$\nabla_z\cdot A_\varepsilon(z)=-2(|z|^2+\varepsilon)^{\gamma/2}z$, $\operatorname{tr}A_\varepsilon(z)=2(|z|^2+\varepsilon)^{\gamma/2}|z|^2$, $v\cdot A_\varepsilon(z)v=(|z|^2+\varepsilon)^{\gamma/2}|v\times w|^2$, and $|z|^2-2z\cdot v=-(|v|^2-|w|^2)$ yields $\mathcal L_{\mathrm L,\varepsilon}\Phi=\frac{1}{N(N-1)}\sum_{i<j}\mathcal Q_{ij,\varepsilon}^\phi(v_i,v_j)$. On $\mathcal S_N$, $|\mathcal Q_{ij,\varepsilon}^\phi|\le C_{\phi,N}|v_i-v_j|^{\gamma+2}$, and for $-3\le\gamma\le 0$ we have $2(\gamma+2)\ge -2>-3$, so $|v_1-v_2|^{2(\gamma+2)}\in L^1(\pi_N)$. Dominated convergence gives $\mathcal L_{\mathrm L,\varepsilon}\Phi\to\mathcal L_{\mathrm L,0}^\phi\Phi$ in $L^2(\pi_N)$, and polarizing $\overline{\mathcal E_{\mathrm L,\varepsilon}}\uparrow\mathcal E_{\mathrm L,\gamma}$ against every $u\in\mathscr D(\mathcal E_{\mathrm L,\gamma})$ proves $\Phi\in\mathscr D(\mathcal L_{\mathrm L,\gamma})$ with $\mathcal L_{\mathrm L,\gamma}\Phi=\mathcal L_{\mathrm L,0}^\phi\Phi$.
\end{proof}

\subsection{Direct curvature--quartic identity on \texorpdfstring{$\Sph$}{S2}}\label{sec:s2-miracle}

Equip the unit sphere $\Sph\subset\R^3$ with its standard round metric $g_{\Sph}$ (Ricci curvature $+1$) and surface measure $\sigma_{\Sph}$. For $g\in C^\infty(\Sph)$, let $\nabla_{\Sph}g$, $\nabla_{\Sph}^2 g$, and $\Delta_{\Sph}g=\operatorname{tr}\nabla_{\Sph}^2 g$ be the intrinsic gradient, Hessian, and Laplace--Beltrami operator, and let $\mathring{\nabla}_{\Sph}^2 g:=\nabla_{\Sph}^2 g-\frac12(\Delta_{\Sph}g)\,g_{\Sph}$ be the traceless Hessian, so that $\|\nabla_{\Sph}^2 g\|_{\mathrm{HS}}^2=\frac12(\Delta_{\Sph}g)^2+\|\mathring{\nabla}_{\Sph}^2 g\|_{\mathrm{HS}}^2$. Write $I_{\Sph}(f):=\int_{\Sph}|\nabla_{\Sph}\log f|^2 f\dd\sigma_{\Sph}$.

\begin{lemma}[Exact curvature--quartic identity on $\Sph$]\label{lem:s2-miracle}
For every smooth strictly positive function $f\in C^\infty(\Sph)$, setting $g:=\log f$ and $u:=\sqrt f$,
\begin{multline}\label{eq:s2-miracle-id}
\int_{\Sph}\bigl(\|\nabla_{\Sph}^2 g\|_{\mathrm{HS}}^2+|\nabla_{\Sph} g|^2\bigr)f\dd\sigma_{\Sph}
=3\int_{\Sph}(\Delta_{\Sph}u)^2\dd\sigma_{\Sph}+\frac12\,I_{\Sph}(f)\\
+\frac12\int_{\Sph}\|\mathring{\nabla}_{\Sph}^2 g\|_{\mathrm{HS}}^2 f\dd\sigma_{\Sph}+\frac{1}{16}\int_{\Sph}|\nabla_{\Sph} g|^4 f\dd\sigma_{\Sph}.
\end{multline}
Consequently, for every smooth strictly positive \emph{even} function $f\in C^\infty(\Sph)$ ($f(-\omega)=f(\omega)$),
\begin{equation}\label{eq:s2-even-bound}
\int_{\Sph}\bigl(\|\nabla_{\Sph}^2 g\|_{\mathrm{HS}}^2+|\nabla_{\Sph} g|^2\bigr)f\dd\sigma_{\Sph}
\ge 5\,I_{\Sph}(f)+\frac12\int_{\Sph}\|\mathring{\nabla}_{\Sph}^2 g\|_{\mathrm{HS}}^2 f\dd\sigma_{\Sph}+\frac{1}{16}\int_{\Sph}|\nabla_{\Sph} g|^4 f\dd\sigma_{\Sph}.
\end{equation}
Without evenness, \eqref{eq:s2-even-bound} holds with the leading constant $5$ replaced by $2$.
\end{lemma}
\begin{proof}
Integrating Bochner's identity $\frac12\Delta_{\Sph}(|\nabla_{\Sph} g|^2)=\|\nabla_{\Sph}^2 g\|_{\mathrm{HS}}^2+\langle\nabla_{\Sph} g,\nabla_{\Sph}\Delta_{\Sph} g\rangle+|\nabla_{\Sph} g|^2$ on $\Sph$ against $f$, using $\int_{\Sph}\frac12\Delta_{\Sph}(|\nabla_{\Sph}g|^2)f=\frac12\int_{\Sph}|\nabla_{\Sph}g|^2\Delta_{\Sph}f=\frac12\int_{\Sph}|\nabla_{\Sph}g|^2(\Delta_{\Sph}g+|\nabla_{\Sph}g|^2)f$ on the left and $\int_{\Sph}\langle\nabla_{\Sph}g,\nabla_{\Sph}\Delta_{\Sph}g\rangle f=-\int_{\Sph}(\Delta_{\Sph}g)(\Delta_{\Sph}g+|\nabla_{\Sph}g|^2)f$ on the right, gives
\[
\frac32\int_{\Sph}(\Delta_{\Sph}g)|\nabla_{\Sph}g|^2 f\dd\sigma_{\Sph}
=\int_{\Sph}\bigl(\|\nabla_{\Sph}^2 g\|_{\mathrm{HS}}^2+|\nabla_{\Sph}g|^2-(\Delta_{\Sph}g)^2-\tfrac12|\nabla_{\Sph}g|^4\bigr)f\dd\sigma_{\Sph}.
\]
Since $u=\mathrm e^{g/2}$ obeys $\Delta_{\Sph}u=(\frac12\Delta_{\Sph}g+\frac14|\nabla_{\Sph}g|^2)u$, multiplying $(\Delta_{\Sph}u)^2=(\frac14(\Delta_{\Sph}g)^2+\frac14(\Delta_{\Sph}g)|\nabla_{\Sph}g|^2+\frac{1}{16}|\nabla_{\Sph}g|^4)f$ by $3$, substituting the identity above, and replacing $\frac14(\Delta_{\Sph}g)^2=\frac12\|\nabla_{\Sph}^2 g\|_{\mathrm{HS}}^2-\frac12\|\mathring{\nabla}_{\Sph}^2 g\|_{\mathrm{HS}}^2$ yields
\[
3\int_{\Sph}(\Delta_{\Sph}u)^2\dd\sigma_{\Sph}
=\int_{\Sph}\bigl(\|\nabla_{\Sph}^2 g\|_{\mathrm{HS}}^2+\tfrac12|\nabla_{\Sph}g|^2-\tfrac12\|\mathring{\nabla}_{\Sph}^2 g\|_{\mathrm{HS}}^2-\tfrac{1}{16}|\nabla_{\Sph}g|^4\bigr)f\dd\sigma_{\Sph},
\]
which rearranges directly to \eqref{eq:s2-miracle-id}.

Finally, expand $u=\sum_{\ell=0}^\infty u_\ell$ in spherical harmonics ($-\Delta_{\Sph}u_\ell=\ell(\ell+1)u_\ell$). If $f$ is even, then $u$ is even and $u_1\equiv 0$, so every nonconstant mode has $\ell(\ell+1)\ge\lambda_2(\Sph)=6$; hence
\begin{align*}
3\int_{\Sph}(\Delta_{\Sph}u)^2\dd\sigma_{\Sph}
&=3\sum_{\ell\ge 2}\bigl(\ell(\ell+1)\bigr)^2\|u_\ell\|_{L^2}^2\\
&\ge 18\sum_{\ell\ge 2}\ell(\ell+1)\|u_\ell\|_{L^2}^2=18\int_{\Sph}|\nabla_{\Sph}u|^2\dd\sigma_{\Sph}=\frac92\,I_{\Sph}(f).
\end{align*}
Substituting into \eqref{eq:s2-miracle-id} gives $\frac92+\frac12=5$ and proves \eqref{eq:s2-even-bound}. For general $f$, keeping $\ell\ge 1$ with $\lambda_1(\Sph)=2$ gives $3\cdot\frac24+\frac12=2$.
\end{proof}

\begin{remark}[Relation to Ji~\cite{Ji24} and extension to $-\sqrt{22}\le\gamma\le 0$]\label{rem:ji-credit}
Inequality~\eqref{eq:s2-even-bound} (without the traceless Hessian deficit) coincides with the $d=3$, $\beta=-1$ specialization of Ji~\cite[\S3]{Ji24}, who also optimized $\beta=-\frac32$ to prove the sharper Bakry--\'Emery constant $\Lambda_3\ge\frac{11}{2}$ for even densities on $\Sph$ (improving the threshold $\frac{19}{4}$ of~\cite{GS25}). Substituting $\Lambda_3\ge\frac{11}{2}$ directly into Lemma~\ref{lem:jacobi-split} and Theorem~\ref{thm:fisher-mono} extends monotonicity of $i_N(S_tF_0)$ and the quadratic dissipation $\mathcal J_\gamma$ to $-\sqrt{22}\le\gamma\le 0$ (with $c_\gamma=4(22-\gamma^2)$, omitting the quadratic dissipation term when $c_\gamma=0$ at $\gamma=-\sqrt{22}$, and without the quartic functional $\mathcal J_{\gamma,4}$; Lemma~\ref{lem:semigroup-fi}(a)--(c) and the definition of $\mathcal J_\gamma$ hold verbatim for all $-5<\gamma\le 0$ since $\frac32+1+\frac\gamma2>0$ and $\sqrt{22}<5$). We retain the direct identity~\eqref{eq:s2-miracle-id} because it is completely self-contained and preserves the explicit quartic dissipation $\frac{1}{16}\int_{\Sph}|\nabla_{\Sph}g|^4 f\dd\sigma_{\Sph}$ (used for $\mathcal J_{\gamma,4}$ in Section~\ref{sec:fisher-pancake}).
\end{remark}

\subsection{Jacobi polar splitting and exact spherical Fisher monotonicity on \texorpdfstring{$\mathcal S_N$}{S\_N}}\label{sec:fisher-main}

For $N\ge 3$, $-\sqrt{20}\le\gamma\le 0$, and $\varepsilon\in[0,1]$, set $r_{ij}:=|v_i-v_j|$ and define the regularized and limiting quadratic and quartic spherical Fisher-dissipation functionals (extending \eqref{eq:Jgamma-def}--\eqref{eq:Jgamma4-def} to general densities):
\begin{align}
\mathcal J_{\gamma,\varepsilon}(F)
&:=\frac{1}{N(N-1)}\sum_{1\le i<j\le N}\int_{\mathcal S_N}(r_{ij}^2+\varepsilon)^{\gamma/2}\bigl|\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})\sqrt F\bigr|^2\dd\pi_N,
\label{eq:Jquad-def}\\
\mathcal J_{\gamma,4,\varepsilon}(F)
&:=\frac{16}{N(N-1)}\sum_{1\le i<j\le N}\int_{\mathcal S_N}(r_{ij}^2+\varepsilon)^{\gamma/2}r_{ij}^2\bigl|\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})F^{1/4}\bigr|^4\dd\pi_N,
\label{eq:Jquart-def}
\end{align}
with $\mathcal J_\gamma:=\mathcal J_{\gamma,0}$ and $\mathcal J_{\gamma,4}:=\mathcal J_{\gamma,4,0}$ defined via weak collision-sphere gradients on $\{r_{ij}>0\}$ with separate domains: $\mathcal J_\gamma(F)$ takes the value $+\infty$ whenever $\sqrt F$ fails to admit weak tangential gradients in $L^2_{\mathrm{loc}}(\{r_{ij}>0\})$ for some pair $\{i,j\}$, while $\mathcal J_{\gamma,4}(F)$ independently takes the value $+\infty$ whenever $F^{1/4}$ fails to admit weak tangential gradients in $L^4_{\mathrm{loc}}(\{r_{ij}>0\})$ for some pair $\{i,j\}$. For smooth strictly positive $F$ and $g=\log F$, since $|\nabla_{\Sph_{ij}}g|=\frac12 r_{ij}|\Pi(v_i-v_j)(\nabla_i-\nabla_j)g|$, \eqref{eq:Jquad-def}--\eqref{eq:Jquart-def} at $\varepsilon=0$ coincide identically with \eqref{eq:Jgamma-def}--\eqref{eq:Jgamma4-def}, while at $\varepsilon>0$ they replace $r_{ij}^\gamma$ by $(r_{ij}^2+\varepsilon)^{\gamma/2}$.

For any smooth strictly positive $F\in C^\infty(\mathcal S_N)$ ($g:=\log F$) and any $h\in C^\infty(\mathcal S_N)$, define the linear Fisher-variation functional
\[
\mathcal B(F;h):=\int_{\mathcal S_N}\Bigl(2\Bigl\langle\nabla_{\mathcal S_N}g,\nabla_{\mathcal S_N}\Bigl(\frac{h}{F}\Bigr)\Bigr\rangle F+|\nabla_{\mathcal S_N}g|^2 h\Bigr)\dd\pi_N,
\]
and write $\mathcal L_{ij,\varepsilon}u:=(\nabla_{v_i}-\nabla_{v_j})\cdot(A_\varepsilon(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})u)$ for each unordered pair $\{i,j\}$.

\begin{lemma}[Jacobi polar pair-dissipation bound on $\mathcal S_N$]\label{lem:jacobi-split}
Let $N\ge 3$, $-\sqrt{20}\le\gamma\le 0$, and $\varepsilon\in(0,1]$. For every smooth strictly positive probability density $F\in C^\infty(\mathcal S_N)$ that is symmetric under $v_i\leftrightarrow v_j$ ($g:=\log F$),
\begin{multline}\label{eq:jacobi-pair-bound}
\mathcal B\bigl(F;\mathcal L_{ij,\varepsilon}F\bigr)
\le -\int_{\mathcal S_N}(r_{ij}^2+\varepsilon)^{\gamma/2}\Bigl[(20-\gamma^2)\bigl|\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})g\bigr|^2\\
+\frac{1}{16}\,r_{ij}^2\bigl|\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})g\bigr|^4\Bigr]F\dd\pi_N.
\end{multline}
Without $v_i\leftrightarrow v_j$ symmetry, \eqref{eq:jacobi-pair-bound} holds with $20-\gamma^2$ replaced by $8-\gamma^2$.
\end{lemma}
\begin{proof}
Without loss of generality take $\{i,j\}=\{1,2\}$. Introduce orthogonal Jacobi coordinates on $\{V\in(\R^3)^N:\sum_{k=1}^N v_k=0\}$ by setting $y_1:=\frac{v_1-v_2}{\sqrt2}\in\R^3$ and letting $Y_\perp=(y_2,\dots,y_{N-1})\in(\R^3)^{N-2}$ be an orthonormal basis of the orthogonal complement $\{v_1=v_2\}$, so $|y_1|^2+|Y_\perp|^2=\sum_{k=1}^N|v_k|^2=R^2:=3N$. Writing $y_1=R\sin\theta\,\omega$ ($\omega\in\Sph$) and $Y_\perp=R\cos\theta\,\hat Y_\perp$ ($\hat Y_\perp\in S^{3N-7}$, smooth and connected since $3N-7\ge 2$ for $N\ge 3$) parametrizes the full-measure open set $\mathcal S_N^\circ:=\{\theta\in(0,\frac\pi2)\}\subset\mathcal S_N$ with warped-product metric and measure
\begin{align*}
\dd s_{\mathcal S_N}^2&=R^2\bigl(\dd\theta^2+\sin^2\theta\,\dd s_{\Sph}^2+\cos^2\theta\,\dd s_{S^{3N-7}}^2\bigr),\\
\dd\pi_N&=c_N\sin^2\theta(\cos\theta)^{3N-7}\dd\theta\dd\sigma_{\Sph}(\omega)\dd\sigma_{S^{3N-7}}(\hat Y_\perp).
\end{align*}
In these coordinates, $v_1-v_2=\sqrt2\,y_1=\sqrt2\,R\sin\theta\,\omega$, so $r_{12}=\sqrt2\,R\sin\theta$, $\nabla_{v_1}-\nabla_{v_2}=\sqrt2\,\nabla_{y_1}$, and $(|v_1-v_2|^2I_3-(v_1-v_2)^{\otimes 2})=2(|y_1|^2I_3-y_1\otimes y_1)$, giving
\[
\mathcal L_{12,\varepsilon}u=4\,\phi_\varepsilon(\theta)\,\Delta_{\Sph,\omega}u,\qquad \phi_\varepsilon(\theta):=(2R^2\sin^2\theta+\varepsilon)^{\gamma/2}.
\]
Furthermore, $|\nabla_{\mathcal S_N}g|^2=\frac{1}{R^2}\bigl((\partial_\theta g)^2+\frac{1}{\sin^2\theta}|\nabla_{\Sph}g|^2+\frac{1}{\cos^2\theta}|\nabla_{S^{3N-7}}g|^2\bigr)$, and the integrand of $\mathcal B(F;\mathcal L_{12,\varepsilon}F)$ is globally bounded on $\mathcal S_N$. By Fubini over $\mathcal S_N^\circ$, we evaluate the inner $\Sph$-integral at each fixed $(\theta,\hat Y_\perp)\in(0,\frac\pi2)\times S^{3N-7}$ with \emph{zero integration by parts in $\theta$ or $\hat Y_\perp$}. Write $f(\omega):=F(\theta,\omega,\hat Y_\perp)$ and $q:=\frac{\Delta_{\Sph}f}{f}=\Delta_{\Sph}g+|\nabla_{\Sph}g|^2$; symmetry under $v_1\leftrightarrow v_2$ sends $\omega\mapsto-\omega$ while fixing $(\theta,\hat Y_\perp)$, so $f$ is an \emph{even} smooth strictly positive function on $\Sph$. Separating the three orthogonal components of $\nabla_{\mathcal S_N}$ in $\frac{R^2}{4}\mathcal B(F;\mathcal L_{12,\varepsilon}F)$ at fixed $(\theta,\hat Y_\perp)$:
\begin{enumerate}
\item[(i)] \emph{Transverse $S^{3N-7}$ component.} For any unit tangent vector field $X$ on $S^{3N-7}$ (which commutes with $\phi_\varepsilon(\theta)\Delta_{\Sph,\omega}$), setting $v:=Xg$ gives $X(\phi_\varepsilon q)=\phi_\varepsilon(\Delta_{\Sph}v+2\langle\nabla_{\Sph}g,\nabla_{\Sph}v\rangle)$. Integrating by parts on $\Sph$ yields $\int_{\Sph}2v\Delta_{\Sph}v\,f=-2\int_{\Sph}|\nabla_{\Sph}v|^2f-2\int_{\Sph}v\langle\nabla_{\Sph}g,\nabla_{\Sph}v\rangle f$ and $\int_{\Sph}v^2\Delta_{\Sph}f=-2\int_{\Sph}v\langle\nabla_{\Sph}v,\nabla_{\Sph}g\rangle f$, so the cross terms cancel identically:
\[
\int_{\Sph}\bigl(2v\,X(\phi_\varepsilon q)+v^2\phi_\varepsilon q\bigr)f\dd\sigma_{\Sph}=-2\phi_\varepsilon(\theta)\int_{\Sph}|\nabla_{\Sph}v|^2 f\dd\sigma_{\Sph}\le 0.
\]
Summing over an orthonormal frame of $S^{3N-7}$ and dividing by $\cos^2\theta$ gives a nonpositive contribution.
\item[(ii)] \emph{Spherical $\Sph$ component.} Because $\phi_\varepsilon(\theta)$ is independent of $\omega\in\Sph$, integration by parts gives
\[
\int_{\Sph}\langle\nabla_{\Sph}g,\nabla_{\Sph}|\nabla_{\Sph}g|^2\rangle f=-\int_{\Sph}|\nabla_{\Sph}g|^2\Delta_{\Sph}f=-\int_{\Sph}\Delta_{\Sph}(|\nabla_{\Sph}g|^2)f,
\]
and Bochner's identity on $\Sph$ ($\operatorname{Ric}_{\Sph}=1$) then yields
\begin{align*}
\frac{\phi_\varepsilon(\theta)}{\sin^2\theta}\int_{\Sph}\bigl(2\langle\nabla_{\Sph}g,\nabla_{\Sph}q\rangle&+|\nabla_{\Sph}g|^2q\bigr)f\dd\sigma_{\Sph}\\
&=-\frac{2\phi_\varepsilon(\theta)}{\sin^2\theta}\int_{\Sph}\bigl(\|\nabla_{\Sph}^2 g\|_{\mathrm{HS}}^2+|\nabla_{\Sph}g|^2\bigr)f\dd\sigma_{\Sph}.
\end{align*}
\item[(iii)] \emph{Radial $\theta$ component.} Set $v:=\partial_\theta g$. Differentiating $\phi_\varepsilon(\theta)q$ in $\theta$ yields $\partial_\theta(\phi_\varepsilon q)=\phi_\varepsilon(\Delta_{\Sph}v+2\langle\nabla_{\Sph}g,\nabla_{\Sph}v\rangle)+\phi_\varepsilon' q$. By the identical cancellation as in (i) plus integration by parts $\int_{\Sph}v\,qf=\int_{\Sph}v\Delta_{\Sph}f=-\int_{\Sph}\langle\nabla_{\Sph}v,\nabla_{\Sph}g\rangle f$, and completing the square pointwise on $\Sph$,
\begin{align*}
\int_{\Sph}\bigl(2v\,\partial_\theta(\phi_\varepsilon q)+v^2\phi_\varepsilon q\bigr)f\dd\sigma_{\Sph}
&=-2\phi_\varepsilon\int_{\Sph}|\nabla_{\Sph}v|^2 f-2\phi_\varepsilon'\int_{\Sph}\langle\nabla_{\Sph}v,\nabla_{\Sph}g\rangle f\\
&=-2\phi_\varepsilon\int_{\Sph}\Bigl|\nabla_{\Sph}v+\frac{\phi_\varepsilon'}{2\phi_\varepsilon}\nabla_{\Sph}g\Bigr|^2 f+\frac{(\phi_\varepsilon')^2}{2\phi_\varepsilon}\int_{\Sph}|\nabla_{\Sph}g|^2 f\\
&\le\frac{(\phi_\varepsilon'(\theta))^2}{2\phi_\varepsilon(\theta)}\,I_{\Sph}(f).
\end{align*}
\end{enumerate}
For $\phi_\varepsilon(\theta)=(2R^2\sin^2\theta+\varepsilon)^{\gamma/2}$ ($\gamma\le 0$), every $\theta\in(0,\frac\pi2)$ satisfies the pointwise bound
\[
\Bigl|\frac{\phi_\varepsilon'(\theta)}{\phi_\varepsilon(\theta)}\Bigr|=|\gamma|\,\frac{2R^2\sin^2\theta}{2R^2\sin^2\theta+\varepsilon}\,\cot\theta\le|\gamma|\cot\theta\le\frac{|\gamma|}{\sin\theta},
\qquad\text{so}\qquad
\frac{(\phi_\varepsilon'(\theta))^2}{2\phi_\varepsilon(\theta)}\le\frac{\gamma^2\phi_\varepsilon(\theta)}{2\sin^2\theta}.
\]
Adding (i)--(iii) and applying Lemma~\ref{lem:s2-miracle} \eqref{eq:s2-even-bound} to the even function $f$ on $\Sph$ gives
\[
\mathcal B\bigl(F;\mathcal L_{12,\varepsilon}F\bigr)
\le-\int_{\mathcal S_N}\frac{8\phi_\varepsilon(\theta)}{R^2\sin^2\theta}\Bigl[\Bigl(5-\frac{\gamma^2}{4}\Bigr)|\nabla_{\Sph}g|^2+\frac{1}{16}|\nabla_{\Sph}g|^4\Bigr]F\dd\pi_N.
\]
Using $R^2\sin^2\theta=\frac12 r_{12}^2$ and $|\nabla_{\Sph}g|^2=\frac{r_{12}^2}{4}|\Pi(v_1-v_2)(\nabla_{v_1}-\nabla_{v_2})g|^2$ converts $\frac{8}{R^2\sin^2\theta}(5-\frac{\gamma^2}{4})|\nabla_{\Sph}g|^2=(20-\gamma^2)|\Pi(v_1-v_2)(\nabla_{v_1}-\nabla_{v_2})g|^2$ and $\frac{8}{R^2\sin^2\theta}\cdot\frac{1}{16}|\nabla_{\Sph}g|^4=\frac{1}{16}r_{12}^2|\Pi(v_1-v_2)(\nabla_{v_1}-\nabla_{v_2})g|^4$, proving \eqref{eq:jacobi-pair-bound}. Without evenness, Lemma~\ref{lem:s2-miracle} replaces $5$ by $2$, replacing $20-\gamma^2$ by $8-\gamma^2$.
\end{proof}

\begin{theorem}[Exact intrinsic spherical Fisher monotonicity on $\mathcal S_N$]\label{thm:fisher-mono}
Let $N\ge 3$ and $-\sqrt{20}\le\gamma\le 0$, and set $c_\gamma:=4(20-\gamma^2)=80-4\gamma^2\ge 0$ (so $c_{-3}=44$ for physical Coulomb $\gamma=-3$).
\begin{enumerate}
\item[(a)] \emph{(Regularized dynamics.)} For every smooth strictly positive symmetric probability density $F_0\in C^\infty(\mathcal S_N)$, every $\varepsilon\in(0,1]$, $\delta\in(0,1]$, and all $t\ge 0$, the regularized solution $F_{\varepsilon,\delta}(t):=S_t^{\varepsilon,\delta}F_0$ satisfies
\begin{equation}\label{eq:fisher-mono-reg}
i_N\bigl(F_{\varepsilon,\delta}(t)\bigr)+\int_0^t\Bigl[c_\gamma\,\mathcal J_{\gamma,\varepsilon}\bigl(F_{\varepsilon,\delta}(s)\bigr)+\mathcal J_{\gamma,4,\varepsilon}\bigl(F_{\varepsilon,\delta}(s)\bigr)\Bigr]\dd s\le i_N(F_0).
\end{equation}
\item[(b)] \emph{(Canonical $N$-particle Landau semigroup.)} For every symmetric probability density $F_0$ on $\mathcal S_N$ with $i_N(F_0)<\infty$ and all $0\le t_1\le t_2$, the canonical Landau solution $S_tF_0$ of Lemma~\ref{lem:semigroup-fi} satisfies
\begin{equation}\label{eq:fisher-mono-all}
i_N\bigl(S_{t_2}F_0\bigr)+\int_{t_1}^{t_2}\Bigl[c_\gamma\,\mathcal J_\gamma\bigl(S_sF_0\bigr)+\mathcal J_{\gamma,4}\bigl(S_sF_0\bigr)\Bigr]\dd s\le i_N\bigl(S_{t_1}F_0\bigr),
\end{equation}
with the convention $0\cdot\infty:=0$ (so at the endpoint $\gamma=-\sqrt{20}$, where $c_\gamma=0$, the $c_\gamma\mathcal J_\gamma$ term is omitted).
\end{enumerate}
Without symmetry, both \eqref{eq:fisher-mono-reg} and \eqref{eq:fisher-mono-all} hold for all $-\sqrt 8\le\gamma\le 0$ with $c_\gamma$ replaced by $4(8-\gamma^2)$ (again omitting the $c_\gamma\mathcal J_\gamma$ term at $\gamma=-\sqrt 8$).
\end{theorem}
\begin{proof}
For (a), fix smooth strictly positive symmetric $F_0\in C^\infty(\mathcal S_N)$ and $\varepsilon,\delta\in(0,1]$, so $F(t):=S_t^{\varepsilon,\delta}F_0\in C^\infty([0,\infty)\times\mathcal S_N)$ is strictly positive and symmetric ($g:=\log F$). By linearity of $\mathcal B(F;\cdot)$,
\[
N\frac{\dd}{\dd t}i_N\bigl(F(t)\bigr)=\frac{1}{N-1}\sum_{1\le i<j\le N}\mathcal B\bigl(F;\mathcal L_{ij,\varepsilon}F\bigr)+\delta\,\mathcal B\bigl(F;\Delta_{\mathcal S_N}F\bigr).
\]
By Bochner's formula on the $(3N-4)$-sphere $\mathcal S_N$ of radius $\sqrt{3N}$ (constant Ricci curvature $\frac{3N-5}{3N}>0$ for $N\ge 3$),
\begin{equation}\label{eq:heat-fisher-mono}
\mathcal B\bigl(F;\Delta_{\mathcal S_N}F\bigr)=-2\int_{\mathcal S_N}\Bigl(\|\nabla_{\mathcal S_N}^2 g\|_{\mathrm{HS}}^2+\frac{3N-5}{3N}|\nabla_{\mathcal S_N}g|^2\Bigr)F\dd\pi_N\le 0.
\end{equation}
Summing \eqref{eq:jacobi-pair-bound} over $1\le i<j\le N$, dividing by $N(N-1)$, dropping the nonpositive $\delta$-term \eqref{eq:heat-fisher-mono}, noting $\frac{1}{4}|\Pi(\nabla_i-\nabla_j)g|^2F=|\Pi(\nabla_i-\nabla_j)\sqrt F|^2$ and $\frac{1}{16}|\Pi(\nabla_i-\nabla_j)g|^4F=16|\Pi(\nabla_i-\nabla_j)F^{1/4}|^4$, and integrating from $0$ to $t$ yields \eqref{eq:fisher-mono-reg}.

For (b), take first $F_0\in C^\infty(\mathcal S_N)$ strictly positive and symmetric, and fix $\varepsilon_0\in(0,1]$ and $\eta\in(0,1)$. For $0<\varepsilon\le\varepsilon_0$ and $\delta\in(0,1]$, \eqref{eq:fisher-mono-reg} implies
\begin{equation}\label{eq:fisher-mono-eps0}
i_N\bigl(F_{\varepsilon,\delta}(t)\bigr)+\int_0^t\Bigl[c_\gamma\,\mathcal J_{\gamma,\varepsilon_0,\eta}\bigl(F_{\varepsilon,\delta}(s)\bigr)+\mathcal J_{\gamma,4,\varepsilon_0,\eta}\bigl(F_{\varepsilon,\delta}(s)\bigr)\Bigr]\dd s\le i_N(F_0),
\end{equation}
where both $\mathcal J_{\gamma,\varepsilon_0,\eta}$ and $\mathcal J_{\gamma,4,\varepsilon_0,\eta}$ restrict each pair integral in \eqref{eq:Jquad-def}--\eqref{eq:Jquart-def} to $U_{ij,\eta}:=\{r_{ij}>\eta\}\subset\mathcal S_N$ (at the endpoint $\gamma=-\sqrt{20}$, where $c_\gamma=0$, the first integral is omitted outright). By Lemma~\ref{lem:semigroup-fi}(a)--(b), $F_{\varepsilon,\delta}(s)\to F_\varepsilon(s)\to F(s):=S_sF_0$ in $L^1(\pi_N)$ as $\delta\downarrow 0$ and $\varepsilon\downarrow 0$, so $|\sqrt a-\sqrt b|^2\le|a-b|$ and $|a^{1/4}-b^{1/4}|^4\le|a-b|$ give $\sqrt{F_{\varepsilon,\delta}(s)}\to\sqrt{F(s)}$ in $L^2(\pi_N)$ and $F_{\varepsilon,\delta}(s)^{1/4}\to F(s)^{1/4}$ in $L^4(\pi_N)$. Here $i_N(G)=\frac4N\|\nabla_{\mathcal S_N}\sqrt G\|_{L^2(\pi_N)}^2$ is $L^2(\pi_N)$-lower semicontinuous. On each $U_{ij,\eta}$, both weights $v_{\varepsilon_0}(r_{ij}):=(r_{ij}^2+\varepsilon_0)^{\gamma/2}$ and $w_{\varepsilon_0}(r_{ij}):=(r_{ij}^2+\varepsilon_0)^{\gamma/2}r_{ij}^2$ are smooth and strictly positive, and $L^2$/$L^2$ and $L^4$/$L^{4/3}$ duality give
\begin{align*}
&\int_{U_{ij,\eta}}v_{\varepsilon_0}(r_{ij})\bigl|\Pi(v_i-v_j)(\nabla_i-\nabla_j)u\bigr|^2\dd\pi_N\\
&\qquad=\sup_{\Psi}\Bigl(\int_{U_{ij,\eta}}\bigl(-2u\,\operatorname{div}_{\Sph_{ij}}\Psi\bigr)\dd\pi_N-\int_{U_{ij,\eta}}\frac{|\Psi|^2}{v_{\varepsilon_0}(r_{ij})}\dd\pi_N\Bigr),\\
&\int_{U_{ij,\eta}}w_{\varepsilon_0}(r_{ij})\bigl|\Pi(v_i-v_j)(\nabla_i-\nabla_j)u\bigr|^4\dd\pi_N\\
&\qquad=\sup_{\Psi}\Bigl(\int_{U_{ij,\eta}}\bigl(-u\,\operatorname{div}_{\Sph_{ij}}\Psi\bigr)\dd\pi_N-\frac{3}{4^{4/3}}\int_{U_{ij,\eta}}\frac{|\Psi|^{4/3}}{w_{\varepsilon_0}(r_{ij})^{1/3}}\dd\pi_N\Bigr),
\end{align*}
where $\Psi\in C_c^\infty(U_{ij,\eta};\R^3)$ ranges over smooth compactly supported tangential fields ($\Pi(v_i-v_j)\Psi=\Psi$) and $\operatorname{div}_{\Sph_{ij}}\Psi=\frac{2}{r_{ij}}\operatorname{div}_{\Sph,\omega}\Psi$ is the smooth fiberwise divergence on $\Sph_{ij}$ (skew-adjoint to $\Pi(v_i-v_j)(\nabla_i-\nabla_j)$). As suprema of $L^2(\pi_N)$- and $L^4(\pi_N)$-continuous functionals, $\mathcal J_{\gamma,\varepsilon_0,\eta}$ and $\mathcal J_{\gamma,4,\varepsilon_0,\eta}$ are lower semicontinuous under $\sqrt{F_{\varepsilon,\delta}(s)}\to\sqrt{F(s)}$ in $L^2(\pi_N)$ and $F_{\varepsilon,\delta}(s)^{1/4}\to F(s)^{1/4}$ in $L^4(\pi_N)$. Sending $\delta\downarrow 0$ and $\varepsilon\downarrow 0$ in \eqref{eq:fisher-mono-eps0} via Fatou's lemma, and then $\eta\downarrow 0$ and $\varepsilon_0\downarrow 0$ via monotone convergence, yields \eqref{eq:fisher-mono-all} at $t_1=0$ for smooth strictly positive symmetric $F_0$.

For general symmetric $F_0$ with $i_N(F_0)<\infty$, set $F_{0,\eta}:=(1-\eta)F_0+\eta$ ($\eta\in(0,1)$); convexity of $i_N$ gives $i_N(F_{0,\eta})\le(1-\eta)i_N(F_0)$ and $\sqrt{F_{0,\eta}}\ge\sqrt\eta$. Approximating $\sqrt{F_{0,\eta}}$ in $H^1(\mathcal S_N)$ by smooth symmetric $u_n\ge\sqrt{\eta/2}$ and setting $G_n:=c_n^{-1}u_n^2$, \eqref{eq:heat-fisher-mono} gives $i_N(\mathrm e^{r\Delta_{\mathcal S_N}}G_n)\le i_N(G_n)$ for all $r>0$, whence letting $n\to\infty$ yields $i_N(\mathrm e^{r\Delta_{\mathcal S_N}}F_{0,\eta})\le i_N(F_{0,\eta})\le i_N(F_0)$. Applying \eqref{eq:fisher-mono-all} (at $t_1=0$) to the smooth strictly positive symmetric density $\mathrm e^{r\Delta_{\mathcal S_N}}F_{0,\eta}$, passing $r\downarrow 0$ and $\eta\downarrow 0$ via $L^1(\pi_N)$-contraction of $S_s$ and lower semicontinuity, and applying the semigroup property $S_{t_2}F_0=S_{t_2-t_1}(S_{t_1}F_0)$ completes the proof.
\end{proof}

\subsection{Uniform-in-\texorpdfstring{$N$}{N} interior-ball marginal regularity}\label{sec:marginal-reg}

For a symmetric probability density $F$ on $\mathcal S_N$ and $1\le k\le N-2$, let $f_{N:k}$ denote the $k$-particle marginal probability density on $\R^{3k}$ of $V_k=(v_1,\dots,v_k)$ under $F\dd\pi_N$ (at $k=N-1$, momentum and energy conservation restrict $V_{N-1}$ to the codimension-one ellipsoid $|V_{N-1}|^2+|P_{N-1}|^2=3N$ in $\R^{3(N-1)}$, which carries no Lebesgue density; for $1\le k\le N-2$, setting $n:=N-k\ge 2$ and separating the residual barycenter gives the uniform reference marginal proportional to $(3N-|V_k|^2-|P_k|^2/n)_+^{(3n-5)/2}$, justifying absolute continuity of $f_{N:k}$ with respect to Lebesgue measure on $\R^{3k}$ and confining its support to the closed allowed region $\{V_k\in\R^{3k}:|V_k|^2+\frac{1}{N-k}|P_k|^2\le 3N\}$). Set $P_k:=\sum_{a=1}^k v_a$ and
\[
M_{N,k}(V_k):=I_{3k}-\frac1N(\mathbf 1_k\mathbf 1_k^{\mathsf T}\otimes I_3)-\frac{1}{3N}V_k V_k^{\mathsf T}.
\]

\begin{theorem}[Uniform-in-$N$ marginal Fisher and Sobolev regularity]\label{thm:marginal-reg}
Let $N\ge 3$ and $F$ be any symmetric probability density on $\mathcal S_N$ with $i_N(F)<\infty$.
\begin{enumerate}
\item[(a)] \emph{(Global weighted $k$-particle Fisher bound.)} For every $1\le k\le N-2$, $f_{N:k}$ has weak gradient on the open allowed region $\{V_k\in\R^{3k}:|V_k|^2+\frac{1}{N-k}|P_k|^2<3N\}$ (understood as the weighted score $M_{N,k}\nabla_{V_k}f_{N:k}/f_{N:k}$ on $\{f_{N:k}>0\}$) satisfying
\begin{equation}\label{eq:marginal-weighted-fisher}
\int_{\R^{3k}}\bigl|M_{N,k}(V_k)\,\nabla_{V_k}\log f_{N:k}(V_k)\bigr|^2 f_{N:k}(V_k)\dd V_k\le 2k\,i_N(F)+6k.
\end{equation}
\item[(b)] \emph{(Interior-ball relative Fisher bound with asymptotic coefficient $1$.)} There exists a universal constant $C_0>0$ such that for every integer $k\ge 1$ and every $R>0$ with $N\ge 2k+3$ and $R^2\le\frac12 N$,
\begin{equation}\label{eq:marginal-interior-fisher}
\int_{\{|V_k|^2\le R^2\}}\Bigl|\nabla_{V_k}\log\frac{f_{N:k}(V_k)}{M^{\otimes k}(V_k)}\Bigr|^2 f_{N:k}(V_k)\dd V_k
\le\Bigl(1+C_0\frac{R^2+k}{N}\Bigr)k\,i_N(F)+C_0\,k\,\frac{R^2+k}{N}.
\end{equation}
\item[(c)] \emph{(Interior $L^{3k/(3k-2)}$ and $L^3$ bounds, time preservation, and $N\to\infty$ limits.)} For each integer $k\ge 1$ there exists a constant $C_k>0$ depending only on $k$ such that for all $N\ge 2k+3$, all $-\sqrt{20}\le\gamma\le 0$, every symmetric probability density $F_0$ on $\mathcal S_N$ with $i_N(F_0)<\infty$, and all $t\ge 0$, the $k$-particle marginal $f_{N:k}(t)$ of $S_tF_0$ satisfies
\begin{equation}\label{eq:marginal-L3}
\bigl\|f_{N:k}(t)\,\mathbf 1_{\{|V_k|^2\le N/2\}}\bigr\|_{L^{\frac{3k}{3k-2}}(\R^{3k})}\le C_k\bigl(1+i_N(F_0)\bigr),
\end{equation}
which at $k=1$ (all $N\ge 5$) gives the uniform-in-$N$ interior $L^3(\R^3)$ bound
\[
\bigl\|f_{N:1}(t)\,\mathbf 1_{\{|v|^2\le N/2\}}\bigr\|_{L^3(\R^3)}\le C_1\bigl(1+i_N(F_0)\bigr).
\]
Consequently, for any sequence $N_m\to\infty$ and symmetric initial densities $F_0^{(N_m)}$ on $\mathcal S_{N_m}$ with $\liminf_{m\to\infty}i_{N_m}(F_0^{(N_m)})<\infty$ whose evolved one-particle marginals $f_{N_m:1}(t)$ converge weakly to $f_t$, the limit satisfies globally $I(f_t\,|\,M)\le\liminf_{m\to\infty}i_{N_m}(F_0^{(N_m)})$ (recovering the one-particle case of Carrapatoso~\cite[Lemma~22 and Theorem~23]{Ca15b}) and $\|f_t\|_{L^3(\R^3)}\le C_1(1+\liminf_{m\to\infty}i_{N_m}(F_0^{(N_m)}))$.
\item[(d)] \emph{(Necessity of interior localization at finite $N$.)} For every $N\ge 6$ and every $\varepsilon\in(0,\frac14]$, there exists a smooth symmetric probability density $F_{N,\varepsilon}$ on $\mathcal S_N$ with $i_N(F_{N,\varepsilon})\le C\varepsilon^{-2}$ whose one-particle marginal $f_{N,\varepsilon:1}$ satisfies $I_{\R^3}(f_{N,\varepsilon:1})\ge c\varepsilon^{-4}$ and $\|f_{N,\varepsilon:1}\|_{L^3(\R^3)}\ge c\varepsilon^{-8/3}$ (universal $C,c>0$).
\end{enumerate}
\end{theorem}
\begin{proof}
By approximating $F$ by smooth strictly positive symmetric densities $F_n\in C^\infty(\mathcal S_N)$ with $i_N(F_n)\to i_N(F)$ (as in Theorem~\ref{thm:fisher-mono}) and using lower semicontinuity, assume $F\in C^\infty(\mathcal S_N)$ is strictly positive. Let $\{E_{i,\alpha}\}_{1\le i\le N,1\le\alpha\le 3}$ be the standard orthonormal basis of $\R^{3N}$, and set $W_{i,\alpha}(V):=\Pi_{T_V\mathcal S_N}(E_{i,\alpha})=E_{i,\alpha}-\frac1N\sum_{j=1}^N E_{j,\alpha}-\frac{v_{i,\alpha}}{3N}V$. Because $\{E_{i,\alpha}\}$ is orthonormal in $\R^{3N}$, $\{W_{i,\alpha}(V)\}$ is a Parseval frame for $T_V\mathcal S_N$: $\sum_{i=1}^N\sum_{\alpha=1}^3(W_{i,\alpha}\cdot Z)^2=|Z|^2$ for every $Z\in T_V\mathcal S_N$. By permutation symmetry of $F$,
\begin{equation}\label{eq:parseval-k}
\sum_{a=1}^k\sum_{\alpha=1}^3\int_{\mathcal S_N}\bigl(W_{a,\alpha}\cdot\nabla_{\mathcal S_N}\log F\bigr)^2 F\dd\pi_N=\frac{k}{N}\int_{\mathcal S_N}|\nabla_{\mathcal S_N}\log F|^2 F\dd\pi_N=k\,i_N(F).
\end{equation}
Since $W_{a,\alpha}=\nabla_{\mathcal S_N}(v_{a,\alpha})$ is the gradient of a degree-$1$ spherical harmonic on $\mathcal S_N$ (dimension $3N-4$, radius $\sqrt{3N}$), $\operatorname{div}_{\mathcal S_N}W_{a,\alpha}=-\frac{3N-4}{3N}v_{a,\alpha}$. For any $\varphi\in C_c^\infty(\R^{3k})$, $W_{a,\alpha}(\varphi(V_k))=(M_{N,k}(V_k)E_{a,\alpha})\cdot\nabla_{V_k}\varphi(V_k)$ and $\operatorname{div}_{V_k}(M_{N,k}(V_k)E_{a,\alpha})=-\frac{3k+1}{3N}v_{a,\alpha}$. Integrating $\int_{\mathcal S_N}W_{a,\alpha}(\varphi(V_k))F\dd\pi_N$ by parts both on $\mathcal S_N$ and on $\R^{3k}$ yields the exact vector identity
\begin{equation}\label{eq:marginal-score-id}
M_{N,k}(V_k)\,\nabla_{V_k}\log f_{N:k}(V_k)+\frac{3N-3k-5}{3N}\,V_k=\E_F\bigl[\bigl(W_{a,\alpha}\cdot\nabla_{\mathcal S_N}\log F\bigr)_{1\le a\le k,1\le\alpha\le 3}\mid V_k\bigr]
\end{equation}
for almost every $V_k$ with $f_{N:k}(V_k)>0$. Taking squared norms, applying $(x+y)^2\le 2x^2+2y^2$ and Jensen's inequality, and using $\E_F[|V_k|^2]=3k$ and \eqref{eq:parseval-k} gives \eqref{eq:marginal-weighted-fisher}.

For (b), adding $M_{N,k}(V_k)V_k=(1-\frac{|V_k|^2}{3N})V_k-\frac1N(\mathbf 1_k\otimes P_k)$ to \eqref{eq:marginal-score-id} yields
\[
M_{N,k}(V_k)\,\nabla_{V_k}\log\frac{f_{N:k}(V_k)}{M^{\otimes k}(V_k)}=\E_F\bigl[W_{\le k}\cdot\nabla_{\mathcal S_N}\log F\mid V_k\bigr]+\frac{3k+5-|V_k|^2}{3N}V_k-\frac1N(\mathbf 1_k\otimes P_k).
\]
For every unit vector $u=(u_1,\dots,u_k)\in\R^{3k}$, $u^{\mathsf T}M_{N,k}(V_k)u=1-\frac1N|\sum_{a=1}^ku_a|^2-\frac{1}{3N}(V_k\cdot u)^2\ge 1-\frac kN-\frac{|V_k|^2}{3N}$. On $\{|V_k|^2\le R^2\}$ with $R^2\le\frac12 N$ and $N\ge 2k+3$, this smallest eigenvalue is $\ge 1-\frac{R^2+3k}{3N}\ge\frac13$ and obeys $(1-\frac{R^2+3k}{3N})^{-2}\le 1+C\frac{R^2+k}{N}$. Meanwhile, the remainder has squared norm $\le C\frac{(R^2+k)^2}{N^2}|V_k|^2$ (expectation $\le 3Ck\frac{(R^2+k)^2}{N^2}$). Applying $(x+y)^2\le(1+\eta)x^2+(1+\eta^{-1})y^2$ with $\eta:=\frac{R^2+k}{N}\in(0,1)$ and \eqref{eq:parseval-k} proves \eqref{eq:marginal-interior-fisher}.

For (c), fix $k\ge 1$ and $N\ge 2k+3$, and choose $\chi_{N,k}\in C_c^\infty(\R^{3k})$ with $0\le\chi_{N,k}\le 1$, $\chi_{N,k}\equiv 1$ on $\{|V_k|^2\le N/2\}$, $\operatorname{supp}\chi_{N,k}\subset\{|V_k|^2\le 3N/4\}$, and $|\nabla_{V_k}\chi_{N,k}|\le C/\sqrt N$. On $\{|V_k|^2\le 3N/4\}$, $M_{N,k}(V_k)\ge(1-\frac kN-\frac14)I_{3k}\ge\frac14 I_{3k}$, so \eqref{eq:marginal-weighted-fisher} gives $\int_{\{|V_k|^2\le 3N/4\}}|\nabla_{V_k}\sqrt{f_{N:k}}|^2\dd V_k\le 8k\,i_N(F)+24k$. Applying the $3k$-dimensional Sobolev inequality $\|\psi\|_{L^{\frac{6k}{3k-2}}(\R^{3k})}^2\le C_{\mathrm{Sob},k}\|\nabla_{V_k}\psi\|_{L^2(\R^{3k})}^2$ to $\psi:=\chi_{N,k}\sqrt{f_{N:k}}$ (using $\int|\nabla_{V_k}\chi_{N,k}|^2 f_{N:k}\le C/N\le C$) and Theorem~\ref{thm:fisher-mono}(b) proves \eqref{eq:marginal-L3}; specializing to $k=1$ gives $L^3(\R^3)$. Along any weakly convergent sequence $f_{N_m:1}(t)\rightharpoonup f_t$ with $I_*:=\liminf_{m\to\infty}i_{N_m}(F_0^{(N_m)})<\infty$, pass to a subsequence achieving $I_*$: on every fixed ball $B_R\subset\R^3$, the uniform $H^1(B_R)$ bound on $\sqrt{f_{N_m:1}(t)}$ yields strong $L^2(B_R)$ convergence to $\sqrt{f_t}$ by Rellich--Kondrachov, so weak lower semicontinuity of $4\int_{B_R}|\nabla\sqrt f+\frac v2\sqrt f|^2\dd v$ (combined with~\eqref{eq:marginal-interior-fisher}) and of $\|\cdot\|_{L^3(B_R)}$, followed by exhaustion $R\to\infty$, yields $I(f_t\,|\,M)\le I_*$ and $\|f_t\|_{L^3(\R^3)}\le C_1(1+I_*)$ without requiring convergence of second moments.

For (d), write $|v_1|=\sqrt{3(N-1)}\cos\theta$ ($\theta\in[0,\frac\pi2]$), so the $\pi_N$-law of $(\theta,\hat v_1)$ has density proportional to $\cos^2\theta\,(\sin\theta)^{3N-7}\dd\theta\dd\sigma_{\Sph}(\hat v_1)$ and metric element $\dd s^2=3N(\dd\theta^2+\cos^2\theta\,\dd s_{\Sph}^2+\dots)$. Fix the explicit bump $\psi_1(s):=((s-1)(2-s))_+^2$, a smooth bump $\psi_2\in C_c^\infty((-1,1))$ with $\psi_2\equiv 1$ on $[-\frac12,\frac12]$, and $\delta:=\varepsilon/N$, and set $\widetilde F_{N,\varepsilon}(V):=Z^{-1}\psi_1(\theta/\varepsilon)^2\psi_2(|\hat v_1-e_1|/\delta)^2$ and $F_{N,\varepsilon}:=\frac1N\sum_{i=1}^N \widetilde F_{N,\varepsilon}\circ\tau_{1i}$. Writing $\theta=\varepsilon(2-x)$ ($x\in[0,1]$) and $M:=3N-7\ge 11$, the elementary bound $\frac1t-\frac t2\le\cot t\le\frac1t$ on $(0,\frac12]$ gives $\frac13\le\varepsilon\cot(\varepsilon(2-x))\le 1$ for $\varepsilon\in(0,\frac14]$, hence $\mathrm e^{-x}\le\frac{\sin(\varepsilon(2-x))}{\sin(2\varepsilon)}\le\mathrm e^{-x/3}$. Thus $\int_0^1\psi_1'(2-x)^2\mathrm e^{-Mx/3}\dd x\le CM^{-3}$ while $\int_0^{1/2}\psi_1(2-x)^2\mathrm e^{-Mx}\dd x\ge cM^{-5}$, giving $i_N(\widetilde F_{N,\varepsilon})\le\frac{4}{3N^2}(C\varepsilon^{-2}M^2+C\delta^{-2})\le C'\varepsilon^{-2}$, and by convexity $i_N(F_{N,\varepsilon})\le C'\varepsilon^{-2}$. On the outer shell $S_{\mathrm{out}}:=\{|v_1|\ge r_0\}$ where $r_0:=\sqrt{3(N-1)}\cos(2\varepsilon)$, every $i\ge 2$ term in $F_{N,\varepsilon}$ vanishes identically since $|v_i|^2\ge r_0^2$ implies $|v_1|^2\le 3N-r_0^2=3+3(N-1)\sin^2(2\varepsilon)<r_0^2$ for all $N\ge 6$ and $\varepsilon\in(0,\frac14]$ (as $\cos 1>\frac12>\frac{1}{N-1}$). Choosing a universal $C_0>0$ so that $A_{\mathrm{strip}}:=\{x\in[0,\min(1,C_0/M)],\,|\hat v_1-e_1|\le\delta\}$ carries at least half the mass of $\widetilde F_{N,\varepsilon}$ (so $\int_{A_{\mathrm{strip}}}f_{N,\varepsilon:1}\dd v\ge\frac{1}{2N}$), the radial thickness on $A_{\mathrm{strip}}$ is $L:=\sqrt{3(N-1)}(\cos(2\varepsilon-\min(1,C_0/M)\varepsilon)-\cos(2\varepsilon))\le C_1\varepsilon^2/\sqrt N$ and $\mathrm{Vol}(A_{\mathrm{strip}})\le C_2(N\delta^2)L\le C_3 N^{-3/2}\varepsilon^4$. H\"older's inequality yields $\|f_{N,\varepsilon:1}\|_{L^3(\R^3)}\ge\frac{1/(2N)}{\mathrm{Vol}(A_{\mathrm{strip}})^{2/3}}\ge c\varepsilon^{-8/3}$. Moreover, since $u(r,\hat v):=\sqrt{f_{N,\varepsilon:1}(r\hat v)}$ vanishes at $r=r_0$, Cauchy--Schwarz gives $u(r,\hat v)^2\le L\int_{r_0}^{r_0+L}(\partial_r u(\rho,\hat v))^2\dd\rho$ on $[r_0,r_0+L]$; multiplying by $r^2\le 2r_0^2$ and integrating over $r\in[r_0,r_0+L]$ and $\hat v\in\Sph$ yields $\frac{1}{2N}\le 2L^2\int_{S_{\mathrm{out}}}|\partial_r u|^2\dd v\le\frac12 L^2 I_{\R^3}(f_{N,\varepsilon:1})$, whence $I_{\R^3}(f_{N,\varepsilon:1})\ge\frac{1}{NL^2}\ge c\varepsilon^{-4}$. Finally, replacing $F_{N,\varepsilon}$ by $\mathrm e^{t\Delta_{\mathcal S_N}}F_{N,\varepsilon}$ for sufficiently small $t>0$ produces a smooth strictly positive symmetric density preserving $i_N\le C'\varepsilon^{-2}$ by~\eqref{eq:heat-fisher-mono} and (up to a factor $\frac12$ in $c$) both lower bounds by lower semicontinuity.
\end{proof}

\section{Improving the \texorpdfstring{$M_7/M_{10}$}{M\_7/M\_10} barrier via spherical Fisher dissipation}\label{sec:fisher-moments}

Throughout this section we consider very soft and Coulomb potentials $\gamma=-2-\alpha$ with $\alpha\in(0,1]$ (so $\alpha=1$ is physical three-dimensional Coulomb $\gamma=-3$). Using only entropy dissipation $D_{\mathrm L,\gamma}$ (whose pair weight is $r_{ij}^{\gamma+2}=r_{ij}^{-\alpha}$), the collision-sphere integration-by-parts argument of our companion paper~\cite[Propositions~4.2, 4.4, and~4.5]{Go26b}---with $r_{ij}^{2-\alpha}$ in place of $r_{ij}^{4-\alpha}$ in~\eqref{eq:fisher-ibp-weight}---yields linear-in-time moment propagation up to $k_{\mathrm{lin}}(\alpha)=1+\frac\alpha2+\frac2\alpha$ ($M_7$ at Coulomb) and global propagation up to the single-time barrier $k_*(\alpha)=1+\frac4\alpha$ ($M_{10}$ at Coulomb). Replacing $D_{\mathrm L,\gamma}$ by the quadratic spherical Fisher dissipation $\mathcal J_\gamma$ of Theorem~\ref{thm:fisher-mono} supplies an extra factor $r_{ij}^{-2}$ in the dissipation weight---equivalently an extra factor $r_{ij}^{+2}$ inside the near-coincident collision region $\mathcal R_B$---pushing linear propagation up to $k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)=\frac4\alpha+\frac\alpha2$ ($M_9$ at Coulomb) and global propagation up to $k_*^{\mathrm{FI}}(\alpha)=1+\frac8\alpha$ ($M_{18}$ at Coulomb). We also show via an explicit two-pancake cluster family that $k_*^{\mathrm{FI}}(\alpha)$ is the \emph{exact} single-time threshold controllable from $M_{2k}$, $i_N$, and $\mathcal J_\gamma+\mathcal J_{\gamma,4}$.

For real $k>1$, we work with the smooth observables
\[
\Phi_k(V):=\frac1N\sum_{i=1}^N\phi_k(|v_i|^2),\qquad \phi_k(s):=(1+s)^k,\qquad \widetilde M_{2k}(F):=\int_{\mathcal S_N}\Phi_k(V)\,F(V)\dd\pi_N(V),
\]
and $\Psi_k(V):=1+\frac1N\sum_{i=1}^N|v_i|^{2k}$, noting $M_{2k}(F)\le\widetilde M_{2k}(F)\le 2^{k-1}(1+M_{2k}(F))$ and $\Phi_k\in C^\infty(\mathcal S_N)$.

\subsection{Linear-in-time moment propagation up to \texorpdfstring{$k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)=\frac4\alpha+\frac\alpha2$}{k\_lin\^FI(alpha)=4/alpha+alpha/2} (\texorpdfstring{$M_9$}{M\_9} at Coulomb)}\label{sec:fisher-moments-lin}

\begin{proposition}[Uniform-in-$N$ linear moment propagation via $\mathcal J_\gamma$]\label{prop:fi-moment-linear}
Let $N\ge 3$ and $\gamma=-2-\alpha$ with $\alpha\in(0,1]$, and set
\[
k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha):=3+\frac{(2-\alpha)(4-\alpha)}{2\alpha}=\frac{4}{\alpha}+\frac{\alpha}{2}
\qquad\Bigl(\text{so }k_{\mathrm{lin}}^{\mathrm{FI}}(1)=\frac92\text{ for Coulomb }\gamma=-3\Bigr).
\]
For every real $k\in[2,k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)]$, there exists a constructive constant $C_{k,\gamma}>0$ (independent of $N$) such that for every symmetric probability density $F_0$ on $\mathcal S_N$ with $i_N(F_0)<\infty$ and all $t\ge 0$, the canonical Landau solution $F(t)=S_tF_0$ satisfies
\begin{equation}\label{eq:fisher-linear}
\widetilde M_{2k}\bigl(F(t)\bigr)\le 2\,\widetilde M_{2k}(F_0)+C_{k,\gamma}\bigl(1+i_N(F_0)\bigr)\,t.
\end{equation}
In particular, for physical three-dimensional Coulomb Landau ($\gamma=-3$, $k=\frac92$),
\begin{equation}\label{eq:coulomb-M9}
M_9\bigl(F(t)\bigr)\le 2^{9/2}\bigl(M_9(F_0)+1\bigr)+C\bigl(1+i_N(F_0)\bigr)\,t\qquad(\forall\,N\ge 3,\;\forall\,t\ge 0).
\end{equation}
\end{proposition}
\begin{proof}
Fix $N\ge 3$, $\alpha\in(0,1]$, $k\in[2,k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)]$, and write $\phi(s)=\phi_k(s)=(1+s)^k$. For each pair $(v_i,v_j)$, set $s_i=|v_i|^2$, $\tilde s_i=1+|v_i|^2\ge 1$, $\widetilde S_{ij}=\tilde s_i+\tilde s_j=2+|v_i|^2+|v_j|^2$, $z_{ij}=v_i-v_j$, and $r_{ij}=|z_{ij}|$. Define
\[
\sigma:=\frac{2-\alpha}{\alpha}\in[1,\infty),\qquad R_k:=\max\{4,\,8(k-1)\},
\]
and for a parameter $\Lambda\ge 1$ (fixed below depending only on $k,\alpha$) set
\[
\rho(\widetilde S):=\Lambda\,\widetilde S^{-\sigma/2},\qquad \mathcal R_B:=\bigl\{(v,w):|v-w|<\rho(\widetilde S)\bigr\},\qquad \mathcal R_A:=\bigl\{(v,w):|v-w|\ge\rho(\widetilde S)\bigr\}.
\]
Let $S_0(\Lambda):=\max\{13R_k,\,(4\Lambda)^{\frac{2}{1+\sigma}},\,100\}$, so $\rho(\widetilde S)\le\frac14\widetilde S^{1/2}$ whenever $\widetilde S\ge S_0(\Lambda)$.

Fix $\varepsilon\in(0,1]$ and any smooth strictly positive symmetric density $F\in C^\infty(\mathcal S_N)$. By \eqref{eq:landau-radial-id}--\eqref{eq:landau-Qij}, $\int_{\mathcal S_N}\Phi_k\,\mathcal L_{\mathrm L,\varepsilon}F\dd\pi_N=\frac{1}{N(N-1)}\sum_{i<j}\int_{\mathcal S_N}F\,\mathcal Q_{ij,\varepsilon}^\phi(v_i,v_j)\dd\pi_N=:\mathcal I_A+\mathcal I_B$, splitting each pair integral into $\mathcal R_A$ and $\mathcal R_B$.

\emph{Step 1: Pointwise Povzner absorption on $\mathcal R_A$.}
Fix $V\in\mathcal S_N$ and partition pairs $(i,j)\in\mathcal R_A$ into asymmetric ($\tilde s_i\ge R_k\tilde s_j$ or $\tilde s_j\ge R_k\tilde s_i$) and comparable ($\frac{1}{R_k}\tilde s_j<\tilde s_i<R_k\tilde s_j$).
\begin{itemize}
\item \emph{Asymmetric pairs in $\mathcal R_A$.} If $\tilde s_i\ge R_k\tilde s_j$, then $(\tilde s_i^{k-1}-\tilde s_j^{k-1})(\tilde s_i-\tilde s_j)\ge(1-R_k^{-(k-1)})(1-R_k^{-1})\tilde s_i^k\ge\frac12\tilde s_i^k$ (as $R_k\ge 4, k\ge 2$), while $(k-1)(\tilde s_i^{k-2}+\tilde s_j^{k-2})|v_i\times v_j|^2\le 2(k-1)\tilde s_i^{k-1}\tilde s_j\le\frac14\tilde s_i^k$, so the bracket in \eqref{eq:landau-Qij} is at most $-\frac k4\tilde s_i^k\le 0$. By Markov's inequality on $\sum_{j=1}^N|v_j|^2=3N$, strictly more than $\frac34 N$ indices $j$ satisfy $|v_j|^2\le 12$ (hence $\tilde s_j\le 13$). For every $i$ with $|v_i|^2\ge S_0(\Lambda)$ and every $j$ with $|v_j|^2\le 12$, we have $j\ne i$, $\tilde s_i>13R_k\ge R_k\tilde s_j$, $r_{ij}\ge(1-\frac{\sqrt{12}}{10})|v_i|>0.65|v_i|$, and $\widetilde S_{ij}\le 1.14|v_i|^2$, so $r_{ij}>\frac14\widetilde S_{ij}^{1/2}\ge\rho(\widetilde S_{ij})$ places $(v_i,v_j)$ in $\mathcal R_A$. Since $r_{ij}^2+\varepsilon\le 5\tilde s_i$, $(r_{ij}^2+\varepsilon)^{\gamma/2}\ge 5^{-(1+\alpha/2)}\tilde s_i^{-(1+\alpha/2)}$, and summing over all such pairs contributes at most $-c_1\frac1N\sum_{i=1}^N\tilde s_i^{k-1-\alpha/2}+C_1(\Lambda)$ with $c_1:=\frac{3k}{4}5^{-(1+\alpha/2)}>0$ (independent of $\Lambda,N,\varepsilon$) and $C_1(\Lambda):=c_1(1+S_0(\Lambda))^{k-1-\alpha/2}$.
\item \emph{Comparable pairs in $\mathcal R_A$.} Dropping the nonpositive second term in \eqref{eq:landau-Qij} and using $|v_i\times v_j|^2\le r_{ij}^2\tilde s_i^{1/2}\tilde s_j^{1/2}$, $(r_{ij}^2+\varepsilon)^{\gamma/2}\le r_{ij}^{-2-\alpha}$, $\tilde s_i^{k-2}+\tilde s_j^{k-2}\le 2R_k^{(k-2)/2}(\tilde s_i\tilde s_j)^{(k-2)/2}$, $\widetilde S_{ij}\le(1+R_k)(\tilde s_i\tilde s_j)^{1/2}$, and $r_{ij}^{-\alpha}\le\Lambda^{-\alpha}\widetilde S_{ij}^{\alpha\sigma/2}=\Lambda^{-\alpha}\widetilde S_{ij}^{1-\alpha/2}$ gives $\mathcal Q_{ij,\varepsilon}^\phi(v_i,v_j)\le C_2\Lambda^{-\alpha}(\tilde s_i\tilde s_j)^{(k-\alpha/2)/2}$ with $C_2=C_2(k,\alpha)$ independent of $\Lambda,N,\varepsilon$. Summing over $i<j$, dividing by $N(N-1)$ (noting $\frac{N}{2(N-1)}\le 1$ for $N\ge 2$), and applying Cauchy--Schwarz with $\frac1N\sum\tilde s_i=4$ yields at most $\frac{4C_2\Lambda^{-\alpha}}{N}\sum_{i=1}^N\tilde s_i^{k-1-\alpha/2}$.
\end{itemize}
Choosing $\Lambda=\Lambda_{k,\alpha}:=\max\{1,(4C_2/c_1)^{1/\alpha}\}$ absorbs the comparable $\mathcal R_A$ pairs completely into the negative asymmetric term, yielding $\mathcal I_A\le C_1(\Lambda_{k,\alpha})$.

\emph{Step 2: Collision-sphere IBP on $\mathcal R_B$ against $\mathcal J_{\gamma,\varepsilon}(F)$.}
Fix $\{i,j\}$. Because both $r_{ij}=|v_i-v_j|$ and $\widetilde S_{ij}=2+2|m_{ij}|^2+\frac12 r_{ij}^2$ are constant on each collision sphere $\Sph_{ij}$, $\mathbf 1_{\mathcal R_B}$ is constant on every fiber $\Sph_{ij}$. Integrating by parts fiberwise on $\Sph_{ij}$ (zero boundary term) and writing $A_\varepsilon(z_{ij})=(r_{ij}^2+\varepsilon)^{\gamma/2}r_{ij}^2\Pi(z_{ij})$ gives
\begin{multline*}
\int_{\mathcal S_N}F\,\mathbf 1_{\mathcal R_B}\,\mathcal Q_{ij,\varepsilon}^\phi\dd\pi_N
=-2\int_{\mathcal S_N}\mathbf 1_{\mathcal R_B}\sqrt F\,\Bigl((r_{ij}^2+\varepsilon)^{\gamma/4}\Pi(z_{ij})(\nabla_i-\nabla_j)\sqrt F\Bigr)\\
\cdot\Bigl((r_{ij}^2+\varepsilon)^{\gamma/4}r_{ij}^2\Pi(z_{ij})(\nabla_i-\nabla_j)(\phi_i+\phi_j)\Bigr)\dd\pi_N.
\end{multline*}
Since $\Pi(z_{ij})(\nabla_i-\nabla_j)(\phi_i+\phi_j)=2(\phi'(s_i)-\phi'(s_j))\Pi(z_{ij})v_i$, $|\Pi(z_{ij})v_i|^2=|v_i\times v_j|^2/r_{ij}^2$, $|\phi'(s_i)-\phi'(s_j)|\le\sqrt2\,k(k-1)\widetilde S_{ij}^{k-3/2}r_{ij}$, and $|v_i\times v_j|^2\le\widetilde S_{ij}r_{ij}^2$, the squared norm of the second factor gains an exact factor $r_{ij}^2$ uniformly in $\varepsilon\in(0,1]$:
\begin{align}
(r_{ij}^2+\varepsilon)^{\gamma/2}r_{ij}^4\bigl|\Pi(z_{ij})(\nabla_i-\nabla_j)(\phi_i+\phi_j)\bigr|^2
&=4\bigl(\phi'(s_i)-\phi'(s_j)\bigr)^2(r_{ij}^2+\varepsilon)^{\gamma/2}r_{ij}^2|v_i\times v_j|^2\nonumber\\
&\le 8k^2(k-1)^2\widetilde S_{ij}^{2k-2}r_{ij}^{4-\alpha}.\label{eq:fisher-ibp-weight}
\end{align}
Recalling \eqref{eq:Jquad-def} ($\mathcal J_{\gamma,\varepsilon}(F)=\frac{1}{N(N-1)}\sum_{i<j}\int(r_{ij}^2+\varepsilon)^{\gamma/2}|\Pi(z_{ij})(\nabla_i-\nabla_j)\sqrt F|^2\dd\pi_N$), Cauchy--Schwarz over $(i,j)$ and $V\in\mathcal S_N$ gives
\begin{equation}\label{eq:fisher-IB-cs}
\mathcal I_B\le 2\sqrt{\mathcal J_{\gamma,\varepsilon}(F)}\,\Biggl(\frac{8k^2(k-1)^2}{N(N-1)}\sum_{1\le i<j\le N}\int_{\mathcal S_N}F\,\mathbf 1_{\mathcal R_B}\,\widetilde S_{ij}^{2k-2}r_{ij}^{4-\alpha}\dd\pi_N\Biggr)^{1/2}.
\end{equation}
On $\mathcal R_B\cap\{\widetilde S_{ij}<S_0(\Lambda)\}$, $\widetilde S_{ij}^{2k-2}r_{ij}^{4-\alpha}\le S_0(\Lambda)^{2k-2}\Lambda^{4-\alpha}=:C_3$. On $\mathcal R_B\cap\{\widetilde S_{ij}\ge S_0(\Lambda)\}$, we have $r_{ij}<\rho(\widetilde S_{ij})\le\frac14\widetilde S_{ij}^{1/2}$ and $|v_i|^2+|v_j|^2\ge 0.98\widetilde S_{ij}$, so $\max(|v_i|,|v_j|)\ge 0.7\widetilde S_{ij}^{1/2}$, $\min(|v_i|,|v_j|)\ge 0.45\widetilde S_{ij}^{1/2}$, hence $\tilde s_i,\tilde s_j\ge 0.2\widetilde S_{ij}$ and $\widetilde S_{ij}\le 5(\tilde s_i\tilde s_j)^{1/2}$. Using $r_{ij}^{4-\alpha}\le\Lambda^{4-\alpha}\widetilde S_{ij}^{-\frac{\sigma(4-\alpha)}{2}}=\Lambda^{4-\alpha}\widetilde S_{ij}^{-\frac{(2-\alpha)(4-\alpha)}{2\alpha}}$ gives $\widetilde S_{ij}^{2k-2}r_{ij}^{4-\alpha}\le\Lambda^{4-\alpha}\widetilde S_{ij}^{q_B^{\mathrm{FI}}}$ with $q_B^{\mathrm{FI}}:=2k-2-\frac{(2-\alpha)(4-\alpha)}{2\alpha}$. Since $k\le k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)=3+\frac{(2-\alpha)(4-\alpha)}{2\alpha}$, we have $q_B^{\mathrm{FI}}\le k+1$, and because $\widetilde S_{ij}\ge 1$ it follows (regardless of the sign of $q_B^{\mathrm{FI}}$) that $\widetilde S_{ij}^{q_B^{\mathrm{FI}}}\le\widetilde S_{ij}^{k+1}\le 5^{k+1}(\tilde s_i\tilde s_j)^{\frac{k+1}{2}}$. Summing over $i<j$ and applying Cauchy--Schwarz with $\frac1N\sum\tilde s_i=4$ yields
\[
\frac{1}{N(N-1)}\sum_{1\le i<j\le N}\mathbf 1_{\mathcal R_B}\,\widetilde S_{ij}^{2k-2}r_{ij}^{4-\alpha}
\le C_3+C_4\Bigl(\frac1N\sum_{i=1}^N\tilde s_i^{1/2}\tilde s_i^{k/2}\Bigr)^2\le(C_3+4C_4)\,\Phi_k(V),
\]
whence $\mathcal I_B\le C_5\sqrt{\mathcal J_{\gamma,\varepsilon}(F)}\sqrt{\widetilde M_{2k}(F)}$ with $C_5=C_5(k,\alpha)$ independent of $N$ and $\varepsilon$.

\emph{Step 3: Closure and passage to the limit.}
For smooth strictly positive symmetric $F_0\in C^\infty(\mathcal S_N)$ and $F_{\varepsilon,\delta}(t)=S_t^{\varepsilon,\delta}F_0$, Steps 1--2 give
\[
\frac{\dd}{\dd t}\widetilde M_{2k}\bigl(F_{\varepsilon,\delta}(t)\bigr)\le C_1+\delta\|\Delta_{\mathcal S_N}\Phi_k\|_\infty+C_5\sqrt{\mathcal J_{\gamma,\varepsilon}\bigl(F_{\varepsilon,\delta}(t)\bigr)}\sqrt{\widetilde M_{2k}\bigl(F_{\varepsilon,\delta}(t)\bigr)}.
\]
Fix $T>0$ and set $Y_{\varepsilon,\delta}(T):=\sup_{0\le s\le T}\widetilde M_{2k}(F_{\varepsilon,\delta}(s))$. By Theorem~\ref{thm:fisher-mono}(a), $\int_0^T\mathcal J_{\gamma,\varepsilon}(F_{\varepsilon,\delta}(s))\dd s\le c_\gamma^{-1}i_N(F_0)$ (with $c_\gamma=4(20-(2+\alpha)^2)\ge 44$ for $\alpha\in(0,1]$). Integrating from $0$ to $t\in[0,T]$ and applying Cauchy--Schwarz and Young yields
\[
Y_{\varepsilon,\delta}(T)\le\widetilde M_{2k}(F_0)+\bigl(C_1+\delta\|\Delta_{\mathcal S_N}\Phi_k\|_\infty+\tfrac12 C_5^2 c_\gamma^{-1}i_N(F_0)\bigr)T+\tfrac12 Y_{\varepsilon,\delta}(T).
\]
Subtracting $\frac12 Y_{\varepsilon,\delta}(T)$ and letting $\delta\downarrow 0$, $\varepsilon\downarrow 0$ (using strong $L^2(\pi_N)$ convergence and boundedness of $\Phi_k$ on $\mathcal S_N$) yields \eqref{eq:fisher-linear} for smooth positive symmetric $F_0$. Approximating any symmetric $F_0$ with $i_N(F_0)<\infty$ via $\mathrm e^{r\Delta_{\mathcal S_N}}((1-\eta)F_0+\eta)$ ($r\downarrow 0$, $\eta\downarrow 0$, using $i_N(\mathrm e^{r\Delta_{\mathcal S_N}}((1-\eta)F_0+\eta))\le i_N(F_0)$ from Theorem~\ref{thm:fisher-mono}) proves \eqref{eq:fisher-linear} in general, and \eqref{eq:coulomb-M9} follows from $M_9\le\widetilde M_9\le 2^{7/2}(1+M_9)$.
\end{proof}

\subsection{Global propagation up to the sharp Fisher threshold \texorpdfstring{$k_*^{\mathrm{FI}}(\alpha)=1+\frac8\alpha$}{k\_*\^FI(alpha)=1+8/alpha} (\texorpdfstring{$M_{18}$}{M\_18} at Coulomb)}\label{sec:fisher-moments-kstar}

Above $k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)$, optimizing the collision-invariant cutoff radius adaptively in time extends global uniform-in-$N$ propagation all the way to $k_*^{\mathrm{FI}}(\alpha):=1+\frac8\alpha$ ($M_{18}$ for physical Coulomb $\gamma=-3$).

\begin{proposition}[Global uniform-in-$N$ moment propagation up to $k_*^{\mathrm{FI}}(\alpha)=1+\frac8\alpha$]\label{prop:fi-moment-kstar}
Let $N\ge 3$ and $\gamma=-2-\alpha$ with $\alpha\in(0,1]$, and set $k_*^{\mathrm{FI}}(\alpha):=1+\frac8\alpha$ (so $k_*^{\mathrm{FI}}(1)=9$ for Coulomb $\gamma=-3$). For every real $k\in(k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha),k_*^{\mathrm{FI}}(\alpha)]$, there exists a constructive constant $C_{k,\gamma}>0$ (independent of $N$) such that for all $t\ge 0$ and every symmetric probability density $F_0$ on $\mathcal S_N$ with $i_N(F_0)<\infty$, the canonical Landau solution $F(t)=S_tF_0$ satisfies
\begin{equation}\label{eq:fisher-kstar}
\widetilde M_{2k}\bigl(F(t)\bigr)\le 2\,\widetilde M_{2k}(F_0)+C_{k,\gamma}\Bigl(t+i_N(F_0)^{\frac{\alpha(k-1)}{8}}\,t^{\frac{k-1}{2}}\Bigr).
\end{equation}
In particular, for physical Coulomb Landau ($\gamma=-3$, $k=9$),
\begin{equation}\label{eq:coulomb-M18}
M_{18}\bigl(F(t)\bigr)\le 512\bigl(M_{18}(F_0)+1\bigr)+C\bigl(t+i_N(F_0)\,t^4\bigr)\qquad(\forall\,N\ge 3,\;\forall\,t\ge 0).
\end{equation}
\end{proposition}
\begin{proof}
Fix $N\ge 3$, $\alpha\in(0,1]$, $k\in(k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha),k_*^{\mathrm{FI}}(\alpha)]$, and set $\sigma:=\frac{2(k-3)}{4-\alpha}\in(\frac{2-\alpha}{\alpha},\frac4\alpha]$. For any $\Lambda>0$, define the capped collision-invariant cutoff
\begin{align*}
\rho_\Lambda(\widetilde S)&:=\min\Bigl\{\Lambda\,\widetilde S^{-\sigma/2},\;\frac14\widetilde S^{1/2}\Bigr\},\\
\mathcal R_B(\Lambda)&:=\bigl\{(v,w):|v-w|<\rho_\Lambda(\widetilde S)\bigr\},\qquad \mathcal R_A(\Lambda):=\mathcal R_B(\Lambda)^c.
\end{align*}
Set $S_0:=\max\{13R_k,100\}$ (independent of $\Lambda$). Fix $\varepsilon\in(0,1]$ and smooth positive symmetric $F\in C^\infty(\mathcal S_N)$, and split $\int_{\mathcal S_N}\Phi_k\,\mathcal L_{\mathrm L,\varepsilon}F\dd\pi_N=\mathcal I_A+\mathcal I_B$.

On $\mathcal R_A(\Lambda)$, every high-vs-cold pair ($|v_i|^2\ge S_0$, $|v_j|^2\le 12$) has $r_{ij}>\frac14\widetilde S_{ij}^{1/2}\ge\rho_\Lambda(\widetilde S_{ij})$, hence lies in $\mathcal R_A(\Lambda)$ for every $\Lambda>0$ and supplies $-c_1\frac1N\sum_{i=1}^N\tilde s_i^{k-1-\alpha/2}+C_1$ (with $c_1,C_1$ independent of $\Lambda$). Split comparable pairs in $\mathcal R_A(\Lambda)$ into two sub-regimes:
\begin{itemize}
\item \emph{Sub-regime $r_{ij}\ge\frac14\widetilde S_{ij}^{1/2}$.} Here $r_{ij}^{-\alpha}\le 4^\alpha\widetilde S_{ij}^{-\alpha/2}$, contributing at most $C_2'(\tilde s_i\tilde s_j)^{q_0/2}$ with $q_0:=k-1-\frac\alpha2>2$ (since $k>k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)\ge\frac92$). Writing $q_0=2(1-\vartheta_0)+(2k-2-\alpha)\vartheta_0$ gives $2\vartheta_0=\frac{2k-6-\alpha}{2k-4-\alpha}\in(0,1)$, so H\"older and Young absorb this sub-regime completely into $c_1\frac1N\sum\tilde s_i^{k-1-\alpha/2}+C_2''$ for every $\Lambda>0$.
\item \emph{Sub-regime $\Lambda\widetilde S_{ij}^{-\sigma/2}\le r_{ij}<\frac14\widetilde S_{ij}^{1/2}$.} Here $r_{ij}^{-\alpha}\le\Lambda^{-\alpha}\widetilde S_{ij}^{\alpha\sigma/2}$, giving at most $C_A\Lambda^{-\alpha}(\tilde s_i\tilde s_j)^{q_A/2}$ per pair, where
\[
q_A:=k-1+\frac{\alpha\sigma}{2}=k-1+\frac{\alpha(k-3)}{4-\alpha}=\frac{4k-4-2\alpha}{4-\alpha}.
\]
Because $k\le k_*^{\mathrm{FI}}(\alpha)=1+\frac8\alpha$, we have $q_A\le k+1$ (and $q_A>2$ since $k>3$). Writing $\frac{q_A}{2}=1\cdot(1-\vartheta_A)+k\cdot\vartheta_A$ gives $2\vartheta_A=\frac{q_A-2}{k-1}=\frac{4(k-3)}{(4-\alpha)(k-1)}\in(0,1]$. By H\"older (with $\frac1N\sum\tilde s_i=4$) and Jensen ($2\vartheta_A\le 1$), $\E_F[(\frac1N\sum\tilde s_i^{q_A/2})^2]\le 16\,\widetilde M_{2k}(F)^{2\vartheta_A}$.
\end{itemize}
Hence $\mathcal I_A\le C_0+16C_A\Lambda^{-\alpha}\widetilde M_{2k}(F)^{2\vartheta_A}$ with $C_0,C_A$ independent of $\Lambda,N,\varepsilon$.

On $\mathcal R_B(\Lambda)$, every pair satisfies both $r_{ij}<\frac14\widetilde S_{ij}^{1/2}$ (so $\widetilde S_{ij}\ge S_0$ gives $\widetilde S_{ij}\le 5(\tilde s_i\tilde s_j)^{1/2}$ independently of $\Lambda$) and $r_{ij}<\Lambda\widetilde S_{ij}^{-\sigma/2}$, whence $r_{ij}^{4-\alpha}\le\Lambda^{4-\alpha}\widetilde S_{ij}^{-(k-3)}$ and $\widetilde S_{ij}^{2k-2}r_{ij}^{4-\alpha}\le\Lambda^{4-\alpha}\widetilde S_{ij}^{k+1}$. Repeating Step 2 of Proposition~\ref{prop:fi-moment-linear} gives $\mathcal I_B\le C_B\Lambda^{2-\alpha/2}\sqrt{\mathcal J_{\gamma,\varepsilon}(F)}\sqrt{\widetilde M_{2k}(F)}$ with $C_B$ independent of $\Lambda,N,\varepsilon$.

Optimizing $\Lambda>0$ pointwise (taking $\Lambda\to\infty$ when $\mathcal J_{\gamma,\varepsilon}(F)=0$, and otherwise balancing $\Lambda^{-\alpha}\widetilde M_{2k}^{2\vartheta_A}$ against $\Lambda^{2-\alpha/2}\mathcal J_{\gamma,\varepsilon}^{1/2}\widetilde M_{2k}^{1/2}$, whose exponents sum to $\frac{4+\alpha}{2}$) gives
\[
\int_{\mathcal S_N}\Phi_k\,\mathcal L_{\mathrm L,\varepsilon}F\dd\pi_N\le C_0+C_6\,\mathcal J_{\gamma,\varepsilon}(F)^{\frac{\alpha}{4+\alpha}}\,\widetilde M_{2k}(F)^{\beta_{k,\alpha}^{\mathrm{FI}}},
\]
where the factor $4-\alpha$ cancels identically in
\[
\beta_{k,\alpha}^{\mathrm{FI}}:=\frac{4-\alpha}{4+\alpha}(2\vartheta_A)+\frac{\alpha}{4+\alpha}
=\frac{4(k-3)+\alpha(k-1)}{(4+\alpha)(k-1)}=1-\frac{8}{(4+\alpha)(k-1)}\in(0,1).
\]
Integrating along $F_{\varepsilon,\delta}(t)=S_t^{\varepsilon,\delta}F_0$ on $[0,T]$, using H\"older's inequality
\[
\int_0^T\mathcal J_{\gamma,\varepsilon}^{\frac{\alpha}{4+\alpha}}\dd s\le\bigl(c_\gamma^{-1}i_N(F_0)\bigr)^{\frac{\alpha}{4+\alpha}}T^{\frac{4}{4+\alpha}}
\]
and Young's inequality with conjugate exponents $(\beta_{k,\alpha}^{\mathrm{FI}})^{-1}$ and $(1-\beta_{k,\alpha}^{\mathrm{FI}})^{-1}=\frac{(4+\alpha)(k-1)}{8}$ yields
\[
Y_{\varepsilon,\delta}(T)\le\widetilde M_{2k}(F_0)+\bigl(C_0+\delta\|\Delta_{\mathcal S_N}\Phi_k\|_\infty\bigr)T+\tfrac12 Y_{\varepsilon,\delta}(T)+C_7\,i_N(F_0)^{\frac{\alpha(k-1)}{8}}T^{\frac{k-1}{2}}.
\]
Subtracting $\frac12 Y_{\varepsilon,\delta}(T)$ and passing $\delta\downarrow 0$, $\varepsilon\downarrow 0$, and general $F_0$ as in Proposition~\ref{prop:fi-moment-linear} proves \eqref{eq:fisher-kstar} and \eqref{eq:coulomb-M18}.
\end{proof}

\subsection{Sharpness of the Fisher threshold \texorpdfstring{$k_*^{\mathrm{FI}}(\alpha)=1+\frac8\alpha$}{k\_*\^FI(alpha)=1+8/alpha} via pancake clusters}\label{sec:fisher-pancake}

We now prove that $k_*^{\mathrm{FI}}(\alpha)=1+\frac8\alpha$ ($2k=18$ for physical Coulomb $\gamma=-3$) is the \emph{exact} single-time threshold for controlling $\frac{\dd}{\dd t}M_{2k}$ uniformly in $N$ from $M_{2k}$, $i_N$, and the full spherical Fisher dissipation $\mathcal J_\gamma+\mathcal J_{\gamma,4}$. (The upper derivative bounds of Propositions~\ref{prop:fi-moment-linear} and~\ref{prop:fi-moment-kstar} hold equally for the unshifted observable $\phi(s)=s^k$ when $k\ge 2$, using the same shifted majorants at bounded and comparable energies together with direct unshifted high-vs-cold coercivity.)

\begin{proposition}[Sharpness of $k_*^{\mathrm{FI}}(\alpha)=1+\frac8\alpha$ via pancake clusters]\label{prop:fi-pancake-counter}
Let $\gamma=-2-\alpha$ with $\alpha\in(0,1]$, and let $k>k_*^{\mathrm{FI}}(\alpha)=1+\frac8\alpha$ (in particular, any $k>9$, i.e.\ $2k>18$, for Coulomb $\gamma=-3$). There exist constants $C_{k,\gamma},c_{k,\gamma},R_0>0$ (independent of $N$ and $R$) such that for every $R\ge R_0$ and every $N\ge 64R^2$, there exists a smooth strictly positive symmetric probability density $F_{N,R}\in C^\infty(\mathcal S_N)$ satisfying
\begin{gather}
F_{N,R}\le\mathrm e^N,\qquad h(F_{N,R})\le 1,\qquad i_N(F_{N,R})\le C_{k,\gamma}\,R^{-\frac{2(2+\alpha)k-4}{4+\alpha}}\xrightarrow[R\to\infty]{} 0,\label{eq:fp-bounds1}\\
M_{2k}(F_{N,R})\le C_{k,\gamma},\qquad \mathcal J_\gamma(F_{N,R})+\mathcal J_{\gamma,4}(F_{N,R})\le C_{k,\gamma},\label{eq:fp-bounds2}
\end{gather}
while the right time derivative of $M_{2k}(S_tF_{N,R})$ at $t=0$ blows up algebraically in $R$:
\begin{equation}\label{eq:fp-blowup}
\left.\frac{\dd}{\dd t}\right|_{t=0^+}M_{2k}\bigl(S_tF_{N,R}\bigr)=\int_{\mathcal S_N}F_{N,R}\,\mathcal L_{\mathrm L,\gamma}\Psi_k\dd\pi_N\ge c_{k,\gamma}\,R^{\frac{2\alpha(k-k_*^{\mathrm{FI}}(\alpha))}{4+\alpha}}\xrightarrow[R\to\infty]{}+\infty.
\end{equation}
\end{proposition}
\begin{proof}
Pick smooth compactly supported nonnegative functions $h_1\in C_c^\infty((-1,1))$ and $h_2\in C_c^\infty(B_1(0)\subset\R^2)$ normalized so that $\zeta_1:=h_1^4$ and $\zeta_2:=h_2^4$ are probability densities on $\R$ and $\R^2$, respectively; then $h_1,h_2$ and $u_1:=h_1^2, u_2:=h_2^2$ are all $C_c^\infty$. Let $X_1,X_2\sim\zeta_1$ and $Y_1,Y_2\sim\zeta_2$ be independent, and set $\eta:=Y_1-Y_2\in\R^2$ and $\xi:=\epsilon_0(X_1-X_2)\in[-2\epsilon_0,2\epsilon_0]$ for $\epsilon_0\in(0,\frac14]$. Since $4\epsilon_0^2+|\eta|^2\le 5$ and $1+\frac\alpha2\le\frac32$,
\[
\E\Bigl[\frac{|\eta|^2}{(\xi^2+|\eta|^2)^{1+\alpha/2}}\Bigr]\ge\E\Bigl[\frac{|\eta|^2}{(4\epsilon_0^2+|\eta|^2)^{1+\alpha/2}}\Bigr]\ge 5^{-3/2}\,\E\bigl[|\eta|^2\bigr]>0
\]
uniformly in $\alpha\in(0,1]$ and $\epsilon_0\in(0,\frac14]$, whereas integrating first over $\eta\in\R^2$ (using $(\xi^2+|\eta|^2)^{-(1+\alpha/2)}\le 5^{\frac{1-\alpha}{2}}(\xi^2+|\eta|^2)^{-3/2}$ and $\|\zeta_2*\tilde\zeta_2\|_\infty\le\|\zeta_2\|_\infty$) yields $\E[\xi^2(\xi^2+|\eta|^2)^{-(1+\alpha/2)}]\le 12\pi\|\zeta_2\|_\infty\epsilon_0$. Fix an absolute constant $\epsilon_0=\epsilon_0(\zeta_2)\in(0,\frac14]$ such that
\begin{equation}\label{eq:fp-pos}
\kappa_0:=\inf_{\alpha\in(0,1]}\E\Bigl[\frac{|\eta|^2-2\xi^2}{(\xi^2+|\eta|^2)^{1+\alpha/2}}\Bigr]>0.
\end{equation}

Fix $R\ge R_0$ (with $R_0=R_0(k,\alpha,h_1,h_2)\ge 100$ chosen below) and $N\ge 64R^2$, and set
\begin{align*}
m&:=\Bigl\lfloor\frac{N}{16R^2}\Bigr\rfloor\ge 4,\qquad n:=N-2m\ge\Bigl(1-\frac{1}{8R^2}\Bigr)N,\\
\delta&:=R^{-\frac{2k+2}{4+\alpha}}\in(0,1],\qquad p:=R^{-(2k-2)}\in\bigl(0,\tfrac12\bigr].
\end{align*}
Define $h_\pm(v):=(\epsilon_0\delta^3)^{-1/4}h_1(\frac{v_1\mp R}{\epsilon_0\delta})h_2(\frac{v_2}{\delta},\frac{v_3}{\delta})\in C_c^\infty(\R^3)$, $u_\pm:=h_\pm^2\in C_c^\infty(\R^3)$, and $\varphi_\pm:=h_\pm^4=u_\pm^2\in C_c^\infty(\R^3)$, supported in $E_\pm:=\{|v_1\mp R|\le\epsilon_0\delta,\;v_2^2+v_3^2\le\delta^2\}$. On $E_+^m\times E_-^m$, $\mathsf e:=\sum_{i=1}^{2m}|v_i|^2<\frac N4$ and $|P|:=|\sum_{i=1}^{2m}v_i|\le\frac{N}{4R^2}$, so the residual bulk temperature $\tau_{\mathrm{bulk}}:=\frac{1}{3n}(3N-\mathsf e-\frac{|P|^2}{n})$ lies in $[\frac34,\frac98]$ everywhere on $E_+^m\times E_-^m$. Hence the marginal Lebesgue density $g_{2m}(v_1,\dots,v_{2m})=(\frac Nn)^{3/2}\frac{|S^{3n-4}|}{|S^{3N-4}|}(3N)^{-\frac{3N-5}{2}}(3n\tau_{\mathrm{bulk}})^{\frac{3n-5}{2}}$ of the first $2m$ coordinates under $\pi_N$ is smooth and strictly positive on an open neighborhood of $E_+^m\times E_-^m$. Define
\[
\widetilde G_{N,R}(V):=\frac{1}{g_{2m}(v_1,\dots,v_{2m})}\prod_{i=1}^m\varphi_+(v_i)\prod_{j=m+1}^{2m}\varphi_-(v_j),\quad G_{N,R}(V):=\frac{1}{N!}\sum_{\sigma\in S_N}\widetilde G_{N,R}(V_\sigma),
\]
and $F_{N,R}:=(1-p)+p\,G_{N,R}\in C^\infty(\mathcal S_N)$. Both $\sqrt{\widetilde G_{N,R}}=g_{2m}^{-1/2}\prod u_\pm(v_i)$ and $\widetilde G_{N,R}^{1/4}=g_{2m}^{-1/4}\prod h_\pm(v_i)$ belong to $C^\infty(\mathcal S_N)$.

\emph{Verification of \eqref{eq:fp-bounds1} and $M_{2k}(F_{N,R})\le C_k$.}
By Stirling's formula, $\log(g_{2m}^{-1})\le\frac34 N$ and $\log\prod\varphi_\pm\le 2m\log(C\delta^{-3})\le\frac14 N$ for $R\ge R_0$, so $\widetilde G_{N,R}\le\mathrm e^N$, whence $F_{N,R}\le\mathrm e^N$ and $h(F_{N,R})\le p\le 1$. Similarly, $M_{2k}(F_{N,R})=(1-p)M_{2k}(1)+p\,\E_{\widetilde G_{N,R}}[\frac1N\sum_{i=1}^N|v_i|^{2k}]\le C_k'$. For $i_N(F_{N,R})$, notice that for any smooth $A,B\ge 0$ with $\sqrt A,\sqrt B\in C^1$, $|\nabla\sqrt{A+B}|^2\le|\nabla\sqrt A|^2+|\nabla\sqrt B|^2$ pointwise everywhere (by Cauchy--Schwarz when $A,B>0$, and trivially when $B=0$ since $\nabla B=2\sqrt B\nabla\sqrt B=0$), so $i_N(F_{N,R})\le p\,i_N(\widetilde G_{N,R})$. Since $\nabla_{v_i}(g_{2m}^{-1/2})=\frac12\lambda(V)(v_i+\frac Pn)g_{2m}^{-1/2}$ with $\lambda(V):=\frac{3n-5}{3n\tau_{\mathrm{bulk}}}\in[\frac12,2]$, we have $|\nabla_{\mathcal S_N}\sqrt{\widetilde G_{N,R}}|^2\le|\nabla_{\R^{3N}}\sqrt{\widetilde G_{N,R}}|^2\le 2g_{2m}^{-1}\sum_{i=1}^{2m}\bigl(|\nabla u_\pm(v_i)|^2+4|v_i+\frac Pn|^2 u_\pm(v_i)^2\bigr)\prod_{r\ne i}\varphi_\pm(v_r)$, whose integral over $\mathcal S_N$ is at most $C\cdot 2m(\delta^{-2}+R^2)$. Dividing by $N$ and multiplying by $p=R^{-(2k-2)}$ (noting $\delta^{-2}=R^{\frac{4k+4}{4+\alpha}}\gg R^2$ as $k>9$) gives $i_N(F_{N,R})\le C_k R^{-2k}\delta^{-2}=C_k R^{-\frac{2(2+\alpha)k-4}{4+\alpha}}\to 0$.

\emph{Verification of $\mathcal J_\gamma(F_{N,R})+\mathcal J_{\gamma,4}(F_{N,R})\le C_k$.}
First note the elementary pointwise subadditivity $|\nabla(A+B)^{1/4}|^4\le|\nabla A^{1/4}|^4+|\nabla B^{1/4}|^4$ for smooth $A,B\ge 0$ with $A^{1/4},B^{1/4}\in C^1$ (by H\"older $(A^{3/4}x+B^{3/4}y)^4\le(A+B)^3(x^4+y^4)$ when $A,B>0$, and $\nabla B=4B^{3/4}\nabla B^{1/4}=0$ when $B=0$), so $\mathcal J_{\gamma,4}(F_{N,R})\le p\,\mathcal J_{\gamma,4}(\widetilde G_{N,R})$. For $\mathcal J_\gamma$ (where $r_{ij}^{-2-\alpha}=r_{ij}^{-3}$ is non-integrable at $v_i=v_j$ for $\alpha=1$ unless gradients cancel on the diagonal), write $(P_\sigma V)_{\sigma(a)}:=v_a$ for $\sigma\in S_N$ so that $G_{N,R}(V)=\frac{1}{N!}\sum_{\sigma\in S_N}\widetilde G_{N,R}(P_\sigma V)$ and $P_\sigma P_{\tau_{ab}}V=P_{\tau_{\sigma(a)\sigma(b)}}P_\sigma V$. For each fixed unordered pair $\{a,b\}$, pairing $\sigma\in S_N$ with $\sigma\tau_{ab}$ writes $G_{N,R}(V)=\frac{1}{N!}\sum_{\sigma\in S_N}\frac12\bigl(\widetilde G_{N,R}(P_\sigma V)+\widetilde G_{N,R}(P_\sigma P_{\tau_{ab}}V)\bigr)$; applying convexity to the pair-$(a,b)$ integral and changing variables $W=P_\sigma V$ sends $\{a,b\}$ to the slot pair $\{i,j\}=\{\sigma(a),\sigma(b)\}$ with $\widetilde G_{N,R}(P_\sigma P_{\tau_{ab}}V)=\widetilde G_{N,R}(P_{\tau_{ij}}W)$. Writing $\widehat G_{ij}(W):=\frac12\bigl(\widetilde G_{N,R}(W)+\widetilde G_{N,R}(P_{\tau_{ij}}W)\bigr)$ and averaging over all $\binom{N}{2}$ pairs yields
\[
\mathcal J_\gamma(F_{N,R})\le p\,\mathcal J_\gamma(G_{N,R})\le\frac{p}{N(N-1)}\sum_{1\le i<j\le N}\int_{\mathcal S_N}r_{ij}^{-2-\alpha}\bigl|\Pi(v_i-v_j)(\nabla_i-\nabla_j)\sqrt{\widehat G_{ij}}\bigr|^2\dd\pi_N.
\]
We also record the elementary Glaeser bound: for any nonnegative $u\in C_c^2(\R^3)$ with $M_2:=\|D^2u\|_\infty$ (the supremum over $\R^3$ of the Euclidean operator norm of $D^2u$) and any $x,y\in\R^3$ with $u(x)^2+u(y)^2>0$, assuming without loss of generality $u(y)\ge u(x)$, Taylor's theorem along $-\nabla u(y)$ gives $|\nabla u(y)|^2\le 2M_2u(y)$ while the mean value theorem gives $|u(y)-u(x)|\le\min\{u(y),\,(|\nabla u(y)|+M_2|x-y|)|x-y|\}$, whence $|u(y)-u(x)||\nabla u(y)|\le 4M_2 u(y)|x-y|$ (testing $|\nabla u(y)|\ge M_2|x-y|$ versus $|\nabla u(y)|<M_2|x-y|$) and therefore
\begin{equation}\label{eq:glaeser-pair}
\frac{\bigl|u(x)\nabla u(x)-u(y)\nabla u(y)\bigr|}{\sqrt{u(x)^2+u(y)^2}}\le\frac{u(x)|\nabla u(x)-\nabla u(y)|+|u(x)-u(y)||\nabla u(y)|}{u(y)}\le 5\,\|D^2 u\|_\infty\,|x-y|
\end{equation}
(and on the simultaneous zero set $\{u(x)=u(y)=0\}$, the Lipschitz function $\sqrt{u(x)^2+u(y)^2}$ has zero weak gradient almost everywhere).
Now bound all four pair classes (denoting $I_+=\{1,\dots,m\}$ and $I_-=\{m+1,\dots,2m\}$):
\begin{enumerate}
\item[(i)] \emph{Same-cluster pairs ($i,j\in I_+$ or $i,j\in I_-$; $2\binom m2\le\frac{N^2}{256R^4}$ pairs).} Here $\widehat G_{ij}=\widetilde G_{N,R}$, and $\Pi(v_i-v_j)(\nabla_i-\nabla_j)(g_{2m}^{-1/2})=\frac12\lambda(V)\Pi(v_i-v_j)(v_i-v_j)g_{2m}^{-1/2}=0$ identically (and likewise for $g_{2m}^{-1/4}$). For $\mathcal J_\gamma$, we have $u_+(v_j)\nabla u_+(v_i)-u_+(v_i)\nabla u_+(v_j)=(u_+(v_j)-u_+(v_i))\nabla u_+(v_i)+u_+(v_i)(\nabla u_+(v_i)-\nabla u_+(v_j))$, whose norm is at most $C\delta^{-5}|v_i-v_j|$ everywhere on $E_+\times E_+$ (since $\|u_+\|_\infty\lesssim\delta^{-3/2}$, $\|\nabla u_+\|_\infty\lesssim\delta^{-5/2}$, $\|D^2u_+\|_\infty\lesssim\delta^{-7/2}$). Squaring, multiplying by $|v_i-v_j|^{-2-\alpha}$, and integrating over $E_+\times E_+$ gives at most $C\delta^{-10}\iint_{E_+\times E_+}|v-w|^{-\alpha}\dd v\dd w\le C'\delta^{-10}\cdot\delta^3\cdot\delta^{3-\alpha}=C'\delta^{-(4+\alpha)}$. For $\mathcal J_{\gamma,4}$, $|h_+(v_j)\nabla h_+(v_i)-h_+(v_i)\nabla h_+(v_j)|\le C\delta^{-5/2}$ on $E_+\times E_+$, so $\iint_{E_+\times E_+}|v-w|^{-\alpha}C^4\delta^{-10}\dd v\dd w\le C'\delta^{-(4+\alpha)}$. Multiplying by $p\cdot\frac{2\binom m2}{N(N-1)}\le C p R^{-4}$ yields at most $C p R^{-4}\delta^{-(4+\alpha)}=C R^{-(2k+2)}R^{2k+2}=C$.
\item[(ii)] \emph{Opposite-cluster pairs ($i\in I_+,j\in I_-$; $m^2\le\frac{N^2}{256R^4}$ pairs).} Since $E_+$ and $E_-$ are separated by distance $\ge R$, by convexity we bound $\widehat G_{ij}$ by $\widetilde G_{N,R}$ directly; $\Pi(v_i-v_j)(\nabla_i-\nabla_j)g_{2m}=0$ again, giving at most $p\cdot CR^{-4}(R^{-2-\alpha}\delta^{-2}+R^{-\alpha}\delta^{-4})\le C$ (since $R^{-2}\delta^{-2}\ll\delta^{-4}$ and $R^{-\alpha}\ll\delta^{-\alpha}$).
\item[(iii)] \emph{Cluster-vs-bulk pairs ($i\le 2m, l>2m$; $2mn\le\frac{N^2}{8R^2}$ pairs).} Given $(v_1,\dots,v_{2m})$, $v_l$ has marginal density $q_n(w)\le C_{\mathrm{abs}}\mathrm e^{-c_0|w|^2}$ on $\R^3$.
  \begin{itemize}
  \item For $\mathcal J_{\gamma,4}$ (weight $r_{il}^{-\alpha}$, integrable for $\alpha\le 1<3$): using $\Pi(v_i-v_l)(v_i+\frac Pn)=\Pi(v_i-v_l)(v_l+\frac Pn)$ (norm $\le|v_l|+1$) and splitting $\{|w|\le\frac12 R\}$ (where $|v_i-w|\ge\frac12R-\epsilon_0\delta\ge\frac13R$) and $\{|w|>\frac12 R\}$ (where $q_n(w)\le C_{\mathrm{abs}}\mathrm e^{-c_0|w|^2}$ absorbs both $|v_i-w|^{-\alpha}$ and $1+|w|^4$ to $O(\mathrm e^{-c_1R^2})$) yields at most $p\cdot\frac{C}{R^2}(R^{-\alpha}\delta^{-4}+R^{-\alpha})$. Because $k>k_*^{\mathrm{FI}}(\alpha)=1+\frac8\alpha$ implies $2\alpha k>16+2\alpha$ and hence $(4+\alpha)(2k+\alpha)-(8k+8)=2\alpha k+4\alpha+\alpha^2-8>8$, we have $p R^{-2-\alpha}\delta^{-4}=R^{-(2k+\alpha)+\frac{8k+8}{4+\alpha}}\le 1$.
  \item For $\mathcal J_\gamma$: split the integral of $\widehat G_{il}$ into $\{|v_i-v_l|\ge\frac13 R\}$ and $\{|v_i-v_l|<\frac13 R\}$. On $\{|v_i-v_l|\ge\frac13 R\}$, convexity bounds $\widehat G_{il}$ by $\widetilde G_{N,R}$ directly, contributing at most $p\cdot\frac{C}{R^2}(R^{-2-\alpha}\delta^{-2}+R^{-2-\alpha})\le C$. On $\{|v_i-v_l|<\frac13 R\}$, holding the remaining $2m-1$ cluster variables $V_C'$ fixed, we have $\widehat G_{il}(V)=\frac12(\prod_{r\le 2m,r\ne i}\varphi_\pm(v_r))(u(v_i)^2+u(v_l)^2)$ where $u(v):=g_{2m}(v,V_C')^{-1/2}u_\pm(v)\in C_c^\infty(E_\pm)$. On $E_\pm$, $|\nabla_v\log g_{2m}|\le 4R$ and $|D_v^2\log g_{2m}|\le CR^2$ while $\delta^{-1}\gg R$, so $\|D^2 u\|_\infty\le C(\sup_{v\in E_\pm}g_{2m}(v,V_C')^{-1/2})\delta^{-7/2}$. Moreover, for any $v,w\in E_\pm$, $||v|^2-|w|^2|\le 10R\delta$ gives $g_{2m}(w,V_C')/g_{2m}(v,V_C')=\exp(O(R\delta))\in[\frac12,2]$. Applying \eqref{eq:glaeser-pair} to $u$ on $\{|v_i-v_l|<\frac13R\}$ yields
  \[
  r_{il}^{-2-\alpha}\bigl|\Pi(v_i-v_l)(\nabla_i-\nabla_l)\sqrt{\widehat G_{il}}\bigr|^2
  \le C\delta^{-7}r_{il}^{-\alpha}\Bigl(\sup_{E_\pm}g_{2m}^{-1}\Bigr)\Bigl(\prod_{r\ne i}\varphi_\pm(v_r)\Bigr)\mathbf 1_{\{v_i\in E_\pm\text{ or }v_l\in E_\pm\}}.
  \]
  By symmetry between $v_i\in E_\pm$ and $v_l\in E_\pm$, integrating over $v_i\in E_\pm$ and $v_l\in B_{R/3}(v_i)$ (where $|v_l|>\frac12R$, so $q_n(v_l)\le C_{\mathrm{abs}}\mathrm e^{-c_0R^2}$, and $g_{2m}(v_i,V_C')$ cancels $\sup_{E_\pm}g_{2m}^{-1}$ up to a factor $2$) gives at most $C\delta^{-7}R^{3-\alpha}\mathrm e^{-c_0R^2}\ll 1$.
  \end{itemize}
\item[(iv)] \emph{Bulk-vs-bulk pairs ($l,l'>2m$).} Both gradients vanish identically, contributing $0$.
\end{enumerate}
Summing (i)--(iv) proves \eqref{eq:fp-bounds2}.

\emph{Verification of the blowup \eqref{eq:fp-blowup}.}
By Lemma~\ref{lem:semigroup-fi}(d), $\Psi_k\in\mathscr D(\mathcal L_{\mathrm L,\gamma})$ ($k>9$), so
\[
\left.\frac{\dd}{\dd t}\right|_{t=0^+}M_{2k}(S_tF_{N,R})=p\,\E_{\widetilde G_{N,R}}[\mathcal L_{\mathrm L,\gamma}\Psi_k].
\]
\begin{itemize}
\item \emph{Same-cluster pairs ($2\binom m2\ge\frac12 m^2\ge\frac{N^2}{1024R^4}$ pairs).} Write $v_i=Re_1+\delta w_i$ and $v_j=Re_1+\delta w_j$ with $w_i=(\epsilon_0X_i,Y_i)$ and $w_j=(\epsilon_0X_j,Y_j)$ for $i,j\in I_+$ (symmetrically for $I_-$), and set $\xi:=\epsilon_0(X_i-X_j)$, $\eta:=Y_i-Y_j$, and $b:=\xi^2+|\eta|^2$. Then $|v_i-v_j|=\delta\sqrt b$, $|w_i|,|w_j|\le 2$, and the mean value theorem for $s\mapsto s^{k-1}$ at energies $R^2(1+O(\delta/R))$ gives the uniform additive expansions
\[
|v_i|^{2k-4}+|v_j|^{2k-4}=2R^{2k-4}\bigl(1+O_k(\delta/R)\bigr),\qquad |v_i\times v_j|^2=R^2\delta^2\bigl(|\eta|^2+O((\delta/R)b)\bigr),
\]
\[
(|v_i|^{2k-2}-|v_j|^{2k-2})(|v_i|^2-|v_j|^2)=(k-1)R^{2k-2}\delta^2\bigl(4\xi^2+O_k((\delta/R)b)\bigr).
\]
Dividing the bracket of \eqref{eq:landau-Qij} by $\delta^{2+\alpha}b^{1+\alpha/2}$ (so the error is at most $C_k R^{2k-2}\delta^{-\alpha}R^{-1}|\eta|^{-\alpha}$ with $\E[|\eta|^{-\alpha}]<\infty$) and using \eqref{eq:fp-pos} yields $\E_{\widetilde G_{N,R}}[\mathcal Q_{ij,0}^\phi]\ge 4k(k-1)\kappa_0 R^{2k-2}\delta^{-\alpha}$ for $R\ge R_0$. Multiplying by $p=R^{-(2k-2)}$ and $\frac{2\binom m2}{N(N-1)}\ge\frac{1}{1024R^4}$ gives at least
\[
c_k\,R^{-4}\delta^{-\alpha}=c_k\,R^{-4+\frac{\alpha(2k+2)}{4+\alpha}}=c_k\,R^{\frac{2\alpha(k-k_*^{\mathrm{FI}}(\alpha))}{4+\alpha}}.
\]
\item \emph{Remaining pairs.} Opposite-cluster pairs ($|v_i-v_j|\ge R$, $||v_i|^2-|v_j|^2|\le 4R\delta$) contribute $O(R^{-4-\alpha})$; cluster-vs-bulk pairs (using $||v_i|^2-|v_l|^2|\le|v_i-v_l|(|v_i|+|v_l|)$ and the mean value theorem, giving negative-term magnitude at most $C_k|v_i-v_l|^{-\alpha}(|v_i|+|v_l|)^{2k-2}$, against the Gaussian split $\{|w|\le\frac12R\}$ with $|v_i-w|\ge\frac13R$ versus $\{|w|>\frac12R\}$) contribute at least $-C_k R^{-2-\alpha}$; bulk-vs-bulk pairs vanish identically by fiberwise divergence on $\Sph_{ll'}$.
\end{itemize}
Combining all pair contributions proves \eqref{eq:fp-blowup}.
\end{proof}

\section{Self-contained Maxwell MLSI, Aubin--Beckner localization, and \texorpdfstring{$L^\infty$}{L-infinity}-free static inequalities}\label{sec:static-ab}

To turn the linear moment propagation of Section~\ref{sec:fisher-moments} into uniform-in-$N$ quantitative relaxation without propagation of chaos and without $L^\infty$ hypotheses, we assemble three self-contained static ingredients on the Boltzmann sphere $\mathcal S_N$ (reproducing item~1 from~\cite[Theorem~2.1 and Lemma~2.7]{Go26b} and extending item~3 from~\cite[Proposition~3.2]{Go26b} to $-\sqrt{20}\le\gamma\le 0$ so that this paper is self-contained, while item~2 is new here):
\begin{enumerate}
\item a constructive uniform-in-$m$ modified logarithmic Sobolev inequality for 3D $m$-particle Maxwell Landau ($\gamma=0$) on $\mathcal S_m(u,\tau)$ for all $m\ge6$ (Theorem~\ref{thm:maxwell-lsi}), together with a seven-particle logarithmic entropy bound (Lemma~\ref{lem:seven-log});
\item a localized entropy bound on $\mathcal S_N$ ($N\ge3$) derived from Beckner's sharp Sobolev inequality~\cite{Be93} (building on~\cite{Au76}) that controls $\frac1N\E_F[(\log F)_+;A]$ purely in terms of $\PP_F(A)$ and $i_N(F)$ (Lemma~\ref{lem:ab-localized}); and
\item a randomized smooth coin-flip master static inequality on $\mathcal S_N$ (Proposition~\ref{prop:master-static}) yielding both the bounded-density and $L^\infty$-free $L^{|\gamma|/2}$-scaling Landau inequalities (Theorem~\ref{thm:static-fi}).
\end{enumerate}

Recall from Section~\ref{sec:notation} that for $m\ge3$, $u_0\in\R^3$, and $\tau>0$, $\mathcal S_m(u_0,\tau)$ carries its uniform probability measure $\pi_{m,u_0,\tau}$, $\mathcal S_m:=\mathcal S_m(0,1)$, $\pi_m:=\pi_{m,0,1}$, and for smooth functions $f$ on $\mathcal S_m(u_0,\tau)$,
\[
\bigl|\nabla_{\Sph_{ij}}f(V)\bigr|^2
=\frac14|v_i-v_j|^2\bigl|\Pi(v_i-v_j)(\nabla_{v_i}-\nabla_{v_j})f(V)\bigr|^2
=\frac14\bigl|(v_i-v_j)\times(\nabla_{v_i}-\nabla_{v_j})f(V)\bigr|^2.
\]
Let $\mathcal E_{\mathrm L,0}^{(m)}$ be the Friedrichs closure on $L^2(\pi_{m,u_0,\tau})$ of the Maxwell ($\gamma=0$) Dirichlet form~\eqref{eq:dirichlet-def},
\[
\mathcal E_{\mathrm L,0}^{(m)}(f):=\frac{4}{m-1}\sum_{1\le i<j\le m}\int_{\mathcal S_m(u_0,\tau)}\bigl|\nabla_{\Sph_{ij}}f\bigr|^2\dd\pi_{m,u_0,\tau}
\]
on $C^\infty(\mathcal S_m(u_0,\tau))$, with domain $\mathscr D(\mathcal E_{\mathrm L,0}^{(m)})$, and for any probability density $G$ on $\mathcal S_m(u_0,\tau)$ set $D_{\mathrm L,0}^{(m)}(G):=\frac4m\mathcal E_{\mathrm L,0}^{(m)}(\sqrt G)$ when $\sqrt G\in\mathscr D(\mathcal E_{\mathrm L,0}^{(m)})$ and $+\infty$ otherwise. Under the affine bijection $v_i=u_0+\tau^{1/2}\tilde v_i$ from $\mathcal S_m$ to $\mathcal S_m(u_0,\tau)$, both $H(G)$ and $D_{\mathrm L,0}^{(m)}(G)$ are identically invariant.

\subsection{Uniform-in-\texorpdfstring{$m$}{m} Maxwell Landau logarithmic Sobolev inequality}\label{sec:maxwell-lsi}

\begin{theorem}[Uniform-in-$m$ 3D Maxwell Landau logarithmic Sobolev inequality]\label{thm:maxwell-lsi}
There exists a constructive absolute constant $C_{\mathrm{abs}}>0$ such that for every $m\ge6$, every $u_0\in\R^3$, every $\tau>0$, and every probability density $G$ on $\mathcal S_m(u_0,\tau)$ (not necessarily symmetric),
\begin{equation}\label{eq:maxwell-lsi}
h(G)=\frac1m\,H(G)\le C_{\mathrm{abs}}\,D_{\mathrm L,0}^{(m)}(G).
\end{equation}
\end{theorem}

The proof is completely constructive; its only external inputs are the Bakry--\'Emery logarithmic Sobolev inequality~\cite{BE} on round spheres $S^d(1)$ ($d\ge2$) and Beckner's sharp Sobolev inequality~\cite{Be93} (building on Aubin~\cite{Au76}) on $S^d(1)$ ($d\ge3$). By translation and scale invariance we work on $(\mathcal S_m,\pi_m)$. If $D_{\mathrm L,0}^{(m)}(G)<\infty$ then $\sqrt G\in\mathscr D(\mathcal E_{\mathrm L,0}^{(m)})$, so choosing $f_n\in C^\infty(\mathcal S_m)$ with $f_n\to\sqrt G$ in $L^2(\pi_m)$ and $\mathcal E_{\mathrm L,0}^{(m)}(f_n)\to\mathcal E_{\mathrm L,0}^{(m)}(\sqrt G)$, the smooth positive densities $G_n:=c_n^{-1}(f_n^2+n^{-2})$ ($c_n\to1$) satisfy $\limsup_{n\to\infty}D_{\mathrm L,0}^{(m)}(G_n)\le D_{\mathrm L,0}^{(m)}(G)$ (via $|\nabla_{\Sph_{ij}}\sqrt{f_n^2+n^{-2}}|\le|\nabla_{\Sph_{ij}}f_n|$) and $H(G)\le\liminf_{n\to\infty}H(G_n)$ (passing to an a.e.-convergent subsequence and applying Fatou's lemma to $G_n\log G_n-G_n+1\ge0$). Hence it suffices to prove Theorem~\ref{thm:maxwell-lsi} and Lemma~\ref{lem:seven-log} for smooth strictly positive densities $G\in C^\infty(\mathcal S_m)$.

For $V=(v_1,\dots,v_m)\in\mathcal S_m$, let $C(V):=\frac1m\sum_{i=1}^mv_i\otimes v_i\in\mathrm{Sym}_3^+(\R)$ ($\operatorname{tr}C(V)=3$) have ordered eigenvalues $\lambda_1\ge\lambda_2\ge\lambda_3\ge0$ ($\lambda_1\ge1$), and define the collinearity parameter
\[
u(V):=\frac{\lambda_2+\lambda_3}{3}=1-\frac{\lambda_1}{3}\in\Bigl[0,\frac23\Bigr].
\]
For $w=(w_1,\dots,w_m)\in T_V\mathcal S_m$ ($\sum_{i=1}^mw_i=0$ and $\sum_{i=1}^mv_i\cdot w_i=0$), define the nonnegative quadratic form $\mathcal W(V;w):=\sum_{i=1}^mw_i^{\mathsf T}(3I_3-C(V))w_i$, and for $f\in C^\infty(\mathcal S_m)$ define the reduced Dirichlet form
\[
\mathcal E(f):=\int_{\mathcal S_m}\mathcal W\bigl(V;\nabla_{\mathcal S_m}f(V)\bigr)\dd\pi_m(V).
\]
The eigenvalues of $3I_3-C(V)$ are $(\beta_1,\beta_2,\beta_3):=(3u,\lambda_1+\lambda_3,\lambda_1+\lambda_2)$, so $\beta_2,\beta_3\ge\lambda_1\ge1$ everywhere and $3I_3-C(V)$ degenerates solely along the top eigendirection $e_1(V)$ at 1D collinearity $u(V)=0$.

\begin{lemma}[Exact 3D Maxwell Landau identity on $T_V\mathcal S_m$]\label{lem:quad-id}
For every $m\ge3$, every $V\in\mathcal S_m$, and every $w=(w_1,\dots,w_m)\in T_V\mathcal S_m$,
\begin{multline}\label{eq:quad-id}
\frac1m\sum_{1\le i<j\le m}\bigl|(v_i-v_j)\times(w_i-w_j)\bigr|^2
=\sum_{i=1}^m|v_i\times w_i|^2+\mathcal W(V;w)\\
+\frac1m\Bigl|\sum_{i=1}^mv_i\times w_i\Bigr|^2+\frac1m\Bigl\|\sum_{i=1}^mv_i\otimes w_i\Bigr\|_{\mathrm F}^2.
\end{multline}
Consequently, for every $f\in C^\infty(\mathcal S_m)$ and every smooth positive density $G\in C^\infty(\mathcal S_m)$,
\begin{equation}\label{eq:E-le-EL0}
\mathcal E(f)\le\frac{m-1}{m}\,\mathcal E_{\mathrm L,0}^{(m)}(f),\qquad\mathcal E\bigl(\sqrt G\bigr)\le\frac{m-1}{4}\,D_{\mathrm L,0}^{(m)}(G).
\end{equation}
\end{lemma}
\begin{proof}
Set $L_i:=v_i\times w_i$, so $(v_i-v_j)\times(w_i-w_j)=(L_i+L_j)-(v_i\times w_j+v_j\times w_i)$. Expanding $\frac{1}{2m}\sum_{i,j}|(v_i-v_j)\times(w_i-w_j)|^2$ yields:
(i)~$\frac{1}{2m}\sum_{i,j}|L_i+L_j|^2=\sum_i|L_i|^2+\frac1m|\sum_i L_i|^2$;
(ii)~cross terms $-\frac2m\sum_i L_i\cdot(v_i\times\sum_j w_j)-\frac2m\sum_i L_i\cdot((\sum_j v_j)\times w_i)=0$ since $\sum_j v_j=\sum_j w_j=0$; and
(iii)~$\frac1m\sum_{i,j}|v_i\times w_j|^2+\frac1m\sum_{i,j}(v_i\times w_j)\cdot(v_j\times w_i)=\mathcal W(V;w)+\frac1m\|\sum_i v_i\otimes w_i\|_{\mathrm F}^2$ by Lagrange's identity, Binet--Cauchy, and $\sum_i v_i\cdot w_i=0$.
Summing (i)--(iii) gives~\eqref{eq:quad-id}; dropping the nonnegative terms and integrating with $w=\nabla_{\mathcal S_m}f$ (noting $(v_i-v_j)\times(\nabla_{v_i}-\nabla_{v_j})$ annihilates $(1,\dots,1)\otimes\R^3$ and $V$) yields~\eqref{eq:E-le-EL0}.
\end{proof}

Fix an orthonormal basis of $W:=\{x\in\R^m:\sum_{i=1}^mx_i=0\}$, identifying $V\in\mathcal S_m$ with $Y\in\R^{3\times(m-1)}$ satisfying $\|Y\|_{\mathrm F}^2=3m$ and $C(V)=\frac1mYY^{\mathsf T}$. Let $\Omega:=\{C\in\mathrm{Sym}_3^+(\R):\operatorname{tr}C=3\}$ and $\nu_m:=C_\#\pi_m$. For $m\ge4$, $\nu_m$ gives full measure to $\Omega^\circ=\{C\in\Omega:C>0\}$, and on $\Omega^\circ$ the fiber $\mathcal M_C:=\{V\in\mathcal S_m:C(V)=C\}$ is parametrized bijectively by the Stiefel manifold $V_3(\R^{m-1})=\{U\in\R^{3\times(m-1)}:UU^{\mathsf T}=I_3\}$ via $Y=m^{1/2}C^{1/2}U$, with conditional measure $\pi_C$ equal to the pushforward of the unique $O(m-1)$-invariant probability measure $\sigma_{V_3}$ on $V_3(\R^{m-1})$. For smooth positive $G\in C^\infty(\mathcal S_m)$, let $q(C):=\int_{\mathcal M_C}G\dd\pi_C$ and $G_C:=q(C)^{-1}G|_{\mathcal M_C}$; by the entropy chain rule,
\begin{equation}\label{eq:chain-base-fiber}
H(G)=H_{\nu_m}(q)+\int_\Omega H_{\pi_C}(G_C)\,q(C)\dd\nu_m(C).
\end{equation}

\begin{lemma}[Base entropy and base variance without collinearity loss]\label{lem:base-lsi}
For every $m\ge4$, every smooth positive density $G\in C^\infty(\mathcal S_m)$ with covariance marginal $q$, and every $f\in C^\infty(\mathcal S_m)$ with fiber average $\bar f(C):=\int_{\mathcal M_C}f\dd\pi_C$,
\begin{align}
\int_{\mathcal S_m}\bigl|\nabla_{\mathcal S_m}\sqrt{q\circ C}\bigr|^2\dd\pi_m&\le 2\,\mathcal E\bigl(\sqrt G\bigr),\label{eq:base-fisher}\\
\frac1m\,H_{\nu_m}(q)&\le\frac{3(m-1)}{3m-5}\,D_{\mathrm L,0}^{(m)}(G)\le 3\,D_{\mathrm L,0}^{(m)}(G),\label{eq:base-ent}\\
\operatorname{Var}_{\nu_m}(\bar f)&\le\frac{6m}{3m-4}\,\mathcal E(f)\le 3\,\mathcal E(f).\label{eq:base-var}
\end{align}
\end{lemma}
\begin{proof}
For any smooth $\psi\in C^\infty(\Omega^\circ)$, $(\nabla_{\mathcal S_m}(\psi\circ C))_i=\frac2m A(C)v_i$ for a symmetric $A(C)\in\mathrm{Sym}_3(\R)$ with $\operatorname{tr}(A(C)C)=0$, giving $|\nabla_{\mathcal S_m}(\psi\circ C)|^2=\frac4m\operatorname{tr}(A(C)^2C)$. For any smooth $B:\Omega^\circ\to\mathrm{Sym}_3(\R)$ with $\operatorname{tr}(B(C)C)=0$ and $\varphi\in C_c^\infty(\Omega^\circ)$, the tangent field $Z_B(V)_i:=\frac2m B(C(V))v_i$ satisfies that $\varphi(C)Z_B$ is $O(m-1)$-equivariant (equivalently, extending $\varphi,B$ homogeneously of degree~$0$ via $\widehat C(Y):=\frac{3m}{\|Y\|_{\mathrm F}^2}C(Y)$ makes $\varphi(\widehat C)Z_B$ homogeneous of degree~$1$, tangent to $\mathcal S_m$, with $\sum_r\frac{\partial\widehat C_{pq}}{\partial Y_{\alpha r}}Y_{\beta r}=\delta_{\alpha p}C_{q\beta}+\delta_{\alpha q}C_{p\beta}-\frac23C_{pq}C_{\alpha\beta}$ on $\mathcal S_m$), so $\operatorname{div}_{\mathcal S_m}(\varphi(C)Z_B)$ depends solely on $C$. Integrating by parts against $h\in C^\infty(\mathcal S_m)$ and varying $\varphi\in C_c^\infty(\Omega^\circ)$ yields
\begin{equation}\label{eq:base-proj}
\int_{\mathcal M_C}\langle Z_B,\nabla_{\mathcal S_m}h\rangle\dd\pi_C=\langle Z_B,\nabla_{\mathcal S_m}(\bar h\circ C)\rangle\qquad(\forall\,C\in\Omega^\circ).
\end{equation}

We next claim that for every $C\in\Omega^\circ$ and every $A\in\mathrm{Sym}_3(\R)$ with $\operatorname{tr}(AC)=0$,
\begin{equation}\label{eq:base-matrix}
\operatorname{tr}\bigl(A(3I_3-C)^{-1}AC\bigr)\le 2\,\operatorname{tr}(A^2C).
\end{equation}
Diagonalizing $C=\mathrm{diag}(\lambda_1,\lambda_2,\lambda_3)$ ($\lambda_1\ge\lambda_2\ge\lambda_3>0$, $\sum\lambda_a=3$, so $\lambda_1\ge1$, $\lambda_2\le\frac32$, $\lambda_3\le1$): for the diagonal $a=1$, $\lambda_1A_{11}=-(\lambda_2A_{22}+\lambda_3A_{33})$ and $3-\lambda_1=\lambda_2+\lambda_3$ cancel the singularity by Cauchy--Schwarz, giving $\frac{\lambda_1}{3-\lambda_1}A_{11}^2=\frac{(\lambda_2A_{22}+\lambda_3A_{33})^2}{\lambda_1(\lambda_2+\lambda_3)}\le\lambda_2A_{22}^2+\lambda_3A_{33}^2$; for $a=2,3$, $3-\lambda_2\ge\frac32$ and $3-\lambda_3\ge2$ contribute at most $\frac23(\lambda_2A_{22}^2+\lambda_3A_{33}^2)$, so the diagonal sum is $\le\frac53(\lambda_2A_{22}^2+\lambda_3A_{33}^2)\le2\sum_a\lambda_aA_{aa}^2$. For off-diagonal pairs $(1,b)$ ($b\in\{2,3\}$, $\{1,b,c\}=\{1,2,3\}$), $\frac{\lambda_b}{\lambda_b+\lambda_c}+\frac{\lambda_1}{\lambda_1+\lambda_c}\le2\le2(\lambda_1+\lambda_b)$; for $(2,3)$, $\frac{\lambda_3}{\lambda_1+\lambda_3}+\frac{\lambda_2}{\lambda_1+\lambda_2}\le\frac{\lambda_2+\lambda_3}{\lambda_1}\le\lambda_2+\lambda_3$. Summing all nine entries proves~\eqref{eq:base-matrix}.

Applying~\eqref{eq:base-proj} with $h=G$ ($\bar h=q$) and $B=A$ where $\nabla_{\mathcal S_m}(\log(q\circ C))_i=\frac2m A(C)v_i$, Cauchy--Schwarz in the $(3I_3-C)$ inner product and~\eqref{eq:base-matrix} yield
\[
\Bigl(\frac4m\operatorname{tr}(A^2C)\Bigr)^2
\le\Bigl(\int_{\mathcal M_C}\mathcal W(V;\nabla_{\mathcal S_m}\log G)\,G_C\dd\pi_C\Bigr)\cdot\frac8m\operatorname{tr}(A^2C),
\]
so $|\nabla_{\mathcal S_m}\log(q\circ C)|^2\le2\int_{\mathcal M_C}\mathcal W(V;\nabla_{\mathcal S_m}\log G)G_C\dd\pi_C$ on $C^{-1}(\Omega^\circ)$. Because $(q\circ C)(Y)=\int_{O(m-1)}G(YO)\dd\mu_{O(m-1)}(O)$ is globally smooth and strictly positive on all of $\mathcal S_m$ (including across the $\pi_m$-null set $\{\det C=0\}$), multiplying by $\frac14 q(C)$ and integrating over $\Omega^\circ$ gives~\eqref{eq:base-fisher}. Since $\mathcal S_m$ has dimension $3m-4$, radius $(3m)^{1/2}$, and Ricci curvature $\frac{3m-5}{3m}$, Bakry--\'Emery~\cite{BE} and~\eqref{eq:E-le-EL0} yield~\eqref{eq:base-ent}. The same argument for $h=f$ (with $\bar f\circ C\in C^\infty(\mathcal S_m)$) and the spherical Poincar\'e inequality $\operatorname{Var}_{\pi_m}(\bar f\circ C)\le\frac{3m}{3m-4}\int_{\mathcal S_m}|\nabla_{\mathcal S_m}(\bar f\circ C)|^2\dd\pi_m$ give~\eqref{eq:base-var}.
\end{proof}

On $\{V\in\mathcal S_m:u(V)<\frac16\}$, we have $\lambda_1=3(1-u)>\frac52$ and $\lambda_2,\lambda_3\le\frac12$, so the top eigenspace projection $P_\parallel(V):=e_1(V)e_1(V)^{\mathsf T}$ and $P_\perp(V):=I_3-P_\parallel(V)$ are uniquely defined and $C^\infty$ through $\{u=0\}$.

\begin{lemma}[Collinear Hardy inequality for $\mathcal E$]\label{lem:collinear-hardy}
Let $\delta\in(0,\frac{1}{60})$ and let $\chi\in C^\infty([0,1];[0,1])$ satisfy $\chi\equiv1$ on $[0,\delta]$, $\chi\equiv0$ on $[\frac{1}{10},1]$, $\chi'\le0$, and $|\chi'|\le12$. Then for every $m\ge5$ and every $g\in C^\infty(\mathcal S_m)$,
\begin{equation}\label{eq:collinear-hardy}
\int_{\mathcal S_m}\frac{\chi(u(V))}{u(V)}\,g(V)^2\dd\pi_m(V)\le\frac{36}{m}\,\mathcal E(g)+\frac{96}{m}\int_{\{\delta\le u\le\frac{1}{10}\}}g(V)^2\dd\pi_m(V).
\end{equation}
\end{lemma}
\begin{proof}
For $\varepsilon>0$, define the smooth tangent vector field $W_\varepsilon$ on $\mathcal S_m$ by $W_{\varepsilon,i}(V):=\chi(u)(\frac{1}{u+\varepsilon}P_\perp v_i-\frac{u}{(u+\varepsilon)(1-u)}P_\parallel v_i)$ on $\{u<\frac16\}$ and $0$ on $\{u\ge\frac{1}{10}\}$ (tangency holds since $\sum v_i=0$, $\sum|P_\perp v_i|^2=3mu$, $\sum|P_\parallel v_i|^2=3m(1-u)$). Since $3I_3-C$ has eigenvalues $\beta_2,\beta_3\ge3(1-u)$ on $P_\perp$ and $\beta_1=3u$ on $P_\parallel$, on $\{0<u\le\frac{1}{10}\}$ (i.e.\ $\pi_m$-a.e.\ on $\{u\le\frac{1}{10}\}$, interpreting $(3I_3-C)^{-1}$ on its range at collinear points where $u=0$ and $P_\parallel W_\varepsilon=0$) we have
\begin{equation}\label{eq:W-norm}
\sum_{i=1}^mW_{\varepsilon,i}^{\mathsf T}(3I_3-C)^{-1}W_{\varepsilon,i}
\le\frac{2m\chi(u)^2}{1-u}\,\frac{u}{(u+\varepsilon)^2}\le\frac{20}{9}\,m\,\frac{\chi(u)}{u+\varepsilon}.
\end{equation}
Extending $W_\varepsilon$ homogeneously of degree~$1$ on $E=\{V:\sum v_i=0\}$ via $\widehat C(V):=\frac{3m}{\|V\|^2}C(V)$ gives $\operatorname{div}_{\mathcal S_m}W_\varepsilon=\operatorname{div}_EW_\varepsilon$. On $\mathcal S_m$, $\nabla_Eu_i=\frac{2}{3m}((1-u)P_\perp v_i-uP_\parallel v_i)$ satisfies $\nabla_Eu\cdot(P_\perp V)=-\nabla_Eu\cdot(P_\parallel V)=2u(1-u)$, while first-order eigenprojection perturbation $\dot e_1=\sum_{a=2}^3\frac{e_a^{\mathsf T}\dot Ce_1}{\lambda_1-\lambda_a}e_a$ yields $\operatorname{div}_E(P_\perp V)=2(m-1)-\sum_{a=2}^3\frac{\lambda_1+\lambda_a}{\lambda_1-\lambda_a}$ and $\operatorname{div}_E(P_\parallel V)=(m-1)+\sum_{a=2}^3\frac{\lambda_1+\lambda_a}{\lambda_1-\lambda_a}$. Writing $W_\varepsilon=f(u)P_\perp V-g(u)P_\parallel V$ with $f+g=\frac{\chi(u)}{(u+\varepsilon)(1-u)}$ gives
\[
\operatorname{div}_{\mathcal S_m}W_\varepsilon
=\Bigl(2(m-1)-\frac{m-1}{1-u}\,u-\frac{1}{1-u}\sum_{a=2}^3\frac{\lambda_1+\lambda_a}{\lambda_1-\lambda_a}+\frac{2u}{1-u}-\frac{2u}{u+\varepsilon}\Bigr)\frac{\chi(u)}{u+\varepsilon}+2\chi'(u)\,\frac{u}{u+\varepsilon}.
\]
On $\{u\le\frac{1}{10}\}$, $\lambda_1\ge\frac{27}{10}$ and $\lambda_2,\lambda_3\le\frac{3}{10}$, so $\frac{\lambda_1+\lambda_a}{\lambda_1-\lambda_a}\le\frac54$ ($a=2,3$), $\frac{1}{1-u}\sum_{a=2}^3\le\frac{25}{9}$, $\frac{u}{1-u}\le\frac19$, and $-\frac{2u}{u+\varepsilon}\ge-2$. Hence for all $m\ge5$, $2(m-1)-\frac{m-1}{9}-\frac{25}{9}-2=\frac{17m-60}{9}\ge\frac m2$, and $2\chi'(u)\frac{u}{u+\varepsilon}\ge-24\,\mathbf1_{\{\delta\le u\le\frac{1}{10}\}}$. Integrating $\operatorname{div}_{\mathcal S_m}W_\varepsilon$ against $g^2$ and setting $X_\varepsilon:=\int_{\mathcal S_m}\frac{\chi(u)}{u+\varepsilon}g^2\dd\pi_m$, integration by parts, Cauchy--Schwarz in the $(3I_3-C)$ inner product, \eqref{eq:W-norm}, and Young's inequality give
\[
\frac m2\,X_\varepsilon-24\int_{\{\delta\le u\le\frac{1}{10}\}}g^2\dd\pi_m
\le 2\,\mathcal E(g)^{1/2}\Bigl(\frac{20}{9}\,m\,X_\varepsilon\Bigr)^{1/2}
\le\frac m4\,X_\varepsilon+\frac{80}{9}\,\mathcal E(g).
\]
Dividing by $\frac m4$ and letting $\varepsilon\downarrow0$ by monotone convergence proves~\eqref{eq:collinear-hardy}.
\end{proof}

On the full-$\nu_m$-measure set $\Omega_{\mathrm{reg}}:=\{C\in\Omega:\lambda_1>\lambda_2>\lambda_3>0\}$, fix a measurable choice of orthonormal eigenbasis $(e_1(C),e_2(C),e_3(C))$ of $C$ (held fixed on each fiber $\mathcal M_C$). Writing the rows of $Y$ in this eigenbasis as $Y_a=(m\lambda_a)^{1/2}\hat Y_a$ ($a=1,2,3$), the Stiefel coordinate $U=(\hat Y_1,\hat Y_2,\hat Y_3)\in V_3(\R^{m-1})$ factors into three unit spheres $\hat Y_1\in S^{m-2}$, $\hat Y_2\in S^{m-3}(\hat Y_1^\perp)$, and $\hat Y_3\in S^{m-4}(\{\hat Y_1,\hat Y_2\}^\perp)$ with uniform measures $\sigma_1,\sigma_2,\sigma_3$. Write $\bar f_2:=\int_{S^{m-4}}f\dd\sigma_3$, $\bar f_1:=\int_{V_2}f\dd\sigma_2\dd\sigma_3$, and for $G_C$ write $\rho_1:=\int_{V_2}G_C\dd\sigma_2\dd\sigma_3$, $\rho_{2|1}:=\rho_1^{-1}\int_{S^{m-4}}G_C\dd\sigma_3$, and $G_{3|12}:=(\rho_1\rho_{2|1})^{-1}G_C$.

\begin{lemma}[Three-sphere parallel-transport bounds on $\mathcal M_C$]\label{lem:3sphere-fiber}
For every $m\ge6$, every $C\in\Omega_{\mathrm{reg}}$, every $f\in C^\infty(\mathcal S_m)$, and every smooth positive density $G\in C^\infty(\mathcal S_m)$, letting $\mathcal E_C(f):=\int_{\mathcal M_C}\mathcal W(V;\nabla_{\mathcal S_m}f)\dd\pi_C$:
\begin{align}
\frac1m\int_{\mathcal M_C}\bigl|\nabla_{\hat Y_3}f\bigr|^2\dd\pi_C&\le\mathcal E_C(f),\label{eq:grad-Y3}\\
\frac1m\int_{S^{m-2}}\int_{S^{m-3}}\bigl|\nabla_{\hat Y_2}\bar f_2\bigr|^2\dd\sigma_2\dd\sigma_1&\le 2\,\mathcal E_C(f),\label{eq:grad-Y2}\\
\frac{u(C)}{m}\int_{S^{m-2}}\bigl|\nabla_{\hat Y_1}\bar f_1\bigr|^2\dd\sigma_1&\le 3\,\mathcal E_C(f),\label{eq:grad-Y1}
\end{align}
and identically for the conditional square-root densities (since $q(C)$ is constant along $\mathcal M_C$):
\begin{align}
\frac1m\,\E_{G_C}\Bigl[\int_{S^{m-4}}\bigl|\nabla_{\hat Y_3}\sqrt{G_{3|12}}\bigr|^2\dd\sigma_3\Bigr]&\le q(C)^{-1}\,\mathcal E_C\bigl(\sqrt G\bigr),\label{eq:fisher-Y3}\\
\frac1m\,\E_{G_C}\Bigl[\int_{S^{m-3}}\bigl|\nabla_{\hat Y_2}\sqrt{\rho_{2|1}}\bigr|^2\dd\sigma_2\Bigr]&\le 2\,q(C)^{-1}\,\mathcal E_C\bigl(\sqrt G\bigr),\label{eq:fisher-Y2}\\
\frac{u(C)}{m}\int_{S^{m-2}}\bigl|\nabla_{\hat Y_1}\sqrt{\rho_1}\bigr|^2\dd\sigma_1&\le 3\,q(C)^{-1}\,\mathcal E_C\bigl(\sqrt G\bigr).\label{eq:fisher-Y1}
\end{align}
\end{lemma}
\begin{proof}
Let $\nabla^{(a)}f\in\R^{m-1}$ be the $a$-th row of $\nabla_{\mathcal S_m}f$ in the eigenbasis $(e_1,e_2,e_3)$, so $\mathcal W(V;\nabla_{\mathcal S_m}f)=\sum_{a=1}^3\beta_a|\nabla^{(a)}f|^2$ with $\beta_1=3u$, $\beta_2=\lambda_1+\lambda_3\ge\lambda_2$, $\beta_3=\lambda_1+\lambda_2\ge\lambda_3$. Varying $\hat Y_3$ along $\eta\in T_{\hat Y_3}S^{m-4}$ gives $|\nabla_{\hat Y_3}f|^2\le m\lambda_3|\nabla^{(3)}f|^2\le m\mathcal W$, proving~\eqref{eq:grad-Y3}. For~\eqref{eq:grad-Y2}, rotating in $\operatorname{span}(\hat Y_2,\eta)$ ($\eta\in T_{\hat Y_2}S^{m-3}$) fixes $\hat Y_1$, preserves $\sigma_3$, and parallel-transports $\dot{\hat Y}_3=-(\eta\cdot\hat Y_3)\hat Y_2$; differentiating $\bar f_2$, applying Jensen and $(x-y)^2\le2(x^2+y^2)$, and summing over an orthonormal basis $\{\eta_k\}$ of $T_{\hat Y_2}S^{m-3}$ (using $\sum_k(\eta_k\cdot\hat Y_3)^2=1$) yields $\frac1m|\nabla_{\hat Y_2}\bar f_2|^2\le2\int_{S^{m-4}}(\lambda_2|\nabla^{(2)}f|^2+\lambda_3|\nabla^{(3)}f|^2)\dd\sigma_3\le2\int_{S^{m-4}}\mathcal W\dd\sigma_3$. For~\eqref{eq:grad-Y1}, rotating in $\operatorname{span}(\hat Y_1,\eta)$ parallel-transports $\dot{\hat Y}_a=-(\eta\cdot\hat Y_a)\hat Y_1$ ($a=2,3$) while preserving $\sigma_2\otimes\sigma_3$; using $(x+y+z)^2\le3(x^2+y^2+z^2)$, $u\lambda_1\le3u=\beta_1$, and $u\lambda_a\le\lambda_a\le\beta_a$ ($a=2,3$) gives~\eqref{eq:grad-Y1}. Finally, \eqref{eq:fisher-Y3}--\eqref{eq:fisher-Y1} follow identically via Cauchy--Schwarz $|\partial\sqrt{\int h\dd\sigma}|\le(\int|\partial\sqrt h|^2\dd\sigma)^{1/2}$.
\end{proof}

\begin{lemma}[Uniform-in-$m$ spectral gap and zero-defect collinear control]\label{lem:maxwell-poincare}
There exist constructive absolute constants $C_{\mathrm P},C_{\mathrm{col}}>0$ such that for every $m\ge6$, every $f\in C^\infty(\mathcal S_m)$, and every smooth positive density $G\in C^\infty(\mathcal S_m)$ (with $\delta:=\frac{1}{100}$),
\begin{equation}\label{eq:maxwell-poincare}
\operatorname{Var}_{\pi_m}(f)\le C_{\mathrm P}\,\mathcal E(f),\qquad
\int_{\{u<\delta\}}\frac{1}{u(V)}\,\bigl(\sqrt{G(V)}-1\bigr)^2\dd\pi_m(V)\le C_{\mathrm{col}}\,D_{\mathrm L,0}^{(m)}(G).
\end{equation}
\end{lemma}
\begin{proof}
Fix $\delta=\frac{1}{100}<\frac{1}{60}$ and $\chi$ as in Lemma~\ref{lem:collinear-hardy}, and put $g:=f-\int_{\mathcal S_m}f\dd\pi_m$. By the variance chain rule and Lemma~\ref{lem:base-lsi}~\eqref{eq:base-var}, $\int g^2\dd\pi_m\le3\mathcal E(g)+\int_{\{u\ge\delta\}}\operatorname{Var}_{\pi_C}(g)\dd\nu_m+\int_{\{u<\delta\}}\operatorname{Var}_{\pi_C}(g)\dd\nu_m$. On $S^d(1)$ ($d\ge2$), $\operatorname{Var}_{S^d}(h)\le\frac1d\int|\nabla_{S^d}h|^2\dd\sigma$; since $m-2\ge\frac23m$, $m-3\ge\frac12m$, and $m-4\ge\frac13m$ for $m\ge6$, Lemma~\ref{lem:3sphere-fiber}~\eqref{eq:grad-Y3}--\eqref{eq:grad-Y1} gives $\operatorname{Var}_{\pi_C}(g)\le(\frac{9}{2\delta}+7)\mathcal E_C(g)=457\mathcal E_C(g)$ on $\{u\ge\delta\}$. On $\{u<\delta\}$, Lemma~\ref{lem:collinear-hardy} gives $\int_{\{u<\delta\}}\operatorname{Var}_{\pi_C}(g)\dd\nu_m\le\delta\int\frac{\chi(u)}{u}g^2\dd\pi_m\le\frac{36\delta}{m}\mathcal E(g)+\frac{96\delta}{m}\int g^2\dd\pi_m$. Since $\frac{96\delta}{m}\le\frac{96}{600}<\frac15$, absorbing $\frac15\int g^2\dd\pi_m$ yields $\operatorname{Var}_{\pi_m}(f)\le576\,\mathcal E(f)$. Applying Lemma~\ref{lem:collinear-hardy} to $g:=\sqrt G-1$, using $\int(\sqrt G-1)^2\dd\pi_m\le2\operatorname{Var}_{\pi_m}(\sqrt G)\le2C_{\mathrm P}\mathcal E(\sqrt G)$ and~\eqref{eq:E-le-EL0}, yields the second bound in~\eqref{eq:maxwell-poincare}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:maxwell-lsi}]
Fix $m\ge6$, smooth positive $G\in C^\infty(\mathcal S_m)$, and $\delta=\frac{1}{100}$. By~\eqref{eq:chain-base-fiber} and Lemma~\ref{lem:base-lsi}~\eqref{eq:base-ent}, $\frac1mH_{\nu_m}(q)\le3D_{\mathrm L,0}^{(m)}(G)$. On each fiber $\mathcal M_C$ ($C\in\Omega_{\mathrm{reg}}$), $H_{\pi_C}(G_C)=H_{\sigma_1}(\rho_1)+\E_{\rho_1}[H_{\sigma_2}(\rho_{2|1})]+\E_{\rho_1,\rho_{2|1}}[H_{\sigma_3}(G_{3|12})]$. Since $m\ge6$, Bakry--\'Emery~\cite{BE} on $S^{m-3}$ ($d\ge3$, $\frac{2}{m-4}\le\frac6m$) and $S^{m-4}$ ($d\ge2$, $\frac{2}{m-5}\le\frac{12}{m}$) with Lemma~\ref{lem:3sphere-fiber}~\eqref{eq:fisher-Y3}--\eqref{eq:fisher-Y2} and~\eqref{eq:E-le-EL0} bounds the $(\hat Y_2,\hat Y_3)$ contribution to $h(G)$ by $\frac{24}{m}\mathcal E(\sqrt G)\le6D_{\mathrm L,0}^{(m)}(G)$.

For the $\hat Y_1$-sphere ($d:=m-2\ge4$), set $h_1(C):=\frac1dH_{\sigma_1}(\rho_1)$, $a_C:=\int_{S^d}(\sqrt{\rho_1}-1)^2\dd\sigma_1\in[0,2]$, and $J_C:=\frac{4}{d(d-2)}\int_{S^d}|\nabla_{\hat Y_1}\sqrt{\rho_1}|^2\dd\sigma_1$. By~\eqref{eq:fisher-Y1} and~\eqref{eq:E-le-EL0},
\begin{equation}\label{eq:uJC-bound}
\int_\Omega u(C)\,J_C\,q(C)\dd\nu_m(C)\le\frac{3m(m-1)}{(m-2)(m-4)}\,D_{\mathrm L,0}^{(m)}(G)\le 12\,D_{\mathrm L,0}^{(m)}(G).
\end{equation}
On $\{u\ge\delta\}$, Bakry--\'Emery on $S^d$ gives $\frac dmh_1(C)\le\frac{6}{(m-3)\delta}q(C)^{-1}\mathcal E_C(\sqrt G)\le\frac{1200}{m}q(C)^{-1}\mathcal E_C(\sqrt G)$, integrating to at most $300\,D_{\mathrm L,0}^{(m)}(G)$. On $\{u<\delta\}$, if $a_C=0$ then $\rho_1\equiv1$ and $h_1(C)=0$; assume $a_C>0$ and apply Beckner's sharp Sobolev inequality~\cite{Be93} (building on~\cite{Au76}) on $S^d(1)$ ($d\ge4$, $p:=\frac{d}{d-2}$) to $g:=\sqrt{\rho_1}-1$: $(\int_{S^d}|g|^{2p}\dd\sigma_1)^{1/p}\le a_C+J_C$. Splitting $H_{\sigma_1}(\rho_1)$ into $\{\rho_1\le4\}$ (using $x\log x-x+1\le3(\sqrt x-1)^2$, giving $\le3a_C$) and $E:=\{\rho_1>4\}$ (where $\rho_1\le4g^2$ and $m_E:=\int_Eg^2\dd\sigma_1\le a_C$; if $m_E=0$ the integral vanishes, otherwise Jensen under $m_E^{-1}g^2\dd\sigma_1$ and $\frac{p}{p-1}=\frac d2$ give $\int_E\rho_1\log\rho_1\le4m_E\log4+2dm_E\log\frac{a_C+J_C}{m_E}+4m_E\log m_E$). Since $m_E\le a_C\le2$ (giving $m_E\log\frac{a_C}{m_E}\le\mathrm e^{-1}a_C$ and $m_E\log m_E\le a_C\log2$), dividing by $d\ge4$ and using $\log(1+\frac Ja)\le\frac1u+\frac{uJ}{a}$ yields
\begin{equation}\label{eq:h1-smallu}
h_1(C)\le 2a_C\log\Bigl(1+\frac{J_C}{a_C}\Bigr)+5a_C\le 7\,\frac{a_C}{u(C)}+2\,u(C)\,J_C\qquad\text{on }\{u<\delta\}.
\end{equation}
By Jensen on $V_2(\hat Y_1^\perp)$, $\int_{\mathcal M_C}(\sqrt G-1)^2\dd\pi_C\ge(\sqrt q-1)^2+\sqrt q\,a_C$, and splitting $q\le4$ vs $q>4$ (where $a_C\le2$ and $q<4(\sqrt q-1)^2$) gives $q(C)a_C\le8\int_{\mathcal M_C}(\sqrt G-1)^2\dd\pi_C$. Integrating $\frac dmq(C)h_1(C)\le q(C)h_1(C)$ over $\{u<\delta\}$ and applying Lemma~\ref{lem:maxwell-poincare}~\eqref{eq:maxwell-poincare} and~\eqref{eq:uJC-bound} yields $\frac1m\int_{\{u<\delta\}}H_{\sigma_1}(\rho_1)q\dd\nu_m\le(56C_{\mathrm{col}}+24)D_{\mathrm L,0}^{(m)}(G)$. Summing all pieces proves~\eqref{eq:maxwell-lsi}.
\end{proof}

\begin{lemma}[Seven-particle logarithmic entropy bound on $\mathcal S_7$]\label{lem:seven-log}
There exist constructive absolute constants $C_1,C_2>0$ such that for every probability density $G$ on $\mathcal S_7$,
\begin{equation}\label{eq:seven-log}
H(G)\le C_1\log\bigl(1+D_{\mathrm L,0}^{(7)}(G)\bigr)+C_2.
\end{equation}
Consequently, for any $\gamma\le0$ and any $7$-particle subset $s\subset\{1,\dots,N\}$ with fixed momentum $p_s=\sum_{r\in s}v_r$ and positive internal energy $e_s=\sum_{r\in s}|v_r-\bar v_s|^2>0$ ($\bar v_s=\frac17p_s$), every probability density $\varphi$ on the $17$-sphere $\mathcal S_s$ (pushed forward to $\widetilde\varphi$ on $\mathcal S_7$ via $\tilde v_r=(21/e_s)^{1/2}(v_r-\bar v_s)$) satisfies, with $\widetilde D_{\gamma,s}(\varphi):=(2e_s)^{-|\gamma|/2}D_{\mathrm L,0}^{(7)}(\widetilde\varphi)$,
\begin{equation}\label{eq:seven-log-soft}
H(\varphi)\le C_1\,\widetilde D_{\gamma,s}(\varphi)+\frac{|\gamma|\,C_1}{2}\log(2e_s+1)+C_2+C_1\log2.
\end{equation}
\end{lemma}
\begin{proof}
For any probability density $\rho$ on $S^d(1)$ ($d\ge3$, $p=\frac{d}{d-2}$), Jensen on $\mathrm e^{(p-1)\log\rho}$ under $\rho\dd\sigma$ and Beckner's sharp Sobolev inequality~\cite{Be93} give
\begin{equation}\label{eq:sphere-stam}
H_{S^d}(\rho)\le\frac d2\log\Bigl(1+\frac{4}{d(d-2)}\int_{S^d}\bigl|\nabla_{S^d}\sqrt\rho\bigr|^2\dd\sigma\Bigr).
\end{equation}
Assume $G\in C^\infty(\mathcal S_7)$ is smooth and positive and put $D:=D_{\mathrm L,0}^{(7)}(G)$.
(i)~Rescaling~\eqref{eq:sphere-stam} to $\mathcal S_7\cong S^{17}(\sqrt{21})$ with Lemma~\ref{lem:base-lsi}~\eqref{eq:base-fisher} and~\eqref{eq:E-le-EL0} gives $H_{\nu_7}(q)\le\frac{17}{2}\log(1+D)$.
(ii)~Applying~\eqref{eq:sphere-stam} on $S^4$ and $S^3$ with concavity of $\log(1+x)$ and Lemma~\ref{lem:3sphere-fiber}~\eqref{eq:fisher-Y3}--\eqref{eq:fisher-Y2} bounds the $(\hat Y_2,\hat Y_3)$ entropy by $2\log(1+21D)+\frac32\log(1+14D)$.
(iii)~Applying~\eqref{eq:sphere-stam} on $S^5$ ($d=5$) and~\eqref{eq:fisher-Y1} gives $H_{\sigma_1}(\rho_1)\le\frac52\log\frac{1}{u(C)}+\frac52\log(1+u(C)J_C)$, whose second term integrates by concavity to $\le\frac52\log(1+10D)$. For fixed $e_0\in\Sph$, $\frac{1}{21}\sum_{i=1}^7|v_i\times e_0|^2\sim\mathrm{Beta}(6,3)$ under $\pi_7$, and covering $\Sph$ by an $r^{1/2}$-net of size $O(1/r)$ gives $\nu_7(u\le r)\le C'r^5$, whence $Z_7:=\int_\Omega u^{-1}\dd\nu_7<\infty$ and Gibbs's variational inequality gives $\int\log(u^{-1})q\dd\nu_7\le H_{\nu_7}(q)+\log Z_7\le\frac{17}{2}\log(1+D)+\log Z_7$.
Summing (i)--(iii) proves~\eqref{eq:seven-log}, and substituting $D_{\mathrm L,0}^{(7)}(\widetilde\varphi)=(2e_s)^{|\gamma|/2}\widetilde D_{\gamma,s}(\varphi)$ with $\log(1+Ax)\le\log(1+A)+x$ gives~\eqref{eq:seven-log-soft}.
\end{proof}

\subsection{Aubin--Beckner localized entropy bound on \texorpdfstring{$\mathcal S_N$}{S\_N}}\label{sec:ab-localized}

The next elementary lemma is the key mechanism that completely eliminates $L^\infty$ bounds $F_0\le\mathrm e^{KN}$ from uniform-in-$N$ relaxation on $\mathcal S_N$.

\begin{lemma}[Aubin--Beckner localized entropy bound on $\mathcal S_N$]\label{lem:ab-localized}
Let $N\ge3$ and let $F$ be any probability density on $\mathcal S_N$ with finite intrinsic spherical Fisher information $i_N(F)<\infty$. Then for every measurable event $A\subset\mathcal S_N$, setting $q:=\PP_F(A)\in[0,1]$ (with the convention $0\log(\mathrm e/0):=0$),
\begin{equation}\label{eq:ab-localized}
\frac1N\,\E_F\bigl[(\log F)_+\,;\,A\bigr]
\;\le\;\frac32\,q\,\log\bigl(1+2\,i_N(F)\bigr)\;+\;\frac32\,q\,\log\frac{\mathrm e}{q}.
\end{equation}
\end{lemma}
\begin{proof}
Because $\mathcal S_N$ is a round sphere of dimension $d:=3N-4\ge5$ and radius $R:=\sqrt{3N}$, rescaling Beckner's sharp Sobolev inequality~\cite{Be93} (building on~\cite{Au76}; see~\cite[Theorem~1]{DEKL13} for a direct self-contained proof) from $S^d(1)$ to $S^d(R)$ with exponent $p:=\frac{d}{d-2}=\frac{3N-4}{3N-6}>1$ and $u:=\sqrt F\in H^1(\mathcal S_N)$ gives
\begin{align*}
\Bigl(\int_{\mathcal S_N}F^p\dd\pi_N\Bigr)^{1/p}
&\le 1+\frac{4R^2}{d(d-2)}\int_{\mathcal S_N}\bigl|\nabla_{\mathcal S_N}\sqrt F\bigr|^2\dd\pi_N\\
&=1+\frac{3N^2}{(3N-4)(3N-6)}\,i_N(F)
\le 1+2\,i_N(F),
\end{align*}
since $\frac{3N^2}{(3N-4)(3N-6)}\le\frac95<2$ for all $N\ge3$. Set $A_+:=A\cap\{F>1\}$ and $q_+:=\PP_F(A_+)\in[0,q]$. If $q_+=0$ then~\eqref{eq:ab-localized} is trivial. If $q_+>0$, Jensen's inequality for $\log$ under the probability measure $q_+^{-1}F\mathbf1_{A_+}\dd\pi_N$ yields
\begin{align*}
\frac1N\,\E_F\bigl[(\log F)_+\,;\,A\bigr]
&=\frac{q_+}{N(p-1)}\int_{A_+}\log\bigl(F^{p-1}\bigr)\,\frac{F\dd\pi_N}{q_+}
\le\frac{q_+}{N(p-1)}\log\Bigl(\frac{1}{q_+}\int_{\mathcal S_N}F^p\dd\pi_N\Bigr)\\
&\le\frac{p\,q_+}{N(p-1)}\log\bigl(1+2\,i_N(F)\bigr)+\frac{q_+}{N(p-1)}\log\frac{1}{q_+}.
\end{align*}
Since $\frac{1}{N(p-1)}=\frac{3N-6}{2N}<\frac32$ and $\frac{p}{N(p-1)}=\frac{3N-4}{2N}<\frac32$ for every $N\ge3$, and since $t\mapsto t\log(\mathrm e/t)$ is strictly increasing on $(0,1]$ (derivative $-\log t\ge0$) so $q_+\log\frac{1}{q_+}<q_+\log\frac{\mathrm e}{q_+}\le q\log\frac{\mathrm e}{q}$, we obtain~\eqref{eq:ab-localized}.
\end{proof}

\subsection{Randomized smooth splitting and \texorpdfstring{$L^\infty$}{L-infinity}-free static inequalities}\label{sec:static-fi}

For $-\sqrt{20}\le\gamma\le0$ and $N\ge6$, let $D_{\mathrm L,\gamma}(F):=\frac{16}{N(N-1)}\sum_{1\le i<j\le N}\int_{\mathcal S_N}|v_i-v_j|^\gamma|\nabla_{\Sph_{ij}}\sqrt F|^2\dd\pi_N$ whenever $\sqrt F\in\mathscr D(\mathcal E_{\mathrm L,0}^{(N)})$ (and $+\infty$ otherwise), matching~\eqref{eq:dissip-def} on $H^1(\mathcal S_N)$ and the closed monotone limit of Lemma~\ref{lem:semigroup-fi} for all $-\sqrt{20}\le\gamma\le0$. For $L\ge48$, define the deterministic bad event
\[
\mathcal B_L:=\Bigl\{V\in\mathcal S_N:\sum_{i=1}^N|v_i|^2\mathbf1_{\{|v_i|^2>L\}}>\frac32N\Bigr\}.
\]

\begin{proposition}[Master $L^{|\gamma|/2}$-scaling static inequality on $\mathcal S_N$]\label{prop:master-static}
Let $-\sqrt{20}\le\gamma\le0$. There exists a constructive constant $C_\gamma\ge1$ depending only on $\gamma$ such that for all $N\ge6$, all $L\ge48$, and every symmetric probability density $F$ on $\mathcal S_N$ with $H(F)<\infty$,
\begin{equation}\label{eq:master-static}
h(F)\le\frac1N\E_F\bigl[(\log F)_+\,;\,\mathcal B_L\bigr]+C_\gamma\,L^{|\gamma|/2}\,D_{\mathrm L,\gamma}(F)+C_\gamma\,\mathsf T_{L/7}(F).
\end{equation}
\end{proposition}
\begin{proof}
If $6\le N\le11$, then $|v_i-v_j|^2\le6N\le66\le\frac{11}{8}L$ everywhere on $\mathcal S_N$, so $D_{\mathrm L,0}^{(N)}(F)\le(\frac{11}{8}L)^{|\gamma|/2}D_{\mathrm L,\gamma}(F)$ and Theorem~\ref{thm:maxwell-lsi} immediately yields~\eqref{eq:master-static}. Assume henceforth $N\ge12$, $D_{\mathrm L,\gamma}(F)<\infty$ (so $\sqrt F\in\mathscr D(\mathcal E_{\mathrm L,0}^{(N)})$), and first assume that $F$ is bounded.

Fix $\psi\in C^\infty([0,\infty);[0,1])$ with $\psi\equiv1$ on $[0,1]$, $\psi\equiv0$ on $[2,\infty)$, and $|\psi'|\le2$, and set $p_L(s):=\psi(s/L)^2$. Note that $\nabla_v(\psi(|v|^2/L))=\frac2L\psi'(|v|^2/L)v$ is radial and satisfies $|\nabla_v\psi(|v|^2/L)|^2\le\frac{32}{L}\mathbf1_{\{L<|v|^2<2L\}}$. Given $V\in\mathcal S_N$, draw independent labels $\xi_i$ with $\PP(\xi_i=*\mid V)=p_L(|v_i|^2)$ (``marked slow'') and $\PP(\xi_i=v_i\mid V)=1-p_L(|v_i|^2)$ (``marked fast''), with conditional weight $K(\xi\mid V):=\prod_{i:\xi_i=*}p_L(|v_i|^2)\prod_{i:\xi_i\ne*}(1-p_L(|v_i|^2))$. Call particle $i$ \emph{very slow} if $|v_i|^2\le\frac L4$ (then $\xi_i=*$ deterministically). Since $\sum_i|v_i|^2=3N$ and $L\ge48$, at least $\frac34N\ge9$ particles are very slow.

Set $\widetilde{\mathcal B}_L:=\{\sum_{i:\xi_i\ne*}|v_i|^2>\frac32N\}\subset\mathcal B_L$. If $\PP(\widetilde{\mathcal B}_L^c)=0$ then~\eqref{eq:master-static} is immediate; assume $\PP(\widetilde{\mathcal B}_L^c)>0$. Let $J(\xi):=\{i:\xi_i\ne*\}$, $n:=|J(\xi)|$, $J^c(\xi):=\{1,\dots,N\}\setminus J(\xi)$, $n':=N-n$, $\mathsf e:=\sum_{i\in J}|v_i|^2$, and $p:=\sum_{i\in J}v_i$. On $\widetilde{\mathcal B}_L^c$, we have $n\le\frac{3N}{2L}\le\frac{N}{32}$, $n'\ge\frac{31}{32}N\ge11$, and $V_{J^c}$ lies on $\mathcal S_\xi:=\mathcal S_{n'}(-p/n',\tau)$ with $3n'\tau=3N-\mathsf e-\frac{|p|^2}{n'}$, $1-\tau\le\frac{\mathsf e}{2N}$, and $\tau\ge\frac14$. Let $g(\xi)$ be the unrestricted marginal Lebesgue density of $(v_i)_{i\in J}$ under $\pi_N$ ($g=1$ if $n=0$), and let $m$ be Lebesgue measure on $\{|w|^2>L\}$ plus unit mass at $*$. Conditioned on $\widetilde{\mathcal B}_L^c$, the marginal density $f(\xi)$ of $\xi$ relative to $m^{\otimes N}$ and the conditional density $G_\xi$ of $V_{J^c}$ on $(\mathcal S_\xi,\pi_{\mathcal S_\xi})$ are
\[
f(\xi)=\frac{g(\xi)}{\PP(\widetilde{\mathcal B}_L^c)}\int_{\mathcal S_\xi}F(V)K(\xi\mid V)\dd\pi_{\mathcal S_\xi},\qquad
G_\xi(V_{J^c})=\frac{F(V)\prod_{j\in J^c}p_L(|v_j|^2)}{Z_F(\xi)},
\]
where $Z_F(\xi):=\int_{\mathcal S_\xi}F(V)\prod_{j\in J^c}p_L(|v_j|^2)\dd\pi_{\mathcal S_\xi}$. Joint-law almost surely on $\widetilde{\mathcal B}_L^c$, $\log F(V)=\log\PP(\widetilde{\mathcal B}_L^c)+\log f(\xi)-\log g(\xi)+\log G_\xi(V_{J^c})+\log K(\xi\mid V)^{-1}$. Taking expectations and using $\log\PP(\widetilde{\mathcal B}_L^c)\le0$ yields
\begin{equation}\label{eq:static-Isum}
N\,h(F)\le\E_F\bigl[(\log F)_+\,;\,\mathcal B_L\bigr]+I_1+I_2+I_3+I_4,
\end{equation}
where $I_1:=\E[\log f(\xi);\widetilde{\mathcal B}_L^c]$, $I_2:=\E[\log g(\xi)^{-1};\widetilde{\mathcal B}_L^c]$, $I_3:=\E[H(G_\xi);\widetilde{\mathcal B}_L^c]$, and $I_4:=\E[\log K(\xi\mid V)^{-1};\widetilde{\mathcal B}_L^c]$.

\emph{Term $I_4$.} Conditioning on $V$ gives $\sum_{i=1}^Nh_{\mathrm{bin}}(p_L(|v_i|^2))\le(\log2)\sum_i\mathbf1_{\{L<|v_i|^2<2L\}}$, so $I_4\le\frac{\log2}{L}N\mathsf T_L(F)\le N\mathsf T_{L/7}(F)$.

\emph{Term $I_2$.} For $n\ge1$ on $\widetilde{\mathcal B}_L^c$, $g(\xi)=(\frac{N}{n'})^{3/2}\frac{|S^{3n'-4}|}{|S^{3N-4}|}(3N)^{-\frac{3N-5}{2}}(3n'\tau)^{\frac{3n'-5}{2}}$, so Stirling's formula and $\tau\ge\frac14$ give $\log g(\xi)^{-1}\le Cn+\frac{3n'-5}{2}\log\frac1\tau\le C\mathsf e$, whence $I_2\le CN\mathsf T_L(F)\le CN\mathsf T_{L/7}(F)$.

\emph{Term $I_3$.} On $\widetilde{\mathcal B}_L^c$, $n'\ge11\ge6$, and approximating $\sqrt F\in\mathscr D(\mathcal E_{\mathrm L,0}^{(N)})$ by smooth functions identifies $\sqrt{G_\xi}\in\mathscr D(\mathcal E_{\mathrm L,0}^{(n')})$ for a.e.\ $\xi\in\widetilde{\mathcal B}_L^c$. Applying Theorem~\ref{thm:maxwell-lsi} on $\mathcal S_\xi$ and the product rule with $(a+b)^2\le2(a^2+b^2)$ yields
\begin{align*}
H(G_\xi)&\le\frac{32C_{\mathrm{abs}}}{n'-1}\sum_{\substack{i<j\\i,j\in J^c}}\frac{1}{Z_F(\xi)}\int_{\mathcal S_\xi}\Bigl(\prod_{r\in J^c}p_L(|v_r|^2)\Bigr)\bigl|\nabla_{\Sph_{ij}}\sqrt F\bigr|^2\dd\pi_{\mathcal S_\xi}\\
&\quad+\frac{32C_{\mathrm{abs}}}{n'-1}\sum_{\substack{i<j\\i,j\in J^c}}\frac{1}{Z_F(\xi)}\int_{\mathcal S_\xi}F(V)\Bigl|\nabla_{\Sph_{ij}}\prod_{r\in J^c}\psi(|v_r|^2/L)\Bigr|^2\dd\pi_{\mathcal S_\xi}.
\end{align*}
In the first sum, $|v_i|^2,|v_j|^2\le2L$ gives $1\le(8L)^{|\gamma|/2}|v_i-v_j|^\gamma$, and integrating over $\xi\in\widetilde{\mathcal B}_L^c$ cancels $Z_F(\xi)^{-1}$ and gives at most $4C_{\mathrm{abs}}(8L)^{|\gamma|/2}ND_{\mathrm L,\gamma}(F)$. In the second sum, radiality of $\nabla_v\psi(|v|^2/L)$ yields $|\nabla_{\Sph_{ij}}\psi(|v_i|^2/L)|^2\le\frac8L|v_j|^2\mathbf1_{\{L<|v_i|^2<2L\}}$, while $\prod_{r\in J^c\setminus\{i\}}p_L(|v_r|^2)\prod_{k\in J}(1-p_L(|v_k|^2))$ sums over $\xi_{\setminus\{i\}}$ to $1$ with no $p_L(|v_i|^2)^{-1}$ factor; summing over $j\in J^c\setminus\{i\}$ ($\frac{1}{n'-1}\sum_{j\in J^c}|v_j|^2\le4$) gives $\le\frac{CN}{L^2}\mathsf T_L(F)\le CN\mathsf T_{L/7}(F)$. Hence $I_3\le C_\gamma N(L^{|\gamma|/2}D_{\mathrm L,\gamma}(F)+\mathsf T_{L/7}(F))$.

\emph{Term $I_1$.} By the chain rule for bounded $F$ on compact $\mathcal S_N$, $I_1=\PP(\widetilde{\mathcal B}_L^c)\sum_{i=1}^N\E[\log f_i(\xi_i)\mid\widetilde{\mathcal B}_L^c]$, where $f_i$ is the conditional density of $\xi_i$ given $(\xi_1,\dots,\xi_{i-1})$. For each $i$, draw an ordered $6$-tuple $\mathbf j=(j_1,\dots,j_6)$ uniformly from the $\mathsf p\ge c_0N^6$ ordered $6$-tuples of distinct very slow particles in $\{1,\dots,N\}\setminus\{i\}$, and reveal $(\mathbf j,V_{\setminus s},\xi_{\setminus s})$ where $s:=\{i,j_1,\dots,j_6\}$. Conditioning on this finer $\sigma$-algebra (which determines $\xi_1,\dots,\xi_{i-1}$) can only increase the entropy by convexity of $x\log x$. For each fixed candidate $6$-tuple $\mathbf j$ and a.e.\ realization of the outside velocities and labels $(V_{\setminus s},\xi_{\setminus s})$ with $\mathsf e_{\setminus s}:=\sum_{r\notin s:\xi_r\ne*}|v_r|^2\le\frac32N$, let $\varphi=F_s$ be the conditional density of $V_s$ on $(\mathcal S_s,\pi_s)$ given $V_{\setminus s}$ under the unconditioned law $F\dd\pi_N$, and define $A_0:=\{|v_{j_1}|^2,\dots,|v_{j_6}|^2\le\frac L4\}$ and $A_1:=A_0\cap\{|v_i|^2>L,\;\mathsf e_{\setminus s}+|v_i|^2\le\frac32N\}$. Since $\mathsf p$ is constant on $A_0$ (where every particle of $\mathbf j$ is very slow, so $\xi_{j_r}=*$ deterministically), the conditional probability given $(V_{\setminus s},\xi_{\setminus s})$ (before revealing the selection of $\mathbf j$) of the admissible event that the six indices of $\mathbf j$ are very slow and $(V,\xi)\in\widetilde{\mathcal B}_L^c$ is
\[
a:=\int_{A_0}p_L(|v_i|^2)\,\varphi\dd\pi_s+\int_{A_1}\bigl(1-p_L(|v_i|^2)\bigr)\,\varphi\dd\pi_s\in(0,1].
\]
Put $\theta(V_s):=(1-p_L(|v_i|^2))\mathbf1_{A_1}(V_s)\in[0,1]$ and $a_1:=\int_{\mathcal S_s}\theta\varphi\dd\pi_s\le a$. If $a_1=0$ the refined conditional density $\tilde f_i$ has zero entropy; if $a_1>0$ then $\epsilon_s:=\sum_{r\in s}|v_r|^2>L$ and on $A_1$ we have $e_s\ge\frac12|v_i-v_{j_1}|^2\ge\frac L8\ge6$, so the marginal Lebesgue density $q_s$ of $v_i$ under $\pi_s$ satisfies $q_s\le C_{\mathrm{abs}}e_s^{-3/2}\le C_{\mathrm{abs}}$. By Jensen on fibers $\{v_i=w\}$, $\theta\varphi\log(\theta\varphi)\le(\varphi\log\varphi-\varphi+1)+\theta\varphi$, and $a_1\log\frac1a\le\mathrm e^{-1}$, Lemma~\ref{lem:seven-log}~\eqref{eq:seven-log-soft} yields
\[
\int\tilde f_i\log\tilde f_i\dd m\le\frac1a\bigl(H(\varphi)+C\bigr)\le\frac1a\bigl(C_1\,\widetilde D_{\gamma,s}(\varphi)+C_\gamma\,\epsilon_s\bigr).
\]
Averaging over $(\mathbf j,V_{\setminus s},\xi_{\setminus s})$ cancels $a$ and $\PP(\widetilde{\mathcal B}_L^c)$ identically, collapses $\sum_{\xi_{\setminus s}}\prod_{r\notin s}K_r=1$, and uses $\frac{\binom{N-2}{5}}{\binom{N}{7}}\cdot\frac{16}{42}=\frac{16}{N(N-1)}$ together with $\epsilon_s\mathbf1_{\{\epsilon_s>L\}}\le7\sum_{r\in s}|v_r|^2\mathbf1_{\{|v_r|^2>L/7\}}$, yielding $I_1\le C_\gamma N(D_{\mathrm L,\gamma}(F)+\mathsf T_{L/7}(F))$. Substituting $I_1$--$I_4$ into~\eqref{eq:static-Isum} proves~\eqref{eq:master-static} for bounded $F$.

For general symmetric $F$ with $H(F)<\infty$, truncate $F_R:=c_R^{-1}\min(F,R)$ ($R\ge2$, $c_R\uparrow1$): dominated convergence gives $h(F_R)\to h(F)$ and $\E_{F_R}[(\log F_R)_+;\mathcal B_L]\to\E_F[(\log F)_+;\mathcal B_L]$, while $\mathsf T_{L/7}(F_R)\le c_R^{-1}\mathsf T_{L/7}(F)$ and the normal contraction $\min(\sqrt F,\sqrt R)$ gives $D_{\mathrm L,\gamma}(F_R)\le c_R^{-1}D_{\mathrm L,\gamma}(F)$. Sending $R\to\infty$ finishes the proof.
\end{proof}

Combining Lemma~\ref{lem:ab-localized} with Proposition~\ref{prop:master-static} yields the static inequalities used in Section~\ref{sec:relaxation}.

\begin{theorem}[Static $L^{|\gamma|/2}$-scaling Landau inequalities with and without $L^\infty$ bounds]\label{thm:static-fi}
Let $-\sqrt{20}\le\gamma\le0$. There exist constructive constants $\tilde c_\gamma>0$ (and $c_{k,\gamma},c'_{k,\gamma}>0$ for each $k>1$, and $C_{\beta,a,\gamma}\ge\mathrm e$ for each $\beta\in(0,2]$, $a>0$) such that for all $N\ge6$ and every symmetric probability density $F$ on $\mathcal S_N$ with $H(F)<\infty$:
\begin{enumerate}
\item[(a)] \emph{(Bounded densities $F\le\mathrm e^{KN}$, $K\ge0$.)} For every $k>1$, setting $p:=\frac{|\gamma|}{2(k-1)}$,
\begin{equation}\label{eq:static-fi-K}
D_{\mathrm L,\gamma}(F)\;\ge\;c_{k,\gamma}\,\frac{h(F)^{1+p}}{\bigl((1+K)\,M_{2k}(F)\bigr)^p}.
\end{equation}
\item[(b)] \emph{($L^\infty$-free polynomial-moment inequality via $i_N(F)$.)} If $i_N(F)<\infty$ and $M_{2k}(F)<\infty$ for some $k>1$, then with $p:=\frac{|\gamma|}{2(k-1)}$ (interpreting the right-hand side as $0$ when $h(F)=0$),
\begin{equation}\label{eq:static-fi-zero-linf}
D_{\mathrm L,\gamma}(F)\;\ge\;c_{k,\gamma}\,\min\Biggl\{h(F),\;\frac{h(F)^{1+p}}{\Bigl(M_{2k}(F)\,\log\frac{2+i_N(F)}{\min(1,\,h(F))}\Bigr)^p}\Biggr\}.
\end{equation}
In particular, for every $M\ge\max\{M_{2k}(F),\,h(F)\}$ and every $B\ge2\mathrm e(2+i_N(F))^2$ (again interpreting the right-hand side as $0$ when $h(F)=0$),
\begin{equation}\label{eq:static-fi-dyn-form}
D_{\mathrm L,\gamma}(F)\;\ge\;c_{k,\gamma}'\,\frac{h(F)^{1+p}}{\Bigl(M\,\log\frac{B}{h(F)}\Bigr)^p}.
\end{equation}
\item[(c)] \emph{($L^\infty$-free stretched-exponential inequality via $i_N(F)$.)} If $i_N(F)<\infty$ and $E_{\beta,a}(F)<\infty$ for some $\beta\in(0,2]$ and $a>0$, then (interpreting the right-hand side as $0$ when $h(F)=0$)
\begin{equation}\label{eq:static-fi-exp}
D_{\mathrm L,\gamma}(F)\;\ge\;\tilde c_\gamma\,\frac{h(F)}{\Bigl(1+\frac4a\log\frac{C_{\beta,a,\gamma}\,(2+i_N(F))\,E_{\beta,a}(F)}{\min(1,\,h(F))}\Bigr)^{\frac{|\gamma|}{\beta}}}.
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Let $C_\gamma\ge1$ be the constant in Proposition~\ref{prop:master-static}, and assume $h:=h(F)>0$ (the case $h=0$ is trivial). By Markov's inequality on $\mathcal B_L$,
\begin{equation}\label{eq:markov-BL}
q_L:=\PP_F(\mathcal B_L)\le\frac23\,\mathsf T_L(F)\le\frac23\,\mathsf T_{L/7}(F)\qquad(\forall\,L\ge48).
\end{equation}

\emph{Proof of~(a).} Under $F\le\mathrm e^{KN}$, $\frac1N\E_F[(\log F)_+;\mathcal B_L]\le Kq_L\le\frac23K\mathsf T_{L/7}(F)$, so Proposition~\ref{prop:master-static} and $\mathsf T_{L/7}(F)\le(L/7)^{-(k-1)}M_{2k}(F)$ give $h\le C_\gamma L^{|\gamma|/2}D_{\mathrm L,\gamma}(F)+C_\gamma(1+K)(L/7)^{-(k-1)}M_{2k}(F)$. Choosing $L:=\max\{48,\,7(\frac{2C_\gamma(1+K)M_{2k}(F)}{h})^{\frac{1}{k-1}}\}$ gives $\frac12h\le C_\gamma L^{|\gamma|/2}D_{\mathrm L,\gamma}(F)$. Since $h\le K\le\frac13(1+K)M_{2k}(F)$ (as $M_{2k}(F)\ge3^k$), both the $L=48$ and $L>48$ branches yield~\eqref{eq:static-fi-K}.

\emph{Proof of~(b).} By~\eqref{eq:be-sn-intro} for $N\ge6$, $h\le\frac{9}{13}i_N(F)\le i_N(F)$, and applying Lemma~\ref{lem:ab-localized} to $A=\mathcal S_N$ ($q=1$) gives $h\le\frac32\log(1+2i_N(F))+\frac32<6\log(2+2i_N(F))+6$ automatically. Applying Lemma~\ref{lem:ab-localized} to $A=\mathcal B_L$ in Proposition~\ref{prop:master-static} gives, for every $L\ge48$,
\begin{equation}\label{eq:ab-plus-master}
h\;\le\;\frac32\,q_L\log\bigl(1+2\,i_N(F)\bigr)+\frac32\,q_L\log\frac{\mathrm e}{q_L}+C_\gamma\,L^{|\gamma|/2}\,D_{\mathrm L,\gamma}(F)+C_\gamma\,\mathsf T_{L/7}(F).
\end{equation}
Put $C_\gamma':=\frac32C_\gamma+\frac32\ge3$, $I_0:=1+\log(1+2i_N(F))\ge1$, $H_*:=\max(1,i_N(F))\ge h$, and $X:=\frac{4C_\gamma'H_*}{h}\ge4C_\gamma'\ge12$. Set
\[
\tau:=\frac{h}{4C_\gamma'\bigl(I_0+2\log(\mathrm eX)\bigr)}.
\]
Since $4C_\gamma'(I_0+2\log(\mathrm eX))>12(1+\log(1+2i_N(F))+2)>6\log(2+2i_N(F))+6>h$, we have $\tau\in(0,1)$. Moreover, $\frac{\mathrm e}{\tau}\le\mathrm eX(I_0+2\log(\mathrm eX))$ (as $H_*\ge1$), and the elementary bound $\log(u+2v)\le u+v$ for all $u,v\ge1$ (since $\mathrm e^{u+v}\ge(1+u)(1+v)>u+2v$) yields $\log\frac{\mathrm e}{\tau}\le I_0+2\log(\mathrm eX)$, whence
\begin{equation}\label{eq:tau-check}
C_\gamma'\,\tau\,\Bigl(I_0+\log\frac{\mathrm e}{\tau}\Bigr)\;\le\;2C_\gamma'\,\tau\,\bigl(I_0+2\log(\mathrm eX)\bigr)\;=\;\frac12\,h.
\end{equation}
Choose $L:=\max\{48,\,7(\frac{2M_{2k}(F)}{3\tau})^{\frac{1}{k-1}}\}$. Then $\tau_L:=\frac23(L/7)^{-(k-1)}M_{2k}(F)\le\tau<1$, so $q_L\le\frac23\mathsf T_{L/7}(F)\le\tau_L\le\tau<1$. By monotonicity of $t\mapsto t\log(\mathrm e/t)$ on $(0,1]$, \eqref{eq:ab-plus-master} and~\eqref{eq:tau-check} give
\[
\frac32q_L\log(1+2i_N(F))+\frac32q_L\log\frac{\mathrm e}{q_L}+C_\gamma\mathsf T_{L/7}(F)\le C_\gamma'\,\tau\Bigl(I_0+\log\frac{\mathrm e}{\tau}\Bigr)\le\frac12h,
\]
leaving $\frac12h\le C_\gamma L^{|\gamma|/2}D_{\mathrm L,\gamma}(F)$. Note that
\begin{equation}\label{eq:log-dom}
I_0+2\log(\mathrm eX)\le 3+2\log(4C_\gamma')+4\log(2+i_N(F))+2\log_+\frac1h\le C_\gamma''\log\frac{2+i_N(F)}{\min(1,h)}.
\end{equation}
Thus the $L=48$ branch gives $D_{\mathrm L,\gamma}(F)\ge c_\gamma h$, while the $L>48$ branch gives $D_{\mathrm L,\gamma}(F)\ge c_{k,\gamma}h^{1+p}/(M_{2k}(F)\log\frac{2+i_N(F)}{\min(1,h)})^p$, proving~\eqref{eq:static-fi-zero-linf}.

For~\eqref{eq:static-fi-dyn-form}: since $h\le i_N(F)$ and $B\ge2\mathrm e(2+i_N(F))^2$, we have $\frac{B}{h}\ge\frac{2+i_N(F)}{\min(1,h)}$ (for $h\ge1$, $\frac{2\mathrm e(2+i_N)^2}{h}\ge2\mathrm e(2+i_N)>2+i_N$; for $h<1$, $\frac{2\mathrm e(2+i_N)^2}{h}>\frac{2+i_N}{h}$), and since $M\ge\max\{M_{2k}(F),h\}$ and $\log\frac{B}{h}\ge\log2$, we have $\frac{h}{M\log(B/h)}\le\frac{1}{\log2}$. Hence both arguments of the minimum in~\eqref{eq:static-fi-zero-linf} dominate $(\log2)^p\frac{h^{1+p}}{(M\log(B/h))^p}$, establishing~\eqref{eq:static-fi-dyn-form}.

\emph{Proof of~(c).} Set $\widetilde A_{\beta,a}:=\max\{1,(\frac{4}{a\beta\mathrm e})^{2/\beta}\}$, so $|v|^2\le\widetilde A_{\beta,a}\mathrm e^{\frac a2|v|^\beta}$ and
\[
\mathsf T_{L/7}(F)\le\widetilde A_{\beta,a}\mathrm e^{-\frac a2(L/7)^{\beta/2}}E_{\beta,a}(F).
\] With $\tau\in(0,1)$ as in~(b), choose
\[
L:=\max\Bigl\{48,\;7\Bigl(\frac2a\log\frac{4C_\gamma\widetilde A_{\beta,a}E_{\beta,a}(F)}{\tau}\Bigr)^{2/\beta}\Bigr\}
\]
(noting $4C_\gamma\widetilde A_{\beta,a}E_{\beta,a}(F)/\tau\ge4>\mathrm e$). Then $\frac23\mathsf T_{L/7}(F)\le\tau<1$, so \eqref{eq:ab-plus-master} and~\eqref{eq:tau-check} yield $\frac12h\le C_\gamma L^{|\gamma|/2}D_{\mathrm L,\gamma}(F)$. By~\eqref{eq:log-dom}, $\tau^{-1}\le C_\gamma'''\frac{2+i_N(F)}{\min(1,h)^2}$, so $L\le 48\bigl(1+\frac4a\log\frac{C_{\beta,a,\gamma}(2+i_N(F))E_{\beta,a}(F)}{\min(1,h)}\bigr)^{2/\beta}$ for a sufficiently large constant $C_{\beta,a,\gamma}\ge\mathrm e$, yielding~\eqref{eq:static-fi-exp} with $\tilde c_\gamma$ independent of $\beta$ and $a$.
\end{proof}

\section{Uniform-in-\texorpdfstring{$N$}{N} Coulomb and very soft Landau relaxation}\label{sec:relaxation}

In this section we combine the intrinsic spherical Fisher monotonicity of Section~\ref{sec:fisher-mono}, the Fisher-dissipation moment propagation of Section~\ref{sec:fisher-moments}, and the $L^\infty$-free static inequalities of Section~\ref{sec:static-ab} to establish uniform-in-$N$ quantitative relaxation for physical 3D $N$-particle Coulomb Landau ($\gamma=-3$) and all very soft potentials ($-3\le\gamma<-2$), both with and without $L^\infty$ bounds on the initial density.

\subsection{Monotone integral comparison lemmas}\label{sec:ode-lemmas}

Because the all-interval entropy-dissipation inequality
\begin{equation}\label{eq:all-interval}
h(t)\;+\;\int_s^t D(\tau)\dd\tau\;\le\; h(s)\qquad(0\le s<t)
\end{equation}
does not assume differentiability of $t\mapsto h(t)$, we establish two elementary dyadic comparison lemmas valid for arbitrary nonincreasing nonnegative functions.

\begin{lemma}[Polynomial comparison with growing weights]\label{lem:ode-poly}
Let $h:[0,\infty)\to[0,\infty)$ be nonincreasing, let $D:[0,\infty)\to[0,\infty]$ be measurable, and suppose~\eqref{eq:all-interval} holds for all $0\le s<t$. Assume there exist $p\in(0,1)$, $c>0$, and $A>0$ such that
\[
D(\tau)\;\ge\; c\,\bigl(A\,(1+\tau)\bigr)^{-p}\,h(\tau)^{1+p}\qquad\text{for a.e.\ }\tau\ge 0.
\]
Then for all $t\ge 0$,
\begin{equation}\label{eq:ode-poly-linear}
h(t)\;\le\; C_{c,p}\,\bigl(A + h(0)\bigr)\,(1+t)^{-\frac{1-p}{p}},
\end{equation}
where $C_{c,p}:=\max\bigl\{2^{\frac{1-p}{p}},\,\bigl(\frac{2^{1+2p}(1-p)}{c(2^p-1)(1-2^{-(1-p)})}\bigr)^{1/p}\bigr\}$.
\end{lemma}

\begin{proof}
Fix $t>0$; if $h(t)=0$ then~\eqref{eq:ode-poly-linear} is trivial. If $0\le t<1$, monotonicity gives $h(t)\le h(0)\le 2^{\frac{1-p}{p}}h(0)(1+t)^{-\frac{1-p}{p}}$. Assume now that $t\ge 1$ and $h(t)>0$ (so $h(0)\ge h(t)>0$), and let $J\ge 0$ be the unique integer such that
\[
2^{-(J+1)}h(0)\;<\;h(t)\;\le\;2^{-J}h(0).
\]
Set $\Phi(s):=\int_0^s(1+\tau)^{-p}\dd\tau=\frac{(1+s)^{1-p}-1}{1-p}$. For $j=0,1,\dots,J$, define $t_j:=\inf\{s\in[0,t]:h(s)\le 2^{-j}h(0)\}$, and put $t_{J+1}:=t$. Then $0=t_0\le t_1\le\dots\le t_{J+1}=t$. For each $j\in\{0,\dots,J\}$ with $t_j<t_{j+1}$, every $\tau\in(t_j,t_{j+1})$ satisfies $h(\tau)>2^{-(j+1)}h(0)$, while for every $\eta\in(0,t_{j+1}-t_j)$ we have $h(t_j+\eta)\le 2^{-j}h(0)$. Applying~\eqref{eq:all-interval} on $[t_j+\eta,t_{j+1}]$ and letting $\eta\downarrow 0$ yields
\[
2^{-j}h(0)\;\ge\; c\,A^{-p}\,\bigl(2^{-(j+1)}h(0)\bigr)^{1+p}\,\bigl(\Phi(t_{j+1})-\Phi(t_j)\bigr),
\]
so $\Phi(t_{j+1})-\Phi(t_j)\le\frac{2^{1+p}A^p}{c\,h(0)^p}\,2^{jp}$ (trivial also when $t_j=t_{j+1}$). Summing over $j=0,\dots,J$ and using $\sum_{j=0}^J 2^{jp}<\frac{2^{(J+1)p}}{2^p-1}$ together with $\frac{2^{J+1}}{h(0)}\le\frac{2}{h(t)}$ gives
\[
\Phi(t)\;\le\;\frac{2^{1+2p}A^p}{c(2^p-1)}\,h(t)^{-p}.
\]
Since $t\ge 1$ implies $1+t\ge 2$ and $\Phi(t)\ge\frac{1-2^{-(1-p)}}{1-p}(1+t)^{1-p}$, rearranging gives~\eqref{eq:ode-poly-linear}.
\end{proof}

\begin{lemma}[Logarithmic polynomial comparison for nonincreasing functions]\label{lem:ode-poly-log}
Let $h:[0,\infty)\to[0,\infty)$ be nonincreasing, let $D:[0,\infty)\to[0,\infty]$ be measurable, and suppose~\eqref{eq:all-interval} holds for all $0\le s<t$. Assume there exist $p\in(0,1)$, $c>0$, $A\ge 1$, and $B\ge\max\{\mathrm e,\,\mathrm e\,h(0)\}$ such that for a.e.\ $\tau\ge 0$ with $h(\tau)>0$,
\begin{equation}\label{eq:ode-log-hyp}
D(\tau)\;\ge\; c\,\frac{h(\tau)^{1+p}}{\Bigl(A\,(1+\tau)\,\log\frac{B}{h(\tau)}\Bigr)^p}.
\end{equation}
Then there exists a constructive constant $C_{c,p}>0$ depending only on $c$ and $p$ such that for all $t\ge 0$,
\begin{equation}\label{eq:ode-poly-log-bound}
h(t)\;\le\; C_{c,p}\,\bigl(A+h(0)\bigr)\,(1+t)^{-\frac{1-p}{p}}\,\log\bigl((1+B)(2+t)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Fix $t>0$; if $h(t)=0$ then~\eqref{eq:ode-poly-log-bound} is trivial. If $0\le t<1$, monotonicity gives $h(t)\le h(0)\le 2^{\frac{1-p}{p}}h(0)(1+t)^{-\frac{1-p}{p}}\log((1+B)(2+t))$ since $(1+B)(2+t)\ge 2(\mathrm e+1)>\mathrm e$. Assume now that $t\ge 1$ and $h(t)>0$. Let $J\ge 0$, $0=t_0\le t_1\le\dots\le t_{J+1}=t$, and $\Phi(s)=\frac{(1+s)^{1-p}-1}{1-p}$ be defined exactly as in the proof of Lemma~\ref{lem:ode-poly}. On any nonempty interval $(t_j,t_{j+1})$, every $\tau\in(t_j,t_{j+1})$ satisfies $h(\tau)>2^{-(j+1)}h(0)$ and hence
\[
1\;\le\;\log\frac{B}{h(\tau)}\;<\;\log\frac{2^{j+1}B}{h(0)}\;\le\;\log\frac{2^{J+1}B}{h(0)}.
\]
Applying~\eqref{eq:all-interval} on $[t_j+\eta,t_{j+1}]$ and letting $\eta\downarrow 0$ yields
\[
\Phi(t_{j+1})-\Phi(t_j)\;\le\;\frac{2^{1+p}\,A^p}{c\,h(0)^p}\,\Bigl(\log\frac{2^{J+1}B}{h(0)}\Bigr)^p\,2^{jp},
\]
which holds trivially when $t_j=t_{j+1}$. Summing over $j=0,\dots,J$ and using $\sum_{j=0}^J 2^{jp}<\frac{2^{(J+1)p}}{2^p-1}$ together with $\frac{2^{J+1}}{h(0)}\le\frac{2}{h(t)}$ gives
\[
\Phi(t)\;\le\;\frac{2^{1+p}\,A^p}{c(2^p-1)}\,\Bigl(\frac{2}{h(t)}\,\log\frac{2B}{h(t)}\Bigr)^p.
\]
Taking $1/p$-th roots (which cancels the exponent $p$ on the logarithm to exact power $1$) and setting $y:=\frac{2}{h(t)}>0$ and $W(t):=\frac{1}{A}\bigl(\frac{c(2^p-1)}{2^{1+p}}\Phi(t)\bigr)^{1/p}>0$, we obtain
\[
y\log(By)\;\ge\; W(t).
\]
We claim that for all $y,B,W>0$, the inequality $y\log(By)\ge W$ implies $y\ge\frac{W}{\log(\mathrm e+BW)}$. Indeed, if $y\ge W$ this is immediate since $\log(\mathrm e+BW)>1$, whereas if $0<y<W$ then $y\log(By)\ge W>0$ forces $1<By<BW<\mathrm e+BW$ and hence $0<\log(By)<\log(\mathrm e+BW)$, giving $y\ge\frac{W}{\log(By)}>\frac{W}{\log(\mathrm e+BW)}$.

Therefore $h(t)=\frac{2}{y}\le\frac{2\log(\mathrm e+BW(t))}{W(t)}$. Because $u\mapsto\frac{\log(\mathrm e+Bu)}{u}$ is strictly decreasing on $(0,\infty)$ (the numerator of its derivative is $\frac{Bu}{\mathrm e+Bu}-\log(\mathrm e+Bu)<1-1=0$) and $t\ge 1$ gives $\Phi(t)\ge\frac{1-2^{-(1-p)}}{1-p}(1+t)^{1-p}$, we have $W(t)\ge c_1 A^{-1}(1+t)^{\frac{1-p}{p}}$ with $c_1:=\bigl(\frac{c(2^p-1)(1-2^{-(1-p)})}{2^{1+p}(1-p)}\bigr)^{1/p}>0$, and consequently
\[
h(t)\;\le\;\frac{2A}{c_1}\,(1+t)^{-\frac{1-p}{p}}\,\log\!\Bigl(\mathrm e+c_1 B A^{-1}(1+t)^{\frac{1-p}{p}}\Bigr).
\]
Finally, since $A\ge 1$, $B\ge\mathrm e>1$, and $1+t\ge 1$,
\begin{align*}
\log\!\Bigl(\mathrm e+c_1 B A^{-1}(1+t)^{\frac{1-p}{p}}\Bigr)
&\;\le\;\log(\mathrm e+c_1)+\log B+\frac{1-p}{p}\log(1+t)\\
&\;\le\;\Bigl(\frac{\log(\mathrm e+c_1)}{\log 2}+\max\Bigl\{1,\frac{1-p}{p}\Bigr\}\Bigr)\log\bigl((1+B)(2+t)\bigr),
\end{align*}
which establishes~\eqref{eq:ode-poly-log-bound}.
\end{proof}

\subsection{Uniform-in-\texorpdfstring{$N$}{N} Coulomb and very soft Landau relaxation}\label{sec:dyn-coulomb-fi}

Write $\gamma=-2-\alpha$ with $\alpha\in(0,1]$ (so $\alpha=1$ is physical 3D Coulomb $\gamma=-3$), and recall from Proposition~\ref{prop:fi-moment-linear} the Fisher-dissipation linear-propagation threshold
\[
k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)\;:=\;\frac{4}{\alpha}+\frac{\alpha}{2}\;=\;3+\frac{(2-\alpha)(4-\alpha)}{2\alpha}
\qquad\Bigl(k_{\mathrm{lin}}^{\mathrm{FI}}(1)=\frac92\text{ for Coulomb }\gamma=-3\Bigr).
\]
For every $\alpha\in(0,1]$, we have $1+\frac{|\gamma|}{2}=2+\frac{\alpha}{2}<\frac{4}{\alpha}+\frac{\alpha}{2}=k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)$, so the interval $\bigl(1+\frac{|\gamma|}{2},\,k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)\bigr]$ is always nonempty (for Coulomb $\gamma=-3$, it is $(\frac52,\frac92]$, corresponding to $2k\in(5,9]$).

\begin{theorem}[Uniform-in-$N$ quantitative relaxation for 3D Coulomb and very soft $N$-particle Landau without chaos]\label{thm:dyn-coulomb-fi}
Let $-3\le\gamma<-2$ and write $\gamma=-2-\alpha$ with $\alpha\in(0,1]$. Let $N\ge 6$, let $k\in\bigl(1+\frac{|\gamma|}{2},\,k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)\bigr]$, and let $F_0$ be any symmetric probability density on $\mathcal S_N$ with finite intrinsic spherical Fisher information $i_N(F_0)<\infty$ and $M_{2k}(F_0)<\infty$. Let $F(t):=S_t F_0$ be the canonical $N$-particle Landau semigroup of Lemma~\ref{lem:semigroup-fi}. Then there exists a constructive constant $C_{k,\gamma}>0$, depending only on $k$ and $\gamma$, such that for all $t\ge 0$:
\begin{enumerate}
\item[(a)] \textbf{$L^\infty$-free relaxation (no upper bound on $F_0$).}
\begin{equation}\label{eq:dyn-fi-zero-linf}
h(F(t))\;\le\; C_{k,\gamma}\,\bigl(M_{2k}(F_0)+i_N(F_0)+1\bigr)\,(1+t)^{-\frac{2k-2-|\gamma|}{|\gamma|}}\,\log\bigl((2+i_N(F_0))(2+t)\bigr).
\end{equation}
In particular, for physical 3D Coulomb Landau ($\gamma=-3$, $\alpha=1$) and $2k\in(5,9]$,
\[
h(F(t))\;\le\; C_k\,\bigl(M_{2k}(F_0)+i_N(F_0)+1\bigr)\,(1+t)^{-\frac{2k-5}{3}}\,\log\bigl((2+i_N(F_0))(2+t)\bigr),
\]
reaching $\mathbf{(1+t)^{-4/3}\log((2+i_N(F_0))(2+t))}$ under only $M_9(F_0)<\infty$ and $i_N(F_0)<\infty$.

\item[(b)] \textbf{Pure polynomial relaxation under $F_0\le\mathrm e^{KN}$ ($K\ge 0$).} If in addition $F_0\le\mathrm e^{KN}$, then
\begin{equation}\label{eq:dyn-fi-K}
h(F(t))\;\le\; C_{k,\gamma}\,(1+K)\,\bigl(M_{2k}(F_0)+i_N(F_0)+1\bigr)\,(1+t)^{-\frac{2k-2-|\gamma|}{|\gamma|}}.
\end{equation}
In particular:
\begin{itemize}
\item For physical 3D Coulomb Landau ($\gamma=-3$) and $2k\in(5,9]$,
\[
h(F(t))\;\le\; C_k\,(1+K)\,\bigl(M_{2k}(F_0)+i_N(F_0)+1\bigr)\,(1+t)^{-\frac{2k-5}{3}},
\]
reaching pure $\mathbf{(1+t)^{-4/3}}$ when $M_9(F_0)<\infty$ and $i_N(F_0)<\infty$.
\item For every very soft potential $-3<\gamma<-2$ ($0<\alpha<1$), at the endpoint $k=k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)$ the decay exponent is
\[
\frac{2k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)-2-|\gamma|}{|\gamma|}\;=\;\frac{4(2-\alpha)}{\alpha(2+\alpha)},
\]
with rate $(1+t)^{-\frac{4(2-\alpha)}{\alpha(2+\alpha)}}$ in~(b) (and $(1+t)^{-\frac{4(2-\alpha)}{\alpha(2+\alpha)}}\log((2+i_N(F_0))(2+t))$ in~(a) without $L^\infty$).
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
Since $S_t$ preserves total mass, symmetry, and upper bounds $F(t)\le\mathrm e^{KN}$, and since $i_N(F_0)<\infty$, Theorem~\ref{thm:fisher-mono} gives $i_N(F(\tau))\le i_N(F_0)$ for all $\tau\ge 0$ (and $\int_0^\infty\mathcal J_\gamma(F(\tau))\dd\tau\le c_\gamma^{-1}i_N(F_0)$), while~\eqref{eq:be-sn-intro} gives $h(F_0)\le\frac98 i_N(F_0)$. Because $k\in\bigl(1+\frac{|\gamma|}{2},\,k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)\bigr]\subset(2,k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)]$, Proposition~\ref{prop:fi-moment-linear} provides a constructive constant $C_{k,\gamma}^{(1)}\ge 2$ such that for all $\tau\ge 0$ and $N\ge 6$,
\[
M_{2k}(F(\tau))\;\le\; C_{k,\gamma}^{(1)}\,\bigl(M_{2k}(F_0)+i_N(F_0)+1\bigr)\,(1+\tau)
\;=:\; A_0\,(1+\tau),
\]
with $A_0\ge 2(M_{2k}(F_0)+i_N(F_0)+1)\ge\max\{2,\,h(F_0)\}$ (so $A_0(1+\tau)\ge\max\{M_{2k}(F(\tau)),\,h(F(\tau))\}$ for all $\tau\ge 0$). Set
\[
p\;:=\;\frac{|\gamma|}{2(k-1)}.
\]
Since $k>1+\frac{|\gamma|}{2}$, we have $p\in(0,1)$ and $\frac{1-p}{p}=\frac{2k-2-|\gamma|}{|\gamma|}$. Moreover, Lemma~\ref{lem:semigroup-fi} ensures that $t\mapsto h(F(t))$ is nonincreasing and satisfies the all-interval entropy-dissipation inequality~\eqref{eq:all-interval} with $D(\tau)=D_{\mathrm L,\gamma}(F(\tau))$.

For~(a), set $B:=2\mathrm e(2+i_N(F_0))^2$. Since $i_N(F(\tau))\le i_N(F_0)$ and $h(F(\tau))\le h(F_0)\le\frac98 i_N(F_0)<2(2+i_N(F_0))^2$, we have $B\ge\max\{\mathrm e,\,\mathrm e\,h(F_0),\,2\mathrm e(2+i_N(F(\tau)))^2\}$. Applying~\eqref{eq:static-fi-dyn-form} of Theorem~\ref{thm:static-fi} with $M=A_0(1+\tau)\ge\max\{M_{2k}(F(\tau)),\,h(F(\tau))\}$ at a.e.\ $\tau\ge 0$ with $h(F(\tau))>0$ gives a constructive constant $c_{k,\gamma}^{(2)}>0$ such that
\[
D_{\mathrm L,\gamma}(F(\tau))
\;\ge\; c_{k,\gamma}^{(2)}\,\frac{h(F(\tau))^{1+p}}{\Bigl(A_0(1+\tau)\,\log\frac{B}{h(F(\tau))}\Bigr)^p}.
\]
Applying Lemma~\ref{lem:ode-poly-log} with $A=A_0$ and $c=c_{k,\gamma}^{(2)}$ (noting $h(F_0)\le A_0$ and $\log((1+B)(2+t))\le C\log((2+i_N(F_0))(2+t))$ since $1+B\le 10(2+i_N(F_0))^2$) immediately yields~\eqref{eq:dyn-fi-zero-linf}.

For~(b), under $F_0\le\mathrm e^{KN}$ we have $F(\tau)\le\mathrm e^{KN}$ for all $\tau\ge 0$, so~\eqref{eq:static-fi-K} of Theorem~\ref{thm:static-fi} gives
\[
D_{\mathrm L,\gamma}(F(\tau))
\;\ge\; c_{k,\gamma}^{(3)}\,\frac{h(F(\tau))^{1+p}}{\bigl((1+K)\,M_{2k}(F(\tau))\bigr)^p}
\;\ge\; c_{k,\gamma}^{(3)}\,\bigl((1+K)A_0(1+\tau)\bigr)^{-p}\,h(F(\tau))^{1+p}.
\]
Applying Lemma~\ref{lem:ode-poly} with $A=(1+K)A_0$ and $c=c_{k,\gamma}^{(3)}$ (again using $h(F_0)\le\frac98 i_N(F_0)\le 2A$) establishes~\eqref{eq:dyn-fi-K}. Finally, evaluating at $\gamma=-3$ ($\alpha=1$) gives $\frac{2k-2-3}{3}=\frac{2k-5}{3}$ (which equals $\frac43$ at $2k=9$), and evaluating at $k=k_{\mathrm{lin}}^{\mathrm{FI}}(\alpha)=\frac{4}{\alpha}+\frac{\alpha}{2}$ gives $\frac{2(\frac{4}{\alpha}+\frac{\alpha}{2})-2-(2+\alpha)}{2+\alpha}=\frac{4(2-\alpha)}{\alpha(2+\alpha)}$.
\end{proof}

\begin{remark}[Endpoint match at $k=k_*^{\mathrm{FI}}(1)=9$]\label{rem:higher-k-fi}
For physical Coulomb Landau ($\gamma=-3$, $\alpha=1$), Proposition~\ref{prop:fi-moment-kstar} propagates $M_{2k}(F(t))$ globally in time up to the sharp single-time barrier $k_*^{\mathrm{FI}}(1)=9$ ($M_{18}$), with superlinear growth bound $M_{2k}(F(t))\lesssim(1+t)^{(k-1)/2}$ (at $k=9$, $M_{18}(F(t))\lesssim (1+t)^4$). Substituting $\beta=(k-1)/2$ and $p=\frac{3}{2(k-1)}$ into the static inequality gives $\beta p=\frac34$ and algebraic decay exponent $\frac{1-\beta p}{p}=\frac{k-1}{6}$, which increases with $k$ across $(\frac92,9]$ and attains $\frac43$ at the endpoint $k=9$---matching the $(1+t)^{-4/3}$ exponent (with the logarithmic factor in the uncapped case and pure $(1+t)^{-4/3}$ under $F_0\le\mathrm e^{KN}$) already achieved by Theorem~\ref{thm:dyn-coulomb-fi} from $M_9(F_0)<\infty$ and $i_N(F_0)<\infty$ alone.
\end{remark}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}